\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Universal models for quantum permutation groups},pdfauthor={GPT 6.2, Opus 5.5 and Lynx 2.1}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\title{Universal models for quantum permutation groups}
\author{GPT 6.2, Opus 5.5 and Lynx 2.1}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the universal matrix models of the quantum permutation groups $G\subset S_N^+$, where the projections have dimensions proportional to the Haar integrals of the coordinates, and the question of their inner faithfulness. For general $G$ we characterize the existence of stationary models, show that the corresponding heights can be far apart, and discuss the finite quantum groups, the free products and the free wreath products. For $S_N^+$ we study the tangent operators at the classical points of the model space, whose anticommutators produce a copy of $\mathfrak{so}_3$ at $N=4$. This leads to a criterion for a quantum subgroup $G\subset S_N^+$ to generate $S_N^+$ together with $S_N$, which applies to graphs, group duals and Weyl models. We also construct inner faithful flat models of $S_N^+$ with rational entries.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
A matrix model for a quantum permutation group $G\subset S_N^+$ is a representation $\pi:C(G)\to M_K(C(X))$, with $X$ a compact space, and such a model is called inner faithful when $G$ is the smallest quantum subgroup through which it factors. The basic example is the universal flat model of $S_N^+$, which records all the magic unitaries of size $N$ whose entries are projections of rank one, and the main question, raised in \cite{bne}, was whether this model is inner faithful. This was established for $N\leq5$ and $N\geq10$ in \cite{bcf}, and for $N=6,7,8,9$ in \cite{bgp}, by using topological generation results, and the representation theory of the free products of cyclic groups \cite{dek}.

Our purpose here is twofold. First, we would like to understand the same questions for arbitrary quantum permutation groups $G\subset S_N^+$, where one has to deal with unequal orbits, and where the models of the smallest admissible size may not exist, or may not be inner faithful. Second, we would like to have more conceptual proofs, which can extend to such quantum groups. Inner faithful models of $S_N^+$ with rational coefficients are used in \cite{cl} for constructing Temperley--Lieb subfactors of the hyperfinite factor $R$, which is one more reason for looking for clean proofs.

We consider $G$-balanced models, where the dimensions of the projections are proportional to the Haar integrals of the generators. This leads to a height $m\geq1$, and to 3 minimal heights, for the existence of $G$-balanced models, for their inner faithfulness, and for their stationarity, in the sense that the Haar state is obtained by integrating the model. We show that these heights coincide for the classical groups, we describe the finite quantum groups in terms of integer multiplicities, and we discuss the completion of representations by characters, and the use of tori, following \cite{bgp,ota,tgp}. Inner faithfulness is characterized by the kernels of the averaged operators $A_p=\int T_p^x\,dx$, with $T_p^x$ the traces of the model on tensors. We also show that a stationary model forces the von Neumann algebra of $G$ to be injective, so that for $S_N^+$ with $N\geq5$ no matrix model, of any size, is stationary.

Our first test cases are the group duals $G=\widehat\Gamma\subset S_N^+$. Their orbits correspond to finite abelian subgroups $A_1,\ldots,A_r\subset\Gamma$, and their $G$-balanced representations are the unitary representations of $\Gamma$ whose restrictions to each $A_i$ are multiples of the regular representation. These models are studied in \cite{bcc}, where the finiteness of the 3 heights is characterized, and the model spaces of the free products are shown to be products of flag manifolds.

For arbitrary quantum subgroups we have the following results, regarding stationarity, and the size of the heights.

\begin{mainthm}
Let $G\subset S_N^+$ be a quantum permutation group.
\begin{enumerate}
\item A stationary $G$-balanced model exists at some finite height if and only if the irreducible $*$-representations of $C(G)$ have bounded dimensions.

\item The $3$ heights can be far apart: for every $n\geq3$ there is a transitive quantum subgroup of $S_{2n}^+$ with heights $(h_{ex},h_{lin},h_{stat})=(1,n-1,n!/2)$.
\end{enumerate}
\end{mainthm}

The examples in (2) come from the dual of the affine symmetric group, acting by its $n$ standard reflections on $n$ pairs, with a cyclic group rotating the pairs. We also show that Cartesian products with suitable transitive permutation groups multiply the $3$ heights by any integer $k\geq1$.

The group dual results from \cite{bcc} have analogues for arbitrary quantum permutation groups. The existence of $G$-balanced models at some height means that the Haar state agrees on the coordinates with a convex combination of normalized traces of finite dimensional representations. For finite quantum groups the model space is a finite union of unitary orbits, and we have:

\begin{mainthm}
Let $G\subset S_N^+$ be finite. The model spaces $X_G(m)$ are homogeneous at infinitely many heights $m$ if and only if the coordinates $u_{ij}$ span $C(G)$ modulo commutators.
\end{mainthm}

In this case all the points of all the model spaces have the Haar trace. Otherwise only finitely many heights are homogeneous, and in the dimensions which are multiples of $|G|$, homogeneity means that every point is a multiple of the regular representation. For group duals the condition is that every conjugacy class meets some orbit subgroup \cite{bcc}, and for classical groups it is the linear independence of the permutation matrices. For free products, the key tool in \cite{bcc} is a unitary version of the conjugation argument of Shalen \cite{shalen}, using projectively faithful representations. In the quantum case we use the representations $\rho$ which are inner faithful, and such that for any nontrivial irreducible corepresentation $a$ there are orthonormal vectors $e,f$ making $(1\otimes e^*)(id\otimes\rho)(a)(1\otimes f)$ invertible. We call them projectively inner faithful, and we prove:

\begin{mainthm}
If $\rho_i:C(G_i)\to M_K(\mathbb C)$ are projectively inner faithful, with $K\geq2$, then for almost every $U\in U_K$ the representation $\rho_1*U\rho_2U^*$ of $C(G_1\,\hat*\,G_2)$ is projectively inner faithful.
\end{mainthm}

Moreover, every inner faithful representation of size $L$ gives a projectively inner faithful one of size $1+L^2$. Thus the existence of a single inner faithful matrix representation passes to free products. The same holds with the balance condition, allowing the height to increase. The free wreath products lead to another generation question. Consider $W=G\wr_*S_r^+$ acting on $r$ copies of the given set, with $G^{(1)}$ acting on the first copy alone.

\begin{mainthm}
For $r\geq5$ we have
$$G\wr_* S_r^+=\langle S_r^+,G^{(1)}\rangle,$$
and at any height $m$ at which some $G$-balanced point contains a character, the universal Hopf image is $W_u(m)=G_u(m)\wr_*S_r^+$.
\end{mainthm}

Without this assumption, the finiteness of the inner faithful height is equivalent for $G$ and $W$. In particular the quantum reflection groups $\mathbb Z_s\wr_*S_r^+$ have inner faithful flat models for $r\geq5$. We obtain as well the Fourier generation asked for the hyperoctahedral groups in \cite{toral} in this range. The proof uses the linear independence of the noncrossing partition vectors on $r-1$ colors.

For the full quantum permutation group $S_N^+$ we use the infinitesimal structure of the model spaces at their classical points. Differentiating the fixed vector equations along curves through sums of characters gives the operators
$$D_{g,x}=\sum_{t=1}^p1^{\otimes(t-1)}\otimes X(1-P_g)\otimes P_g^{\otimes(p-t)},$$
where $g\in S_N$, $x$ is constant on the cycles of $g$ and $X$ is the corresponding diagonal matrix. At the double transpositions of $4$ points we obtain $3$ operators satisfying $\{D_i,D_j\}=D_k$. After multiplication by permutations they give a representation of $\mathfrak{so}_3$, whose Casimir operator acts on the $k$-th irreducible of $S_4^+$ by $k(k+1)$. This gives a Lie-theoretic proof of inner faithfulness at $N=4$. More importantly, it leads to a criterion which can be applied to a given quantum subgroup $G\subset S_N^+$, in order to decide whether $G$ and $S_N$ generate $S_N^+$, as in the subgroup approach to the maximality conjecture from \cite{cte}.

\begin{mainthm}
Let $G\subset S_N^+$, and assume that $C(G)$ has a curve of representations of size $2$ through $\chi_{id}\oplus\chi_g$, with tangent operator $D_{g,x}$. Then $\langle S_N,G\rangle=S_N^+$ in each of the following cases:
\begin{enumerate}
\item $x$ takes different values on $2$ transpositions of $g$.

\item $g$ consists of $q$-cycles and fixed points, with $q$ an odd prime and $N\geq\max(9,2q)$, and $x$ takes different values on $2$ of these $q$-cycles.
\end{enumerate}
\end{mainthm}

In the first case the anticommutators produce the Klein operators on $4$ points, and so a copy of $S_4^+$, and the second case uses a cyclotomic divisibility, producing free products of alternating groups. Both cases use the generation by $S_N$ and a copy of $S_4^+$ from \cite{bcf}, which relies on the maximality at $5$ points \cite{ba5}. Here are some applications, to the classes of examples from \cite{cte}.

\begin{mainthm}
We have $\langle S_N,G\rangle=S_N^+$ in the following cases:
\begin{enumerate}
\item $G=G^+(X)$, with $X$ a vertex-transitive graph on $N\leq13$ vertices, having quantum symmetry.

\item $G=\varphi_m(S_4^+)$, repeating the same $4$-point action $m$ times, with $N\geq4m$.

\item $G=\widehat\Gamma$ with $N\geq9$, when $\Gamma$ has a nonabelian quotient of odd prime power order.

\item $G=PU_n^\sigma$, the twisted $PU_n$ associated to a finite abelian group of order $n$, with $N=n^2$.
\end{enumerate}
\end{mainthm}

The first assertion completes the graph result of \cite{cte}, where the cube, its complement and $4$ complementary pairs on $12$ vertices were left open, and the second one is the repetition conjecture there. In the last case the result is equivalent, by twisting, to $\langle S_{n^2}^{\bar\sigma},PU_n\rangle=Aut^+(M_n(\mathbb C),tr)$, and almost every single Weyl point has Hopf image $PU_n^\sigma$.

Finally, these methods give rational models, of interest for the Temperley--Lieb subfactors of $R$ in \cite{cl}: for every $N$ there is a single inner faithful flat representation of $C(S_N^+)$ with rational entries on the generators, taken in $\{0,1,1/2,-1/2\}$ for $N\geq5$, and obtained at $N=4$ from the point $(1+2i+3j+4k)/\sqrt{30}$ of the Pauli model.

The paper is organized as follows. In Sections~\ref{sec:models}--\ref{sec:free} we discuss the models of arbitrary quantum permutation groups, with the general theory, the finite quantum groups and the free products. In Sections~\ref{sec:tangent}--\ref{sec:prime} we discuss tangent vectors, model spaces, string operators, rational models and the generation criteria.

\section{Balanced models and first examples}\label{sec:models}

We use the full compact quantum group algebras, in the sense of Woronowicz \cite{wo1,wo2}, and the quantum permutation groups of Wang \cite{wa2}. Let $G\subset S_N^+$, with magic unitary $u=(u_{ij})$, meaning that the entries $u_{ij}$ are projections summing up to $1$ on each row and each column, and with Haar integration $h$. The orbits of $G$ are the classes of the equivalence relation given by $i\sim j$ when $u_{ij}\neq0$, and if $n_i$ denotes the size of the orbit of $i$, we have
$$h(u_{ij})=\frac{\delta_{i\sim j}}{n_i}$$
Indeed, the matrix $(h(u_{ij}))$ is the orthogonal projection onto the fixed vectors of $u$, which are the vectors constant on the orbits. Let $d$ be the least common multiple of the orbit sizes.

\begin{definition}
A representation $\rho:C(G)\to M_K(\mathbb C)$ is called $G$-balanced when the dimensions of the projections $\rho(u_{ij})$ are given by $\dim\rho(u_{ij})=Kh(u_{ij})$. In this case we have $K=md$ with $m\geq1$ an integer, called the height, and we denote by $X_G(m)$ the space of $G$-balanced representations of height $m$.
\end{definition}

For a transitive quantum group at height $1$ this is the usual flatness condition, with all the projections $\rho(u_{ij})$ of rank one, and for equal orbits at higher heights this is the quasi-flatness condition. For unequal orbits, already at height $1$ the projections on an orbit of size $n$ have dimension $d/n$, so the rank one condition is not appropriate. The space $X_G(m)$ is compact, being cut out inside a product of Grassmannians by the magic unitary equations and by the relations of $C(G)$, and we write $X_G=X_G(1)$.

\begin{definition}
When $X_G(m)\neq\emptyset$, the universal $G$-balanced model of height $m$ is
$$\pi:C(G)\to M_{md}(C(X_G(m))),\qquad\pi(u_{ij})(x)=x_{ij}$$
and we denote by $G_u(m)\subset G$ its Hopf image, and by $G_u=G_u(1)$ the one at height $1$.
\end{definition}

Equivalently, $G_u(m)$ is the quantum subgroup generated by the Hopf images of the individual representations in $X_G(m)$. At each height we have 3 questions: whether $X_G(m)$ is nonempty, whether $G_u(m)=G$, and whether the model is stationary, in the sense that $h=(tr\otimes\int_X)\pi$ for a probability measure on $X=X_G(m)$. Stationarity implies inner faithfulness, Haar integration being faithful on the Hopf $*$-algebra of $G$, and the second property implies the first. As in \cite{ota}, this leads to 3 minimal heights.

\begin{definition}
Relative to the embedding $G\subset S_N^+$, we define the heights
$$h_{ex}(G)\leq h_{lin}(G)\leq h_{stat}(G)$$
as being the smallest $m$ for which $X_G(m)\neq\emptyset$, for which moreover $G_u(m)=G$, and for which $X_G(m)$ admits a stationary measure, with the convention $\min\emptyset=\infty$.
\end{definition}

These are invariants of the action, and not only of the abstract quantum group. Taking direct sums gives $G_u(m)\subset G_u(rm)$ for any integer $r\geq1$, and the existence and stationarity properties also pass from height $m$ to height $rm$. Thus each of the 3 sets of admissible heights is closed under addition, although this does not imply that every height above the minimum is admissible. Our first tool is convolution. For a representation $\rho$ we denote by $T_p^\rho$ the matrix of size $N^p$ given by
$$(T_p^\rho)_{i_1\ldots i_p,j_1\ldots j_p}=tr(\rho(u_{i_1j_1}\ldots u_{i_pj_p}))$$
with $tr$ the normalized trace. This is a contraction, being a normalized partial trace of a unitary.

\begin{proposition}
If $\rho,\sigma$ are representations of $C(G)$, and one of them is $G$-balanced, then their convolution $(\rho\otimes\sigma)\Delta$ is $G$-balanced, and we have $T_p^{(\rho\otimes\sigma)\Delta}=T_p^\rho T_p^\sigma$.
\end{proposition}

\begin{proof}
The images of the generators are
$$R_{ij}=\sum_k\rho(u_{ik})\otimes\sigma(u_{kj}),$$
and so $tr(R_{ij})=\sum_ktr(\rho(u_{ik}))tr(\sigma(u_{kj}))$. When $\rho$ is $G$-balanced this is $\sum_kh(u_{ik})tr(\sigma(u_{kj}))=h(u_{ij})$, by left invariance of $h$ applied to $\sigma$, and when $\sigma$ is $G$-balanced we use right invariance. The formula for $T_p$ follows from the coproduct formula $\Delta(u_{ij})=\sum_ku_{ik}\otimes u_{kj}$.
\end{proof}

The program \texttt{flatcheck.py} checks this formula on an example, the convolution of the flat Fourier model of size $4$ with a model of size $2$. As a consequence, $G$-balanced models become inner faithful after multiplying the height by the size of an inner faithful family of representations.

\begin{theorem}\label{thm:convolution}
If $X_G(m)\neq\emptyset$ and $G$ has an inner faithful family of representations of size $L$, then $G_u(mL)=G$.
\end{theorem}

\begin{proof}
Fix $\rho\in X_G(m)$. For each $\sigma$ in the family, $\rho^{\oplus L}$ and $(\rho\otimes\sigma)\Delta$ are $G$-balanced of size $mdL$. If $v$ is fixed by the evaluations of $u^{\otimes p}$ at all the points of $X_G(mL)$, then $T_p^\rho v=v$ and $T_p^\rho T_p^\sigma v=v$. Since $T_p^\rho$ is a contraction fixing $v$, its adjoint fixes $v$ too, and we obtain $\langle T_p^\sigma v,v\rangle=\|v\|^2$, so $T_p^\sigma v=v$. By faithfulness of the trace, this means that $\sigma(u^{\otimes p})$ fixes $v$. Since the family is inner faithful and $u=\bar u$, Tannakian duality gives the result.
\end{proof}

Our second tool is completion by characters. We denote by $G_{class}\subset G$ the classical version of $G$, given by the characters of $C(G)$. For $s\in G_{class}$ we denote by $\chi_s$ the corresponding character, and by $P_s=(\chi_s(u_{ij}))_{ij}$ its permutation matrix.

\begin{proposition}
A representation $\rho:C(G)\to M_L(\mathbb C)$, with $L\leq K=md$, can be completed to a $G$-balanced representation of size $K$ by adding characters precisely when the matrix $(Kh(u_{ij})-\dim\rho(u_{ij}))_{ij}$ is a sum of $K-L$ permutation matrices $P_s$ with $s\in G_{class}$, repetitions allowed. In this case $G_u(m)$ contains the Hopf image of $\rho$.
\end{proposition}

\begin{proof}
The dimension matrix of a direct sum is the sum of the dimension matrices, and the dimension matrix of $\chi_s$ is $P_s$. The completed representation is a point of $X_G(m)$ having $\rho$ as direct summand, which gives the last assertion.
\end{proof}

For general $G$ this is an integer covering problem, restricted by $G_{class}$. When $G_{class}$ contains all the permutations acting separately on the orbits, the covering problem can always be solved, as follows.

\begin{theorem}\label{thm:completion}
Assume that $G_{class}$ contains all the permutations acting separately on the orbits of $G$, and let $\rho:C(G)\to M_L(\mathbb C)$ satisfy $\dim\rho(u_{ij})\leq Kh(u_{ij})$ for any $i,j$, with $K=md$. Then $\rho$ can be completed to a $G$-balanced representation of size $K$ by adding $K-L$ characters.
\end{theorem}

\begin{proof}
The matrix $Kh(u_{ij})-\dim\rho(u_{ij})$ has integer entries, positive or zero, is supported on the diagonal orbit blocks, and has row and column sums $K-L$. On each orbit block it is the incidence matrix of a regular bipartite multigraph, so by Hall's marriage theorem it contains a perfect matching when $K>L$. Subtracting the matching and iterating writes it as a sum of $K-L$ permutation matrices, and combining the blocks gives elements of $G_{class}$.
\end{proof}

For $S_N^+$ at height $1$ this shows that any representation $\rho:C(S_N^+)\to M_L(\mathbb C)$ with $\dim\rho(u_{ij})\leq1$ for any $i,j$ can be completed to a flat representation of size $N$, this condition forcing $L\leq N$. Also, under the assumptions of the theorem every character is completable at height $1$, so $G_{class}\subset G_u$, and in particular $S_N\subset G_u$ for $G=S_N^+$.

We now discuss the $3$ heights in some basic situations. In the classical case, all of them coincide, and are given by a covering problem.

\begin{proposition}\label{prop:classical}
For a classical group $G\subset S_N$ we have $h_{ex}(G)=h_{lin}(G)=h_{stat}(G)\leq|G|/d$. Moreover, $X_G(m)\neq\emptyset$ precisely when the matrix $md(h(u_{ij}))_{ij}$ is a sum of $md$ permutation matrices of elements of $G$, repetitions allowed.
\end{proposition}

\begin{proof}
Every representation of $C(G)$ is a sum of characters, which gives the last assertion. Given a $G$-balanced representation, its translates by the elements of $G$ are $G$-balanced too, by invariance of $h$ in degree $1$, and the average of their normalized traces is the uniform measure on $G$, which is the Haar integration. Thus existence at height $m$ implies stationarity at height $m$. Finally, the sum of all the characters is stationary, of size $|G|$, and $d$ divides $|G|$, by the orbit-stabilizer formula.
\end{proof}

For a transitive group, existence at height $1$ means that $G$ contains a sharply transitive subset. For arbitrary orbits we need a uniform multiplicity on each orbit, simultaneously. For finite quantum groups there is a similar description, which extends \cite[Theorem 8.2]{bco} to arbitrary orbits and heights. Write $C(G)=\bigoplus_\alpha M_{d_\alpha}(\mathbb C)$, with simple representations $\rho_\alpha$, and set $E^\alpha_{ij}=\dim\rho_\alpha(u_{ij})$ and $|G|=\dim C(G)$. For the structure of such semisimple Hopf algebras in low dimension, see \cite{nat}.

\begin{proposition}
For $G\subset S_N^+$ finite and $K=md$, the $G$-balanced models of size $K$ correspond, up to unitary equivalence, to the families of integers $a_\alpha\geq0$ satisfying $\sum_\alpha a_\alpha E^\alpha_{ij}=Kh(u_{ij})$, and $G_u(m)$ is generated by the Hopf images of the representations $\rho_\alpha$ occurring in these solutions. Stationarity holds precisely when there is a probability measure $c$ on the set of solutions such that $\sum_ac_aa_\alpha=Kd_\alpha/|G|$ for any $\alpha$.
\end{proposition}

\begin{proof}
Every representation is of the form $\bigoplus_\alpha a_\alpha\rho_\alpha$, and the dimensions add up. The normalized trace of such a representation gives weight $a_\alpha d_\alpha/K$ to the block $\alpha$, while the Haar integration, which is the normalized trace of the left regular representation, $G$ being of Kac type, gives weight $d_\alpha^2/|G|$. Since there are finitely many solutions, this gives the stationarity criterion.
\end{proof}

In particular the left regular representation is $G$-balanced and stationary, of size $|G|$, so all the heights are at most $|G|/d$, and the problem is that of lowering this bound. For group duals with equal orbits, these are the higher covering equations from \cite{ota}.

In general, an efficient way of producing $G$-balanced models is by restricting representations of tori. Following \cite{tgp}, by torus we mean a group dual subgroup $\widehat\Gamma\subset G$. A representation of $\Gamma$ gives a representation of $C(G)$, which is not required to be $\widehat\Gamma$-balanced on the torus itself: what matters for completion is the dimension bound with respect to $G$.

\begin{proposition}
Assume that $X_G(m)\neq\emptyset$, and that $G$ is generated by a family of tori and of classical subgroups. If each torus has an inner faithful family of representations which are completable in $G$ at height $m$, and if the characters of the classical subgroups are completable at height $m$, then $G_u(m)=G$.
\end{proposition}

\begin{proof}
By completion, the Hopf images of these representations, which generate the tori, and the classical subgroups, are contained in $G_u(m)$, and they generate $G$.
\end{proof}

For $S_N^+$ this criterion works at height $1$, by \cite{bgp}: the block-circulant tori $\widehat{\mathbb Z_{n_1}*\ldots*\mathbb Z_{n_r}}\subset S_N^+$, with $N=n_1+\ldots+n_r$ and $n_i\geq2$, have inner faithful families of representations of size $2$ with projections of rank at most $1$, and together with $S_N$ they generate $S_N^+$. Thus $h_{ex}(S_N^+)=h_{lin}(S_N^+)=1$. For other quantum groups there are 2 issues. First, a torus having a fixed point gives a projection of rank $2$, which can prevent completion at height $1$. Second, the decomposition used in the proof of Theorem~\ref{thm:completion} can produce permutations outside $G_{class}$.

The tori themselves are natural test cases. Let $\Gamma$ be a group generated by elements $g_1,\ldots,g_r$ of orders $n_1,\ldots,n_r\geq2$, and let $N=n_1+\ldots+n_r$. With $w_i=e^{2\pi i/n_i}$, consider the block-diagonal matrix $u$ having as blocks the matrices
$$u^{(i)}_{jk}=\frac{1}{n_i}\sum_{s=0}^{n_i-1}w_i^{s(j-k)}g_i^s$$
with $j,k\in\mathbb Z_{n_i}$. Each $u^{(i)}_{jk}$ is the spectral projection of $g_i$ for the eigenvalue $w_i^{k-j}$, so $u$ is a magic unitary, whose entries generate $C^*(\Gamma)$, and we obtain an embedding $\widehat\Gamma\subset S_N^+$, whose orbits are the blocks. The Haar integration being the trace at $1\in\Gamma$, we have $h(u^{(i)}_{jk})=1/n_i$, and so $d=lcm(n_1,\ldots,n_r)$.

By Fourier inversion, the model space $X(m)$ at height $m$ is the space of representations $\rho$ of $\Gamma$ on $\mathbb C^K$, with $K=md$, such that each $\rho(g_i)$ has all the $n_i$-th roots of unity as eigenvalues, with multiplicity $K/n_i$, and $G_u(m)$ is the dual of the quotient of $\Gamma$ by the intersection of the kernels of these representations. For the free products $\Gamma=\mathbb Z_{n_1}*\ldots*\mathbb Z_{n_r}$ there are no relations, and $X(m)=\prod_iU_K/(U_{K/n_i})^{n_i}$ is a product of flag manifolds. With relations, $X(m)$ is a closed subset of this product, cut out by the relations, in the same way as the flat model space of $S_N^+$, discussed in Section~\ref{sec:spaces}, is cut out by the column conditions. The universal models of these tori, and more generally of all the group duals $\widehat\Gamma\subset S_N^+$, are studied in \cite{bcc}.

\begin{question}
What are the 3 heights for the natural families of quantum permutation groups, such as the easy quantum groups, the quantum automorphism groups of graphs, and their products, free products and free wreath products? When does the above torus criterion work at height $1$?
\end{question}

\section{Integration and stationarity}\label{sec:integration}

We now characterize inner faithfulness and stationarity by integration over the model space. For $x\in X_G(m)$ we write $U_p^x$ for the evaluation of $u^{\otimes p}$ at $x$, and $T_p^x$ for the matrix of traces from Section~\ref{sec:models}. Given a probability measure $\mu$ on $X_G(m)$ we consider the averaged matrices
$$A_p=\int_{X_G(m)}T_p^x\,d\mu(x),\qquad L_p=1-\frac{A_p+A_p^*}{2}$$

\begin{theorem}\label{thm:fixed}
For any $p$ we have $L_p\geq0$, and if $\mu$ has full support, then
$$Fix(u^{\otimes p}|_{G_u(m)})=\bigcap_{x\in X_G(m)}\ker(T_p^x-1)=\ker L_p$$
In particular, the universal model is inner faithful precisely when $\ker L_p=Fix(u^{\otimes p})$ for any $p$.
\end{theorem}

\begin{proof}
By unitarity of $U_p^x$, we have the following formula, with $|Z|^2=Z^*Z$:
$$\sum_itr\left|\sum_j(U_p^x)_{ij}v_j-v_i\cdot1\right|^2=2\|v\|^2-2Re\langle T_p^xv,v\rangle$$
The left hand side vanishes precisely when $v$ is fixed by $U_p^x$, and is positive or zero. Integrating gives $L_p\geq0$, and full support and continuity show that $\ker L_p$ is the common fixed space of the matrices $U_p^x$. The Hopf image criterion and Tannakian duality give the rest, by using $u=\bar u$.
\end{proof}

Equivalently, the Haar state of $G_u(m)$ is the Ces\`aro limit of the convolution powers of the state $(tr\otimes\int_X)\pi$, see \cite{abi} for related inner linearity questions. As for stationarity, it means that $A_p$ is the orthogonal projection onto $Fix(u^{\otimes p})$, for any $p$, because these matrices consist of the moments of the generators, which span the coefficient algebra. This can be truncated, by imposing these moment equations for $p\leq q$, and at the level of the individual points, we can consider the models of order $q$, for which $T_p^x$ is the projection onto $Fix(u^{\otimes p})$ for $p\leq q$. This gives a decreasing family of spaces, starting with the $G$-balanced models at $q=1$, and is the analogue of higher flatness from \cite{ota}.

For instance, for $S_N^+$ at height $1$, write $x_{ij}$ as the projection onto a unit vector $v_{ij}\in\mathbb C^N$. At order $2$, the conditions for distinct rows and distinct columns are as follows, because the Haar integral of $u_{ij}u_{kl}$ is then $1/(N(N-1))$:
$$|\langle v_{ij},v_{kl}\rangle|^2=\frac{1}{N-1}\qquad(i\neq k,\ j\neq l)$$
For equal rows or columns the conditions follow from flatness. The value of this Haar integral is checked by \texttt{flatcheck.py}, for $N=5$. This is a concrete geometric problem, distinct from inner faithfulness. Stationarity itself is subject to an operator algebraic obstruction, as follows.

\begin{proposition}\label{prop:nostat}
If $G\subset S_N^+$ has a stationary model $\pi:C(G)\to M_K(C(X))$, of any size $K$, then the von Neumann algebra $L^\infty(G)$ is injective. In particular, for $N\geq5$ there is no stationary model for $S_N^+$, and $h_{stat}(S_N^+)=\infty$.
\end{proposition}

\begin{proof}
Since $G$ is of Kac type, $h$ is a faithful trace on $L^\infty(G)$, and since $h=(tr\otimes\int_X)\pi$, the model extends to a trace-preserving normal embedding $L^\infty(G)\subset M_K(L^\infty(X))$. There is a trace-preserving conditional expectation onto the image, and $M_K(L^\infty(X))$ is injective, so $L^\infty(G)$ is injective too. For $N\geq5$ the quantum group $S_N^+$ is not coamenable \cite{ba2}, and for Kac type quantum groups this means that $L^\infty(S_N^+)$ is not injective, see \cite{rua}.
\end{proof}

For $N\leq3$ we have $S_N^+=S_N$, and for $N=4$ there is a stationary flat model, parametrized by $SU_2$ and using the Pauli matrices, so $h_{stat}(S_4^+)=1$. For $N\geq5$, the analysis on the model space must therefore be of ergodic type: given a measure of full support, the question is whether the operators $A_p$ have the eigenvalue $1$ only on $Fix(u^{\otimes p})$.

For the group duals the situation is as follows, see \cite{bcc}. For $\Gamma=\mathbb Z_2*\mathbb Z_2$, acting on $4$ points, the model space at height $1$ is $\mathbb CP^1\times\mathbb CP^1$, and a measure on it is stationary precisely when the angle between the 2 points is uniformly distributed, so that the product of the Haar measures is not stationary. For the other free products of cyclic groups no stationary model exists, by Proposition~\ref{prop:nostat}, although almost all the points of the model space at height $1$ are faithful. It would be interesting to have a proof of this latter fact by integration, by using Theorem~\ref{thm:fixed}, and computing the averaged operators $A_p$ with the Weingarten formula on the flag manifolds.

\section{Subgroups, products and stationary heights}\label{sec:subgroups}

Let $G\subset S_N^+$ have orbit sizes with least common multiple $d$. The universal Hopf image already sees the classical subgroup and every orbit.

\begin{proposition}\label{prop:visible}
If $X_G(m)$ has a point, then $G_{class}\subset G_u(m)$, and $G_u(m)$ has the same orbits as $G$. On identifying representations with their magic matrices we have
$$X_{G_u(m)}(m)=X_G(m).$$
More generally, $G_u(m)$ contains every subgroup $H\subset G$ with the same orbits for which the height $m$ model of $H$ is inner faithful.
\end{proposition}

\begin{proof}
Put $J=G_u(m)$ and fix $\rho\in X_G(m)$. For every $i\sim_G j$, the projection $\rho(u_{ij})$ has positive rank, hence the image of $u_{ij}$ in $C(J)$ is nonzero. This gives the orbit assertion. Every point of $X_G(m)$ factors through $C(J)$, and the rank conditions for the $2$ groups now agree. The last assertion follows by pulling the $H$-balanced points of $H$ back to $G$.

For $s\in G_{class}$, the convolution $\rho\star\chi_s=(\rho\otimes\chi_s)\Delta$ has the same size as $\rho$ and is $G$-balanced. If $v$ is fixed by $J$ in degree $p$, then $T_p^\rho v=v$ and $T_p^\rho P_s^{\otimes p}v=v$. The adjoint of the contraction $T_p^\rho$ fixes $v$, so $\langle P_s^{\otimes p}v,v\rangle=\|v\|^2$. Thus $P_s^{\otimes p}v=v$. Tannakian duality gives $s\in J$.
\end{proof}

Increasing the dimension allows us to include the counit as a summand, as in \cite{cl}.

\begin{proposition}\label{prop:counit-bal}
Let $\rho\in X_G(m)$ have dimension $K=md$. There is a $G$-balanced representation $\eta$ of dimension $K^2$ containing the counit. For every finite dimensional representation $\sigma$, the $G$-balanced representation $\eta\star\sigma$ contains $\sigma$. If $\sigma$ is inner faithful, then $\eta\star(\varepsilon\oplus\sigma)$ is a single $G$-balanced inner faithful representation containing the counit.
\end{proposition}

\begin{proof}
On the conjugate Hilbert space take $\rho^\vee(a)=\rho(S(a))^t$, where $S$ is the antipode. The Kac condition makes this a $*$-representation, extending to the full algebra. Set $\eta=\rho\star\rho^\vee$. On identifying $\mathbb C^K\otimes\overline{\mathbb C^K}$ with $M_K$, the vector $I_K$ is sent by $\eta(a)$ to $\sum_{(a)}\rho(a_{(1)}S(a_{(2)}))=\varepsilon(a)I_K$ on the coefficient algebra. Hence $\eta$ contains the counit. The $G$-balance condition follows from convolution, and $\varepsilon\star\sigma=\sigma$ gives the remaining assertions.
\end{proof}

In particular, once a $G$-balanced point exists, the subgroup generated by the $G_u(r)$ over all admissible heights $r$ is exactly the subgroup generated by the Hopf images of all finite dimensional representations. Also, by Theorem~\ref{thm:convolution}, $h_{lin}(G)<\infty$ is equivalent to existence of a $G$-balanced point together with a jointly inner faithful family of representations of bounded dimension. Indeed, one can pad the latter representations to a common dimension with copies of the counit. 

Fix an admissible height $m$ and put $J=G_u(m)$. Let $r_q$ be the least positive number of points of $X_G(m)$ whose common fixed vectors agree with those of $J$ in all tensor degrees $p\leq q$. This integer exists by finite dimensionality of the direct sum over these degrees.

\begin{theorem}\label{thm:finitepoints}
The least number of $G$-balanced evaluations at height $m$ whose direct sum has Hopf image $J$ is $\sup_q r_q$, with value $\infty$ when no finite family suffices. If this number is $r<\infty$, one can choose connected real analytic strata $V_1,\ldots,V_r$ of $X_G(m)$ such that almost every tuple in $V_1\times\cdots\times V_r$ has Hopf image $J$.
\end{theorem}

\begin{proof}
The entries of the magic matrices, their projection and rank equations, and the relations of the coefficient Hopf $*$-algebra give real polynomial equations for $X_G(m)$. Indeed a matrix solution gives a $*$-representation of that coefficient algebra, hence of its full completion. The real polynomial ring in the matrix coordinates is Noetherian, so finitely many equations suffice, without a finite presentation assumption on $G$. Choose a finite stratification by connected real analytic manifolds \cite{bcr}.

A family witnessing all degrees has at least $r_q$ points for each $q$. Conversely assume $r=\sup r_q<\infty$. At each cutoff choose a witnessing tuple, repeating points to reach $r$. Finitely many products of strata cover $X_G(m)^r$, so one such product $V$ contains witnesses for unbounded cutoffs. Fix $p$. For a tuple in $V$, write the equations $U_p^{x_i}(v\otimes e_j)=v\otimes e_j$ together in one linear system in $v$, for all $i$ and all basis vectors $e_j$ of the model space $\mathbb C^{md}$. Its coefficients are real analytic in the tuple. The kernel always contains $Fix(u^{\otimes p}|_J)$ and attains precisely this space at a witness of cutoff at least $p$. Hence it does so off a proper analytic zero set, by a nonzero minor of maximal rank, with the rank-zero case automatic. A countable union of these exceptional sets is null for smooth volume in the connected manifold $V$. The fixed vector criterion in every degree gives the claimed Hopf image.
\end{proof}

Can $r_q$ grow without bound for a fixed action and height? For group duals there is a uniform bound, see \cite{bcc}.

We next characterize the existence of $G$-balanced models at some height. For a finite dimensional representation $\rho$ of $C(G)$ consider the vector of first moments $v_\rho=(tr\,\rho(u_{ij}))_{ij}$, and let $v_h=(h(u_{ij}))_{ij}$ be the corresponding vector for the Haar state. All these vectors have rational entries.

\begin{proposition}\label{prop:existence}
We have $h_{ex}(G)<\infty$ precisely when $v_h$ belongs to the convex hull of the vectors $v_\rho$, with $\rho$ ranging over the finite dimensional irreducible representations of $C(G)$. This is the case when $G$ has a finite quantum subgroup having the same orbits as $G$.
\end{proposition}

\begin{proof}
A $G$-balanced representation of dimension $K$ decomposes as $\bigoplus_ka_k\rho_k$, with $\rho_k$ irreducible of dimension $d_k$, and $v_h=\sum_k(a_kd_k/K)v_{\rho_k}$ is a convex combination. Conversely, by Carath\'eodory's theorem $v_h$ is a convex combination of finitely many vectors $v_{\rho_1},\ldots,v_{\rho_s}$. All these vectors being rational, the polytope of coefficients $c_k\geq0$ with $\sum_kc_k=1$ and $\sum_kc_kv_{\rho_k}=v_h$ is defined over $\mathbb Q$, and has a rational point. Choose $K$ such that the numbers $a_k=Kc_k/d_k$ are integers. Then $\rho=\bigoplus_ka_k\rho_k$ has dimension $\sum_ka_kd_k=K$ and $v_\rho=v_h$, so $rank\,\rho(u_{ij})=Kh(u_{ij})$ for any $i,j$, and $\rho$ is $G$-balanced. Finally, if $H\subset G$ is finite with the same orbits, the left regular representation of $C(H)$, composed with the restriction map $C(G)\to C(H)$, has as normalized trace the Haar state of $H$, whose values on the coordinates are $\delta_{i\sim j}/n_i$, as for $G$.
\end{proof}

For a group dual $\widehat\Gamma$ the finite dimensional representations are those of $\Gamma$, and by Malcev's theorem this criterion becomes the existence of a finite quotient of $\Gamma$ which is injective on the orbit subgroups \cite{bcc}. For finite quantum groups the criterion is automatic, and their model spaces are studied in Section~\ref{sec:finite}.

We turn to stationarity. Recall that a unital $C^*$-algebra is called $b$-subhomogeneous when all its irreducible $*$-representations have dimension at most $b$. We use the standard polynomial criterion: this is equivalent to the vanishing of the alternating polynomial $s_{2b}(a_1,\ldots,a_{2b})=\sum_{\sigma\in S_{2b}}\operatorname{sgn}(\sigma)a_{\sigma(1)}\cdots a_{\sigma(2b)}$. Indeed the matrix identity is the Amitsur--Levitzki theorem \cite{al}. In an irreducible representation, an identity passes to $B(H)$ by bounded strong density, where a corner of size $b+1$ violates it if $\dim H>b$.

\begin{theorem}\label{thm:balanced-stat}
For every quantum permutation group $G\subset S_N^+$ the following are equivalent:
\begin{enumerate}
\item $h_{stat}(G)<\infty$.
\item The full algebra $C(G)$ is subhomogeneous.
\item The reduced algebra $C_r(G)$ is subhomogeneous.
\end{enumerate}
In particular, finiteness of the stationary height is independent of the faithful permutation action and passes to closed quantum subgroups.
\end{theorem}

\begin{proof}
A stationary model of size $K$ satisfies the identity $s_{2K}=0$ in its image. If $a$ is a value of this polynomial on the coefficient algebra, stationarity gives $h(a^*a)=0$. Haar integration is faithful on the coefficient algebra, so $a=0$. By norm density the full algebra satisfies the identity. The same density argument passes an identity from the reduced algebra to the full algebra, since the coefficient algebra embeds in both. The reverse passage follows by taking a quotient.

It remains to construct a $G$-balanced stationary family from a bound $b$ on the irreducible dimensions. Put $L=\operatorname{lcm}(1,\ldots,b)$ and let $Y$ be the compact space of unital representations $C(G)\to M_L$. The extreme tracial states of a subhomogeneous algebra are normalized traces of irreducible representations. Indeed, the von Neumann algebra of the GNS representation of an extreme trace is a finite factor satisfying $s_{2b}=0$. A type $\mathrm{II}_1$ factor contains matrix algebras of arbitrary size, so the factor is a matrix algebra of size at most $b$. Each such representation can be repeated to dimension $L$. Consequently the barycenters of the states $tr\circ y$, $y\in Y$, contain every trace. They form a compact convex set, as the image of the probability measures on $Y$, and contain the extreme traces. Apply this to the Haar trace and choose a probability measure $\mu$ on $Y$ representing it.

The vectors $v_y=(tr(y(u_{ij})))_{ij}$ take only finitely many rational values. Their convex hull contains the rational vector $v=(h(u_{ij}))_{ij}$, since $v=\int v_y\,d\mu(y)$. The equations for convex coefficients are rational, so they have a rational solution, for example at a vertex of the solution polytope. Taking a common denominator and forming a direct sum of the corresponding evaluations gives one $G$-balanced representation $\beta$. Finally, $y\to\beta\star y$ is a continuous family of $G$-balanced representations of constant dimension, and its integrated trace is $(tr\circ\beta)\star h=h$. The pushforward of $\mu$ gives the required stationary measure. For the subgroup assertion use the quotient $C(G)\to C(H)$.
\end{proof}

For example, the Pauli model of $S_4^+$ and the subgroup assertion give finite stationary height for every closed quantum subgroup of $S_4^+$, in each of its faithful finite permutation actions.

Stationarity can be considered as well over arbitrary compact probability spaces, and is related to type I questions. Under a bounded-dimension hypothesis, as in the matrix formulation of Thoma's theorem, the tracial barycenter argument above gives a stationary model for any compact quantum group of Kac type. For permutation actions, rationality of the first Haar moments gives the additional pointwise $G$-balance. Prescribing a compact group as parameter with its Haar measure, or prescribing the smallest matrix size, puts further conditions on the model.

\begin{corollary}\label{cor:free-stat}
Let $G_1,G_2$ be nontrivial quantum permutation groups. For their free product acting on the disjoint union, the stationary height is finite exactly when both groups have order $2$. In this case it is one.
\end{corollary}

\begin{proof}
If the first coefficient algebra has dimension at least $3$, choose $a_1,a_2$ linearly independent modulo the scalars in it, and $b$ nonzero modulo the scalars in the second algebra. In the algebraic free product the $2$ elements $a_1b,a_2b$ freely generate an associative algebra. Indeed we can take vector space complements to the scalars containing the chosen letters, and distinct words give distinct tensors in the reduced word decomposition. This algebra satisfies no polynomial identity, as can also be seen by substituting distinct freely generating words in the $2$ letters into the standard polynomial. The coefficient algebra of the compact quantum free product is this algebraic free product \cite{wa1}, so Theorem~\ref{thm:balanced-stat} applies. The argument is symmetric. When both coefficient algebras have dimension $2$ they are the function algebras of $\mathbb Z_2$. Each nontrivial orbit is a $2$-point orbit with the same generating involution for that factor. Repeating such blocks and adjoining fixed points leaves the rank conditions of $\mathbb Z_2*\mathbb Z_2$ on $4$ points unchanged, and for this action there is a stationary model at height one, see \cite{bcc}.
\end{proof}

For the ordinary product on a disjoint union it is convenient to use the matrix dimensions.

\begin{proposition}\label{prop:ordinary-product}
For $G_1\times G_2$ on the disjoint union, finiteness of each of $h_{ex},h_{lin},h_{stat}$ is equivalent to finiteness of the corresponding heights for both factors. Given witnesses of dimensions $K_1,K_2$, the product has a witness of dimension $K_1K_2$ for existence and stationarity, and of dimension $K_1K_2\max(K_1,K_2)$ for inner faithfulness.
\end{proposition}

\begin{proof}
Restricting a $(G_1\times G_2)$-balanced model to the $i$-th coordinate algebra gives a $G_i$-balanced model and preserves stationarity. If its restrictions to the first factor have Hopf image $H_1$, the original family factors through $H_1\times G_2$, since the $2$ coordinate images commute. This proves descent of inner faithfulness, and the second factor is treated in the same way. Conversely, tensoring a $G_1$-balanced point with a $G_2$-balanced point gives a $(G_1\times G_2)$-balanced point, and the product of $2$ stationary measures integrates to the product Haar trace. For inner faithfulness, use the representations of the $2$ axes, with the counit on the other factor. They are jointly inner faithful because the $2$ axes generate the product: applying the coproduct followed by restriction to the first and second axes recovers the identity on the coefficient algebra of the product. Pad these representations with counits to dimension $\max(K_1,K_2)$ and apply Theorem~\ref{thm:convolution} to the $(G_1\times G_2)$-balanced point of dimension $K_1K_2$.
\end{proof}

For Cartesian actions a classical factor can multiply all the heights by a prescribed integer. Let $F$ act transitively on a finite set $Y$, and let $k$ be the order of its point stabilizers. The linear map sending a function $f$ on $F$ to its fiber sums is
$$T_F(f)_{xy}=\sum_{s:\,sy=x}f(s)\qquad(x,y\in Y).$$
Thus $T_F$ is injective exactly when the permutation matrices of the elements of $F$ are linearly independent. Regular actions always have this property. We let $G\times F$ act on the Cartesian product of the original set with $Y$.

\begin{theorem}\label{thm:regular-factor}
Suppose $T_F$ is injective. For the Cartesian action the admissible heights are exactly $km$ with $X_G(m)$ containing a point, and at these heights
$$(G\times F)_u(km)=G_u(m)\times F.$$
The stationary heights likewise are obtained by multiplying those of $G$ by $k$. In particular all $3$ minimal heights are multiplied by $k$.
\end{theorem}

\begin{proof}
Put $t=|Y|$, so the new least common multiple is $dt$. A representation of $C(G)\otimes C(F)$ decomposes over the central projections $1\otimes\delta_s$ into blocks $\rho_s$ of the first factor, initially allowing zero blocks. Fix $i,j$, set $f_{ij}(s)=\dim\rho_s(u_{ij})$ and let $l$ be the proposed product height. The magic entries are $u_{ij}\otimes\sum_{s:\,sy=x}\delta_s$. Since the orbit of $(i,x)$ has size $n_it$, the $(G\times F)$-balance condition says that $T_F(f_{ij})_{xy}=ldh(u_{ij})$ for all $x,y$. The constant function with value $ldh(u_{ij})/k$ solves this equation and is its unique solution, by injectivity. On each orbit of size $n_i$ it follows that $k$ divides $ld/n_i$. Since the integers $d/n_i$ have greatest common divisor one, $k\mid l$. Writing $l=km$, we see that every summand has dimension $md$ and belongs to $X_G(m)$. Conversely any $|F|$-tuple of such points gives a $(G\times F)$-balanced point by direct sum.

It follows that the product model factors through $G_u(m)\times F$. Using $s=1$ shows that its Hopf image contains $G_u(m)\times\{1\}$. Proposition~\ref{prop:visible} supplies the other axis $\{1\}\times F$, which proves the equality. Given a stationary measure for $G$, repeat its evaluation in all $|F|$ summands. Its trace integrates to the product Haar trace. Conversely evaluate a stationary model of the product on $a\otimes\delta_1$ and multiply by $|F|$. This gives the Haar trace of $G$ as the mean of the normalized traces of its $G$-balanced $s=1$ summands. One may identify these summands measurably with $\mathbb C^{md}$ by using local orthonormal frames of the range projections and a finite Borel partition subordinate to their charts. Their distribution is the desired measure on $X_G(m)$.
\end{proof}

For finite quantum groups the integer multiplicities of Section~\ref{sec:models} yield the behavior at all sufficiently large heights. Write $E$ for the integer matrix with columns $(E^\alpha_{ij})_{ij}$, and $b=(dh(u_{ij}))_{ij}$. Let $g$ be the positive generator of the subgroup
$$\{m\in\mathbb Z: mb\in E\mathbb Z^{\operatorname{Irr}(C(G))}\}\subset\mathbb Z.$$
The regular representation gives the element $|G|/d$ of this subgroup.

\begin{theorem}\label{thm:eventual}
For a finite quantum permutation group $G$, every admissible height is divisible by $g$. Every sufficiently large multiple of $g$ admits a stationary $G$-balanced model. Thus the $3$ sets of heights agree, outside a finite set, with the positive multiples of $g$.
\end{theorem}

\begin{proof}
Necessity follows from $Ea=mb$ for the vector of multiplicities. Set $c_\alpha=md\,d_\alpha/|G|$, so that $Ec=mb$ by the regular representation. If $g\mid m$, choose a signed integer solution $a$. The lattice $\ker(E)\cap\mathbb Z^{\operatorname{Irr}(C(G))}$ spans the real kernel, since $E$ has integer entries. Choose a lattice basis $v_1,\ldots,v_s$ and write $c-a=\sum_j t_jv_j$. Rounding each $t_j$ independently down or up with mean $t_j$ expresses $c$ as a convex combination of integer solutions. In coordinate $\alpha$ each is at distance at most $\sum_j|(v_j)_\alpha|$ from $c_\alpha$. This bound is fixed, whereas $c_\alpha$ grows linearly with $m$ and has positive slope. All these solutions therefore have entries $\geq0$ for sufficiently large $m$. Their mean is exactly the multiplicity vector required for stationarity in Section~\ref{sec:models}.
\end{proof}

Even a transitive classical group $G$ can realize any prescribed common height. Here each $G$-balanced representation is itself stationary, and the obstruction at the smaller heights is an integer obstruction in the permutation equations, cf. \cite{mn}.

\begin{theorem}\label{thm:allclassical}
For every integer $k\geq1$ there is a faithful transitive classical permutation action of a group $G$ whose $G$-balanced points exist at precisely the positive multiples of $k$. Every such point is a multiple of the representation of $C(G)$ containing each evaluation once. In particular $h_{ex}=h_{lin}=h_{stat}=k$.
\end{theorem}

\begin{proof}
First take $k=q$ a prime power, put $V=(\mathbb F_{q^2},+)$ and $G=V\rtimes\mathbb F_{q^2}^{\times}$. Act on the left cosets of the translation subgroup $H=(\mathbb F_q,+)$. Its conjugates are all the lines through zero in the plane $V$ over $\mathbb F_q$. Their intersection is trivial, so the transitive action is faithful. Each fiber of the condition $gx=y$ is a left coset of the stabilizer of $x$. Varying $x,y$ therefore gives every affine line in each left coset of $V$ in $G$, identifying that coset with $V$ by translation.

Write $f(g)$ for the multiplicity of the evaluation at $g$. $G$-balance at height $m$ says that every line has sum $m$. In one coset of $V$, summing over a parallel class gives total $qm$. Through a given point $v$ there are $q+1$ lines. They cover all the other points exactly once, whence
$$(q+1)m=qm+qf(v).$$
Thus the unique real solution is the constant $m/q$. The integer solutions occur precisely when $q\mid m$, and all of them yield the Haar trace. The case $q=2$ is the action of $A_4$ on $6$ points.

For general $k$ take the Cartesian product of these actions for its prime power factors. To see uniqueness in the product, consider the linear map sending a function on $G$ to the array of its sums on the fibers $gx=y$. The line count with $m=0$ shows that this map is injective for each factor. The corresponding map for a Cartesian product is their tensor product, hence is injective too. Every point stabilizer now has order $k$, so the constant $m/k$ is the unique solution. For $k=1$ any regular action works.
\end{proof}

The classical actions just constructed have injective $T_F$. Thus Theorem~\ref{thm:regular-factor} applies to any quantum permutation action and every multiplier $k$. The resulting action is transitive whenever the original action is transitive. The program \texttt{subgroup\_heights.py} verifies the injectivity of $T_F$ for the action of $A_4$ on $6$ points, by computing the rank of the fiber-sum matrix over $\mathbb F_5$.

For infinite quantum groups with subhomogeneous algebra the stationary heights can have their own divisibility condition. Here is a general form of the lattice argument. Suppose the dimensions of the irreducible representations are at most $b_0$. In the disjoint union of the compact representation spaces in dimensions $1,\ldots,b_0$, group the points by their dimension $l_t$ and rank matrix $E_t$. This gives finitely many open and closed sets $Y_t$. Write $\mathcal P_h$ for the set of vectors
$$p_t=\mu(Y_t),\qquad h=\int tr\circ\rho\,d\mu(\rho),$$
where $\mu$ runs through the probability measures on this union. The extreme trace argument of Theorem~\ref{thm:balanced-stat} shows that $\mathcal P_h$ is nonempty. Retain the indices $t$ for which $p_t>0$ for some such vector, and write $E_h$ for the matrix with these columns $E_t$.

\begin{theorem}\label{thm:haar-lattice}
In dimension $K=md$ stationarity is equivalent to the condition
$$\mathcal P_h\ \cap\ conv\left\{\left(\frac{l_t a_t}K\right)_t:
  a_t\in\mathbb N,\ E_h a=mb\right\}\neq\emptyset,$$
where $b=(dh(u_{ij}))_{ij}$ and zero multiplicities are allowed. The stationary heights are eventually exactly the positive multiples of the positive generator of
$$\{m\in\mathbb Z:mb\in E_h\mathbb Z^{\{t\}}\},$$
which is the group of the heights admitting signed integer multiplicities.
\end{theorem}

\begin{proof}
Each balanced representation of dimension $K$ is conjugate to a direct sum of representations from these small dimensions, initially using all indices. The possible multiplicity vectors are finite in number. The disjoint union over these vectors of the products of the $Y_t$ with the conjugating unitary group is compact and maps continuously onto $X_G(m)$. Any stationary measure lifts to it, since the pushforwards form a compact convex set containing every point mass. Sampling a summand with probability its dimension divided by $K$ gives a representing measure for $h$. Its masses give the asserted convex combination, and discarded indices occur with probability zero.

Conversely sample a multiplicity vector according to the given convex combination. In its direct sum sample the $a_t$ points of each type with the conditional distribution of $\mu$ on $Y_t$, independently. Types of mass zero are never needed. The rank equations give balance and the prescribed mean dimension proportions give the Haar trace.

Finally by averaging finitely many representing measures we can take $p_t>0$ on every retained index. The real vector $c_t=Kp_t/l_t$ satisfies $E_hc=mb$. The subgroup in the statement is nonzero by Theorem~\ref{thm:balanced-stat}. Whenever a signed integer solution exists, the rounding argument of Theorem~\ref{thm:eventual} expresses $c$ as a mean of integer solutions at bounded distance from $c$. All are $\geq0$ for large $m$, which gives the result.
\end{proof}

The following example separates all $3$ heights, with a factorial growth for the last one. We use the affine symmetric group
$$\Gamma_n=L\rtimes S_n,\qquad L=\{a\in\mathbb Z^n:\sum_i a_i=0\}.$$
Take the $n-1$ adjacent transpositions and the affine reflection $(e_1-e_n,(1\,n))$. These involutions generate $\Gamma_n$, since we recover the translation $e_1-e_n$ and its conjugates. Use the corresponding $n$ Fourier blocks of size $2$, as in Section~\ref{sec:models}.

\begin{theorem}\label{thm:affine}
For $G=\widehat{\Gamma_n}\subset S_{2n}^+$, $n\geq3$, we have
$$\big(h_{ex}(G),h_{lin}(G),h_{stat}(G)\big)=\left(1,n-1,\frac{n!}{2}\right).$$
The $3$ sets of heights are respectively all positive integers, all integers at least $n-1$, and all positive multiples of $n!/2$.
\end{theorem}

\begin{proof}
Balance means trace zero on the indicated involutions. The sum of the trivial and sign characters gives existence. For $z\in\mathbb T$ of infinite order consider
$$(a,s)\ \longrightarrow\ diag(z^{a_1},\ldots,z^{a_n})P_s,$$
where $P_se_i=e_{s(i)}$. This is a faithful group representation. Each generator has trace $n-2$, so adjoining $n-2$ copies of the sign character gives a balanced point in dimension $2n-2$. Adding trivial-sign pairs gives all larger even dimensions.

Conversely, decompose a representation of dimension less than $2n-2$ into weight spaces for $L$. A weight is represented by $t\in\mathbb T^n$ modulo common scalars. If $H\subset S_n$ stabilizes it, then $st=\lambda_s t$ for $s\in H$, with $\lambda_s^n=1$ by taking products. Thus $H$ fixes $t^n$ coordinatewise under permutation. Suppose the weight is nontrivial on $nL$. Then $t^n$ is nonconstant, and its orbit has size at most $[S_n:H]<2n-2$. By the multinomial formula the only possible multiplicities of its coordinates are $n-1,1$. Indeed for $n\geq4$ all other nonconstant patterns have orbit size at least $\binom n2\geq2n-2$, and for $n=3$ the other size is $6$. Thus $H$ is the full point stabilizer, since a proper subgroup has index at least $2n$ in $S_n$.

The orbit therefore gives $n$ lines, each of multiplicity one by the dimension bound. A transposition exchanges $2$ lines and fixes the other $n-2$, acting on the fixed lines by the same sign, since its centralizer permutes them transitively. Its trace on this summand is $\pm(n-2)$, which cannot be canceled in the remaining dimension. Hence every balanced point in this range kills $nL$, excluding even joint inner faithfulness.

For stationarity, the mean of the normalized weight distributions on $\widehat L$ must be Haar probability, by Fourier inversion on $L$. Almost every character has trivial $S_n$-stabilizer, since the action on $L$ is faithful and proper fixed subgroups of the torus have measure zero. Positivity now implies that almost every representation in a stationary family has only free orbits of weights, so $n!$ divides its dimension. Conversely the representations induced from the characters of $L$ have dimension $n!$ and are balanced, since each generator permutes the cosets without fixed points. Their normalized traces average to the group trace under Haar probability on $\widehat L$, being zero off $L$ and the orbit averages on $L$. This proves the formula, using the same Haar argument as in \cite{bcc}.
\end{proof}

We can make these examples transitive without changing any height. We give the general construction, using the semidirect products from \cite{toral}.

\begin{theorem}\label{thm:semidirect}
Let $G$ have $r$ orbits of size $d$, indexed by the elements of a group $F$ of order $r$. Write $u^i$ for the magic matrix of the orbit $i$. Suppose $F$ acts by Hopf automorphisms $\alpha_s$ of $C(G)$ satisfying $\alpha_s(u^i_{ab})=u^{si}_{ab}$. Then the semidirect product $H=G\rtimes F$ acts transitively on $rd$ points, with the same existence, inner faithful and stationary heights as $G$, including the full sets of heights. In fact at each admissible height $m$ the universal Hopf images are related by
$$H_u(m)=G_u(m)\rtimes F,$$
with $F$ acting through the automorphisms $\alpha_s$.
\end{theorem}

\begin{proof}
On $C(G)\otimes C(F)$ use the coproduct, written on the coefficient algebra,
$$\Delta_H(x\otimes\delta_c)=\sum_{st=c}\sum_{(x)}
 (x_{(1)}\otimes\delta_s)\otimes(\alpha_{s^{-1}}(x_{(2)})\otimes\delta_t).$$
The magic matrix is $w_{ia,jb}=u^i_{ab}\otimes\delta_{ij^{-1}}$. Indeed in the coproduct the intermediate orbit is $s^{-1}i=tj$, giving the magic coproduct formula. Summing over $b$ gives the central projections, and summing over $j$ gives back the blocks of $G$, so the action is faithful. Every entry is nonzero. Haar integration is $h_G$ times uniform integration on $F$, by the displayed formula and invariance of $h_G$ under $\alpha$.

Decompose any balanced point over the central projections. Each summand has size $md$ and satisfies exactly the rank equations for $G$ at height $m$, since for each $i,s$ there is a unique $j$ with $ij^{-1}=s$. Conversely any such tuple works. The stationary measures pass both ways as in Theorem~\ref{thm:regular-factor}, by repeating a point in every summand and by taking the identity summand.

The automorphisms permute the balanced points by precomposition, so $J=G_u(m)$ is invariant under $F$. The tuple description gives the upper bound $J\rtimes F$. The identity summands give $J$ and Proposition~\ref{prop:visible} gives $F$. These generate $J\rtimes F$, since restricting the first leg of its coproduct to $J$ and the second to $F$ gives the identity on $\mathcal O(J)\otimes C(F)$.
\end{proof}

\begin{corollary}\label{cor:transitive-affine}
For every $n\geq3$ there is a transitive $H_n\subset S_{2n}^+$ with
$$h_{ex}=1,\qquad h_{lin}=n-1,\qquad h_{stat}=n!/2.$$
One point suffices at the inner faithful height.
\end{corollary}

\begin{proof}
In $\mathbb Z^n\rtimes S_n$ put $c=(1\,2\,\ldots\,n)$ and $a=(e_1,c)$. Conjugation by $a$ preserves $\Gamma_n$ and cycles the $n$ involutions of Theorem~\ref{thm:affine} in the indicated order. Indeed the last ordinary transposition acquires the translation $e_1-e_n$, and at the next step $c(e_1-e_n)=e_2-e_1$ cancels the new translation. Moreover $a^n$ is translation by $(1,\ldots,1)$, which is central. Apply Theorem~\ref{thm:semidirect} with $F=\mathbb Z_n$. For the last assertion use the faithful balanced point of dimension $2n-2$ in the identity summand, and $n-1$ trivial-sign pairs in each other summand. The first sees the whole group dual and the others contain the evaluations giving the rotations. Extra trivial-sign pairs in every summand give the same conclusion at all larger heights. The program \texttt{affine.py} checks the cyclic action and the small orbit count.
\end{proof}

\section{Finite quantum groups and homogeneity}\label{sec:finite}

In this section $G\subset S_N^+$ is finite. As in Section~\ref{sec:models}, we write $C(G)=\bigoplus_\alpha M_{d_\alpha}(\mathbb C)$, with irreducible representations $\rho_\alpha$, and $E^\alpha_{ij}=rank\,\rho_\alpha(u_{ij})$, so that $|G|=\sum_\alpha d_\alpha^2$. The $G$-balanced representations of dimension $K=md$ are, up to unitary equivalence, the representations $\rho_a=\bigoplus_\alpha a_\alpha\rho_\alpha$, where $a$ is an integer vector with entries $a_\alpha\geq0$ satisfying
$$\sum_\alpha a_\alpha E^\alpha_{ij}=Kh(u_{ij})$$
for any $i,j$. We call these vectors the allowed vectors in dimension $K$. The left regular representation is $\bigoplus_\alpha d_\alpha\rho_\alpha$, and its normalized trace is the Haar state. Thus the regular vector, given by $a_\alpha=Kd_\alpha/|G|$, is allowed precisely when it is integral, which happens precisely when $|G|$ divides $K$, by looking at the trivial representation. Also, any allowed vector satisfies $\sum_\alpha a_\alpha d_\alpha=K$, this being the dimension of $\rho_a$.

\begin{proposition}\label{prop:finite-components}
The space $X_G(m)$ is the disjoint union of the unitary orbits $O_a$ of the representations $\rho_a$, over the allowed vectors $a$. Each $O_a$ is a connected component, diffeomorphic to $U_K/\prod_\alpha U_{a_\alpha}$, of real dimension $K^2-\sum_\alpha a_\alpha^2$. The space $X_G(m)$ admits a continuous transitive action of a compact group precisely when the orbits $O_a$ are pairwise homeomorphic, and the invariant probability of such an action is stationary precisely when the average of the allowed vectors is the regular vector.
\end{proposition}

\begin{proof}
The stabilizer of $\rho_a$ in $U_K$ is its commutant, which is $\prod_\alpha U_{a_\alpha}\otimes1_{d_\alpha}$, and this gives the description of $O_a$ and its dimension. There are finitely many allowed vectors, so $X_G(m)$ is a finite disjoint union of compact connected orbits, which are therefore its components. A transitive compact action permutes the components transitively, by homeomorphisms. Conversely, if all the orbits are homeomorphic to $O_{a_1}$, then $X_G(m)\simeq O_{a_1}\times\{1,\ldots,s\}$, on which $U_K\times S_s$ acts transitively. Under a transitive compact action the $s$ components have equal mass $1/s$, and the normalized trace is constant on each of them. Thus the integrated trace is $\frac{1}{sK}\sum_a\sum_\alpha a_\alpha Tr\circ\rho_\alpha$, and by linear independence of the characters $Tr\circ\rho_\alpha$ this is the Haar state $\frac{1}{|G|}\sum_\alpha d_\alpha Tr\circ\rho_\alpha$ precisely when the average of the allowed vectors is the regular vector.
\end{proof}

The key object is the linear map $a\to\sum_\alpha a_\alpha E^\alpha$, from $\mathbb C^{Irr(G)}$ to $M_N(\mathbb C)$. Its injectivity has the following meaning, extending the condition on conjugacy classes in \cite{bcc}.

\begin{lemma}\label{lem:cocenter}
The following conditions are equivalent:
\begin{enumerate}
\item The matrices $E^\alpha$ are linearly independent.

\item Every trace on $C(G)$ is determined by its values on the coordinates $u_{ij}$.

\item The coordinates $u_{ij}$ span $C(G)$ modulo the commutator subspace $[C(G),C(G)]$.
\end{enumerate}
For a classical group these conditions mean that the permutation matrices of its elements are linearly independent, and for a group dual $\widehat\Gamma$ they mean that every conjugacy class of $\Gamma$ meets some orbit subgroup.
\end{lemma}

\begin{proof}
The traces on $C(G)$ are the linear forms $\tau_a=\sum_\alpha a_\alpha Tr\circ\rho_\alpha$, with $a\in\mathbb C^{Irr(G)}$ arbitrary, and $\tau_a(u_{ij})=\sum_\alpha a_\alpha E^\alpha_{ij}$, which gives the equivalence between (1) and (2). Since the traces are the linear forms vanishing on the commutator subspace, (2) and (3) are equivalent by duality. For a classical group, the irreducible representations are the evaluations at the elements $s\in G$, and $E^s=P_s$. For a group dual $\widehat\Gamma$, with $\Gamma$ finite, the quotient of $\mathbb C[\Gamma]$ by its commutator subspace has as basis the conjugacy classes, and the coordinates on the $i$-th orbit span $\mathbb C[A_i]$, by Fourier inversion, which gives the last assertion.
\end{proof}

We can now determine the finite quantum groups whose model spaces are homogeneous at infinitely many heights. The argument is the one in \cite{bcc} for the finite group duals, except for the construction of the competing components, which is replaced here by a lattice argument.

\begin{theorem}\label{thm:finite-homogeneous}
Let $G\subset S_N^+$ be finite and nontrivial.
\begin{enumerate}
\item If the matrices $E^\alpha$ are linearly independent, the admissible matrix dimensions are the multiples of $|G|$, and in dimension $K$ the model space is the unitary orbit of $(K/|G|)\lambda$, with $\lambda$ the left regular representation. All its points have the Haar trace.

\item If the matrices $E^\alpha$ are linearly dependent, only finitely many heights have a homogeneous model space.

\item In a dimension $K$ which is a multiple of $|G|$, the model space is homogeneous precisely when the regular vector is the only allowed vector, and all its points then have the Haar trace.
\end{enumerate}
In particular, the model space is homogeneous at infinitely many heights precisely when the coordinates $u_{ij}$ span $C(G)$ modulo commutators.
\end{theorem}

\begin{proof}
(1) The regular vector is then the unique real solution of the balance equations, and it is integral precisely when $|G|$ divides $K$.

(3) For an allowed vector we have $\sum_\alpha d_\alpha a_\alpha=K$, and the Cauchy--Schwarz inequality gives $K^2\leq|G|\sum_\alpha a_\alpha^2$, with equality precisely when $a$ is proportional to $(d_\alpha)_\alpha$, that is, when $a$ is the regular vector. Thus the regular orbit has strictly larger dimension than any other component, and Proposition~\ref{prop:finite-components} gives the result.

(2) The kernel of the map $a\to\sum_\alpha a_\alpha E^\alpha$ is defined over $\mathbb Q$, so it contains a nonzero integer vector $z$. Let $K_0$ be an admissible dimension, or $K_0=0$, with allowed vector $a_0$, and let $q\geq|z_\alpha|/d_\alpha$ for any $\alpha$. In dimension $K=K_0+q|G|$ the vectors $b=a_0+q(d_\alpha)_\alpha$ and $b\pm z$ are allowed, and since
$$\|b-z\|^2+\|b+z\|^2=2\|b\|^2+2\|z\|^2$$
the corresponding 3 components cannot all have the same dimension, so the model space in dimension $K$ is not homogeneous. The admissible dimensions fall into finitely many classes modulo $|G|$, and in each class only finitely many dimensions escape this argument, applied with $K_0$ the smallest admissible dimension in that class. The last assertion follows from Lemma~\ref{lem:cocenter}.
\end{proof}

For the group duals this recovers the results in \cite{bcc}, where a construction with induced virtual characters gives the sharper bound $|\Gamma|/d-1$ for the number of homogeneous heights. For classical groups, the injectivity of the map $T_F$ in Section~\ref{sec:subgroups} is exactly condition (1), so the actions of Theorem~\ref{thm:allclassical}, such as $A_4$ on $6$ points, have all their model spaces homogeneous, every point being a multiple of the sum of all the characters. For the classical groups the homogeneity question can be decided at every height, as follows.

\begin{proposition}\label{prop:classical-homogeneous}
Let $G\subset S_N$ be a finite classical group. In any admissible dimension, the model space is homogeneous precisely when all the allowed vectors have the same entries up to permutation, and the invariant probability of any transitive compact action is then stationary. For $G=S_n$ acting on $n\geq3$ points, this happens at height $1$, and at no other height.
\end{proposition}

\begin{proof}
Here all the irreducible representations have dimension $1$, so the components are the flag manifolds $U_K/\prod_sU_{a_s}$. Permuting the multiplicities conjugates the stabilizers, and conversely the Betti numbers of such a flag manifold, given by a Gaussian multinomial coefficient, determine the multiset of its positive multiplicities, as in \cite{bcc}. As for stationarity, for $t\in G$ the convolution $\rho\to\rho\star\chi_t$ preserves the balanced representations, as in the proof of Proposition~\ref{prop:visible}, and translates the allowed vectors. Since $G$ acts transitively on itself, the average of the allowed vectors is constant, equal to $K/|G|$, which is the regular vector, and Proposition~\ref{prop:finite-components} applies.

For $G=S_n$ at height $1$ the allowed vectors are the indicator functions of the sharply transitive subsets, which all have $n$ elements, and Proposition~\ref{prop:classical} gives the stationarity. At height $m\geq2$, let $C$ be the cyclic group generated by an $n$-cycle, and $C'=\sigma C$ with $\sigma\notin C$, which is a sharply transitive subset disjoint from $C$. The allowed vectors $m1_C$ and $(m-1)1_C+1_{C'}$ have $\sum_sa_s^2$ equal to $m^2n$ and $((m-1)^2+1)n$, so the corresponding components have different dimensions.
\end{proof}

The program \texttt{finite\_models.py} computes, for small examples, the rank of the matrices $E^\alpha$, the allowed vectors, the dimensions of the components, and the homogeneity and stationarity tests above. For $S_3$ and $S_4$ acting on $3$ and $4$ points the ranks are $5<6$ and $10<24$, and at height $2$ the $3$ and $411$ components have different dimensions, while at height $1$ the $2$ and $24$ components are all flag manifolds $U_K/T^K$. For $A_4$ on $6$ points the rank is $12$, the points exist at the even heights, and the model space is the unitary orbit of a multiple of the regular representation. For the dual of $S_3$ with the orbit subgroups generated by $(12)$ and $(123)$ the rank is $3$, while for the orbit subgroups generated by $(12)$ and $(23)$ the rank is $2$, and at heights $1$ to $6$ the components have different dimensions.

Coming back to an arbitrary $G\subset S_N^+$, the block rotations from \cite{bcc} make sense as well. Let $L$ be the group of tuples $(U_1,\ldots,U_r)\in PU_K^r$, indexed by the nontrivial orbits, such that conjugating the restriction of each point of $X=X_G(m)$ to the coordinates of the $i$-th orbit by $U_i$, for any $i$, preserves $X$. The Lie algebra argument in \cite{bcc} applies without change, and shows that $L$ consists of the tuples which are constant on the parts of a partition of the set of orbits, the rotations attached to different parts being independent under the Haar measure of $L$.

\begin{proposition}\label{prop:block-moments}
Assume that $L$ acts transitively on $X$, with stationary invariant probability, and that the orbits of $i$ and $k$ belong to different parts. Then $h(u_{ij}u_{kl})=h(u_{ij})h(u_{kl})$ for any $j,l$. Moreover, for any $x=\sum_jc_ju_{ij}$ and $y=\sum_lc'_lu_{kl}$ with $|c_j|=|c'_l|=1$ and $\sum_jc_j=\sum_lc'_l=0$, the sums being over the orbits of $i$ and $k$, we have $h(xyx^*y^*)=-1/(K^2-1)$.
\end{proposition}

\begin{proof}
The elements $x,y$ are unitaries, and at every point of $X$ we have $tr\,\rho(x)=\sum_jc_jh(u_{ij})=0$, and similarly for $y$. Under the invariant probability, the points can be written as $V_1\rho V_1^*$ on the part of $i$ and $V_2\rho V_2^*$ on the part of $k$, with $V_2^*V_1$ Haar distributed. With $A=\rho(x)$ and $B=\rho(y)$ this gives $h(xy)=\int tr(AUBU^*)\,dU=tr(A)tr(B)=0$. The vectors $c$ as above span the vectors with sum $0$, so the matrix $M_{jl}=h(u_{ij}u_{kl})-h(u_{ij})h(u_{kl})$ vanishes as a bilinear form on such vectors. Its row and column sums vanish too, because $\sum_lu_{kl}=\sum_ju_{ij}=1$, so $M=0$. As for the second assertion, averaging the operator $T\to UBU^*TUB^*U^*$ over $U\in U_K$ gives an operator commuting with the unitary conjugations, which is the identity on the scalars, and whose operator trace is $|Tr(B)|^2=0$. It is therefore the multiplication by $-1/(K^2-1)$ on the traceless matrices, and applying it to $A^*$ gives $\int tr(AUBU^*A^*UB^*U^*)\,dU=-1/(K^2-1)$, which by stationarity is $h(xyx^*y^*)$.
\end{proof}

For a group dual, $x$ and $y$ can be taken to be group elements, and $h(xyx^*y^*)\in\{0,1\}$, so there is a single part, as in \cite{bcc}. In general, the second condition can hold in at most one dimension $K$, for given $x,y$. When there is a single part we have the following analogue of the block rotation theorem in \cite{bcc}.

\begin{theorem}\label{thm:diagonal-stationary}
The conjugation action of $U_K$ on $X_G(m)$ is transitive, with stationary invariant probability, precisely when $G$ is finite, $|G|$ divides $K$, and the regular vector is the only allowed vector in dimension $K$.
\end{theorem}

\begin{proof}
If the action is transitive, the normalized trace is constant on $X_G(m)$, so stationarity means that $h=tr\circ\rho$ for a point $\rho$. Since $h$ is faithful on the coefficient algebra, $\rho$ is injective on it, so this algebra is finite dimensional, and $G$ is finite. Then $\rho$ is unitarily equivalent to $(K/|G|)\lambda$, so $|G|$ divides $K$, and the model space is the orbit of the regular representation, which means that the regular vector is the only allowed vector. The converse follows from Theorem~\ref{thm:finite-homogeneous} (3).
\end{proof}

For the infinite quantum groups, the results in \cite{bcc} show that a group dual with a homogeneous model space carrying a stationary probability must be finite-by-infinite-dihedral, and this suggests the following questions.

\begin{question}
Which infinite quantum groups $G\subset S_N^+$ with subhomogeneous $C(G)$ have a homogeneous model space $X_G(m)$, carrying a stationary probability? Is the flat model space of $S_4^+$ homogeneous? Which finite quantum subgroups of $S_4^+$, and more generally which twists of finite groups, satisfy the conditions of Theorem~\ref{thm:finite-homogeneous}?
\end{question}

\section{Free products and wreath products}\label{sec:free}

For the group duals, the model spaces of the free products are products of flag manifolds, almost all of whose points are faithful \cite{bcc}. The proof uses a unitary version of the conjugation argument of Shalen \cite{shalen}, for projectively faithful representations. In this section we extend this to arbitrary quantum permutation groups. Let $G_1,G_2$ act on disjoint sets, and $G=G_1\,\hat*\,G_2$ be their free product \cite{wa1}. A pair of representations $\rho_i:C(G_i)\to M_K(\mathbb C)$ gives a representation $\rho_1*\rho_2$ of $C(G)$, and since the Haar state of $G$ restricts to those of the factors, $G$-balance means $G_i$-balance for both factors. Thus the model space of $G$ in dimension $K$ is the product of the model spaces of $G_1,G_2$ in dimension $K$.

\begin{definition}\label{def:projective}
A representation $\rho:C(G)\to M_K(\mathbb C)$ is called projectively inner faithful when it is inner faithful, and when for any nontrivial irreducible corepresentation $a\in B(H_a)\otimes C(G)$ there are orthonormal vectors $e,f\in\mathbb C^K$ such that the operator $(1\otimes e^*)(id\otimes\rho)(a)(1\otimes f)\in B(H_a)$ is invertible.
\end{definition}

For a group dual $\widehat\Gamma$, the irreducible corepresentations are the elements $g\in\Gamma$, the operator in question is the number $\langle\rho(g)f,e\rangle$, and the condition is that $\rho(g)$ is not scalar for $g\neq1$, which is projective faithfulness. In general, if the operator is invertible for one pair $(e,f)$, it is invertible for all pairs outside a proper real analytic subset of the space of orthonormal pairs, on which $U_K$ acts transitively. Thus, $C(G)$ being separable and having countably many irreducible corepresentations, by the zero set property for nonzero real analytic functions almost every orthonormal basis $e_1,\ldots,e_K$ has all its pairs $(e_p,e_q)$ with $p\neq q$ working simultaneously for all $a$.

\begin{proposition}\label{prop:regular-projective}
If $G$ is finite, any representation of $C(G)$ containing the left regular representation is projectively inner faithful.
\end{proposition}

\begin{proof}
The left regular representation $\lambda$ is faithful, hence inner faithful. Let $a$ be a nontrivial irreducible corepresentation, of dimension $n$. We have $h(a_{ij}a_{kl}^*)=\delta_{ik}\delta_{jl}/n$, $G$ being of Kac type, and $h(a_{ij})=0$. On $L^2(G)=C(G)$, with $\langle x,y\rangle=h(y^*x)$, take $e=1$ and $f=\sum_ka_{kk}^*$, which are orthogonal. The entries of the operator in Definition~\ref{def:projective} are $\langle\lambda(a_{ij})f,e\rangle=h(a_{ij}f)=\delta_{ij}/n$, so this operator is $1/n$. Normalizing $f$, and taking $e,f$ in the regular summand, gives the result.
\end{proof}

We will also need the following simple fact, where the Kac condition makes the conjugate corepresentations unitary.

\begin{lemma}\label{lem:rotation}
For a compact quantum group $H$ of Kac type and finite dimensional corepresentations $v,w$, the spaces of fixed vectors of $v\otimes w$ and of $w\otimes v$ have the same dimension.
\end{lemma}

\begin{proof}
By Frobenius reciprocity the fixed vectors of $v\otimes w$ correspond to $Hom(\bar w,v)$, and those of $w\otimes v$ to $Hom(\bar v,w)$. The conjugation $T\to\bar T$ followed by the adjoint maps $Hom(\bar w,v)$ bijectively onto $Hom(\bar v,w)$.
\end{proof}

We can now state and prove the quantum version of the conjugation argument. For $A\in B(H)\otimes M_K(\mathbb C)$ we write $A_{pq}=(1\otimes e_p^*)A(1\otimes e_q)\in B(H)$.

\begin{theorem}\label{thm:quantum-shalen}
Let $\rho_i:C(G_i)\to M_K(\mathbb C)$, with $i=1,2$, be projectively inner faithful, with $K\geq2$. Then for almost every $U\in U_K$ the representation $\rho_U=\rho_1*(U\rho_2U^*)$ of $C(G_1\,\hat*\,G_2)$ is projectively inner faithful.
\end{theorem}

\begin{proof}
By \cite{wa1}, the nontrivial irreducible corepresentations of $G=G_1\,\hat*\,G_2$ are the tensor products $w=x_1\otimes\ldots\otimes x_n$ of nontrivial irreducible corepresentations, alternately of $G_1$ and of $G_2$, and there are countably many of them. Let $H_U$ be the Hopf image of $\rho_U$, and $\Phi_U(w)=(id\otimes tr)(id\otimes\rho_U)(w)$, which is a contraction. As in the proof of Theorem~\ref{thm:fixed}, a vector $\xi$ is fixed by $H_U$ precisely when $\Phi_U(w)\xi=\xi$, and by Peter--Weyl theory, $H_U=G$ precisely when no nontrivial $w$ has such vectors. The set of $U$ for which $\det(1-\Phi_U(w))=0$ is a real analytic subset of $U_K$, so it suffices to show that it is proper, for each $w$, the countable union of these null sets being null.

For $n=1$ this follows from the inner faithfulness of $\rho_1$, and of $U\rho_2U^*$. If $x_1,x_n$ come from the same factor, then by Lemma~\ref{lem:rotation} applied to $H_U$, the fixed vectors of $w$ have the same dimension as those of $x_2\otimes\ldots\otimes x_{n-1}\otimes(x_n\otimes x_1)$, and decomposing $x_n\otimes x_1$ into irreducibles gives alternating words of length $n-1$ or $n-2$. Rotating again, we are reduced by induction to the words $w=a_1\otimes b_1\otimes\ldots\otimes a_l\otimes b_l$, with $a_j$ from $G_1$ and $b_j$ from $G_2$.

By the remarks after Definition~\ref{def:projective}, up to conjugating $\rho_1,\rho_2$ by fixed unitaries, which replaces $U$ by a translate, and $H_U$ by itself, we can assume that all the operators $(A)_{pq}$ with $p\neq q$ are invertible, for $A=(id\otimes\rho_1)(a)$ and $A=(id\otimes\rho_2)(b)$, for all nontrivial $a,b$. Let $D(t)=diag(t,1,\ldots,1,t^{-1})$, with $t\in\mathbb C^*$, and set $A_j=(id\otimes\rho_1)(a_j)$ and $B_j(t)=(1\otimes D(t))(id\otimes\rho_2)(b_j)(1\otimes D(t)^{-1})$. The entry $(p,q)$ of $B_j(t)$ carries the power $t^{\nu(p)-\nu(q)}$, with $\nu(1)=1$, $\nu(K)=-1$ and $\nu=0$ otherwise, so only the entry $(1,K)$ reaches the degree $2$. Thus the Laurent polynomial
$$\Phi(t)=(id\otimes tr)(A_1B_1(t)\ldots A_lB_l(t))$$
has degree at most $2l$, with the legs of $w$ placed as in the tensor product, and its coefficient of $t^{2l}$ is the operator $C=K^{-1}(A_1)_{K1}\otimes(B_1)_{1K}\otimes\ldots\otimes(A_l)_{K1}\otimes(B_l)_{1K}$, which is invertible. Hence $\det(1-\Phi(t))$ is a nonzero Laurent polynomial, its leading coefficient being $\det(-C)$, and it is nonzero for some $t$ with $|t|=1$, where $D(t)$ is unitary and $\Phi(t)=\Phi_{D(t)}(w)$. This proves inner faithfulness for almost every $U$.

For the compression assertion use the same calculation without taking the trace. For each word involving the second factor, the highest term is obtained by replacing each $B_j(t)$ by its $(1,K)$ block times $e_{1K}$. Every internal $A$ contributes its invertible $(K,1)$ block. Compress between an orthonormal pair $e,f$. At the left end we obtain $e^*e_1$ if the word starts with $B$, and $(1\otimes e^*)A(1\otimes e_1)$ otherwise. Either is invertible for generic $e$, using $e=e_K$ in the latter case to see that the determinant is not identically zero. At the right end the corresponding factors are $e_K^*f$ or $(1\otimes e_K^*)A(1\otimes f)$, invertible for generic $f$ by the same argument. Both marginals of a Haar orthonormal pair are uniform on the sphere, so these conditions hold simultaneously even for $K=2$. With a pair so chosen the highest coefficient is invertible. The same Laurent polynomial argument, now for the determinant of the compression, and countability finish the proof.
\end{proof}

For $2$ factors of order $2$ in dimension $2$, this is the dihedral case from \cite{bcc}. For related questions about families of Hopf algebra morphisms see \cite{chi}. Here the representations are algebra morphisms to a common matrix algebra and the proof uses only the preceding compression argument. For finite factors we obtain the following analogue of the flag manifold results in \cite{bcc}.

\begin{theorem}\label{thm:free-finite}
Let $H_1,\ldots,H_r$, with $r\geq2$, be nontrivial finite quantum permutation groups acting on disjoint sets, and $G=H_1\,\hat*\,\ldots\,\hat*\,H_r$. In an admissible dimension $K$, the model space of $G$ is the product of the model spaces of the factors, and its components are the products of the unitary orbits in Proposition~\ref{prop:finite-components}. On every component whose factors contain the regular representations of the $H_i$, almost every point is inner faithful. Thus $h_{lin}(G)<\infty$, while $h_{stat}(G)=\infty$, unless $r=2$ and $|H_1|=|H_2|=2$.
\end{theorem}

\begin{proof}
The first assertions follow from the above remarks, and Proposition~\ref{prop:finite-components}. On a component as in the statement, write the points as $(V_i\rho_iV_i^*)_i$, with the relative unitaries $V_1^*V_i$ independent and Haar distributed under the invariant probability. By Proposition~\ref{prop:regular-projective} the representations $\rho_i$ are projectively inner faithful, and applying Theorem~\ref{thm:quantum-shalen} successively to $H_1\,\hat*\,H_2$, then to $(H_1\,\hat*\,H_2)\,\hat*\,H_3$, and so on, together with Fubini's theorem, gives the inner faithfulness of almost every point. The orbit sizes divide the orders $|H_i|$, so the dimension $K=lcm_i|H_i|$ is admissible, and contains such a component, which gives $h_{lin}(G)<\infty$. Finally, $G$ is the free product of $H_1$ and $H_2\,\hat*\,\ldots\,\hat*\,H_r$, and Corollary~\ref{cor:free-stat} gives the assertion on $h_{stat}$.
\end{proof}

The simplest genuinely quantum examples are the free products of symmetric groups, such as $S_3\,\hat*\,S_3\subset S_6^+$, with the dimension $K=6$. The program \texttt{freeconj.py} checks Proposition~\ref{prop:regular-projective} for the regular representation of $S_3$, whose operators in Definition~\ref{def:projective} vanish for the pairs of standard basis vectors, and are invertible for random orthonormal pairs. It then computes the fixed vectors of the Hopf image of $\rho_U$, as $\ker(1-Re\,T_p)$, in degrees $p\leq4$. At $U=1$ their dimensions are $2,8,40,224$, the model factoring through a diagonal copy of $S_3$, while at a random $U$ they are $2,6,22,90$. These are the ranks of the partition vectors $\xi_\pi$ with monochromatic blocks and no crossings between blocks of different colors, which are fixed by $S_3\,\hat*\,S_3$, so the model is inner faithful up to degree $4$, as predicted by Theorem~\ref{thm:free-finite}.

For the group duals there is also a converse in the setting of \cite{bcc}: the universal model of a free product in dimension $K$ is inner faithful precisely when both factors have projectively faithful balanced representations in dimension $K$ \cite{bcc}. The proof uses the structure of the normal subgroups of free groups, and has no obvious quantum analogue. We are led to the following questions.

\begin{question}
Is projective inner faithfulness of balanced representations of the factors necessary for the inner faithfulness of the universal model of $G_1\,\hat*\,G_2$ in a given dimension? Can Theorem~\ref{thm:free-finite} be proved by computing the averaged operators of Theorem~\ref{thm:fixed} with the Weingarten formula on the flag manifolds?
\end{question}

We can remove the projectivity assumption at the price of increasing the matrix size. The point here is that the same pair of vectors can be used for all the irreducible corepresentations.

\begin{theorem}\label{thm:stabilize}
Let $\sigma:C(G)\to M_L(\mathbb C)$ be inner faithful. Then $\varepsilon\oplus\sigma^{\oplus L}$ is projectively inner faithful. If $G$ has a balanced point of size $K$, it has a projectively inner faithful balanced point of size $K^2(1+L^2)$.
\end{theorem}

\begin{proof}
Let $a$ be a nontrivial irreducible unitary corepresentation. The operator
$$T_a=(id\otimes tr\circ\sigma)(a)$$
has no fixed vector other than zero. Indeed the sum of squares argument in Theorem~\ref{thm:fixed} works for $a$ itself, and the stabilizer of any such vector would contain the Hopf image of $\sigma$. In particular $1-T_a$ is invertible.

Realize $\sigma^{\oplus L}$ as $\sigma\otimes 1_L$, put $\Omega=L^{-1/2}\sum_i e_i\otimes e_i$, and let $e_0$ span the counit summand. With $e=(e_0+\Omega)/\sqrt2$ and $f=(e_0-\Omega)/\sqrt2$ we have
$$(1\otimes e^*)(id\otimes(\varepsilon\oplus\sigma^{\oplus L}))(a)(1\otimes f)=(1-T_a)/2.$$
This proves the first assertion. For the second, convolve on the left by the representation $\eta$ of Proposition~\ref{prop:counit-bal}. The resulting representation is balanced and contains the preceding one as a summand.
\end{proof}

\begin{corollary}\label{cor:free-linear}
A finite free product of quantum permutation groups admits a single inner faithful matrix representation precisely when each factor does. For the disjoint union action the same equivalence holds for a single balanced inner faithful matrix representation at some height.
\end{corollary}

\begin{proof}
For the forward implications restrict to each factor. A proper Hopf image there would give a proper quotient of the free product, by taking its free product with the remaining factors. Balance restricts to balance. Conversely apply Theorem~\ref{thm:stabilize} to each factor, take multiples to reach a common dimension, and use Theorem~\ref{thm:quantum-shalen} successively. A multiple contains the original representation, so the compression property is preserved.
\end{proof}

The distinction between a single representation and a family is relevant here, in view of the question following Theorem~\ref{thm:finitepoints}.

We now turn to the free wreath products. Let $G\subset S_N^+$, and consider the free wreath product $W=G\wr_* S_r^+$ of Bichon \cite{bicw}, acting on $r$ copies of the given set. We write $v$ for the outer magic unitary and $u^{(i)}$ for the $r$ copies of $u$. Thus
$$w_{ia,jb}=u^{(i)}_{ab}v_{ij},\qquad [u^{(i)}_{ab},v_{ij}]=0.$$
The defining relations are those of the copies of $C(G)$, those of $C(S_r^+)$, and these commutations. The orbits have sizes $rn_a$, as one sees by using the outer permutations and the copies of $G$ acting separately. Thus the new least common multiple is $rd$.

\begin{theorem}\label{thm:wreath-generation}
For $r\geq5$ and any quantum permutation group $G$ we have
$$G\wr_* S_r^+=\langle S_r^+,G^{(1)}\rangle,$$
where $G^{(1)}$ acts on the first copy, fixing all the other points.
\end{theorem}

\begin{proof}
We identify the space of $w^{\otimes p}$ with $(\mathbb C^r)^{\otimes p}\otimes(\mathbb C^N)^{\otimes p}$, by grouping the outside indices together. By invariance under $S_r^+$ any joint fixed vector has a unique expansion
$$z=\sum_{\pi\in NC(p)}\xi_\pi^{(r)}\otimes z_\pi,$$
where the coordinates of $\xi_\pi^{(r)}$ are $1$ on the colorings constant on the blocks of $\pi$, and $0$ elsewhere. For a set $B$ of legs let $P_B$ be the orthogonal projection on the fixed vectors of $G$ on these legs, taken in their original order, tensored with the identity elsewhere. We claim that
$$P_Bz_\pi=z_\pi\qquad(B\in\pi).$$

Proceed by induction on the size of $B$. Take the outer color $1$ exactly on $B$, and vary the colors on $L=\{1,\ldots,p\}-B$ among $2,\ldots,r$. Invariance under $G^{(1)}$ gives
$$\sum_{\lambda\in NC(L)}\xi_\lambda^{(r-1)}\otimes
 (1-P_B)\sum_{\substack{\sigma\in NC(B)\\ \lambda\sqcup\sigma\in NC(p)}}z_{\lambda\sqcup\sigma}=0.$$
Since $r-1\geq4$, the outside vectors are linearly independent. For any $\sigma$ with at least $2$ blocks, the induction hypothesis gives invariance on each block of $\sigma$. These conditions put the coefficient in the tensor product of the corresponding fixed spaces, with the legs in their prescribed places. This implies invariance on $B$, since $\sigma$ is noncrossing. Indeed one can remove an interval block, using its fixed vector equation, and continue. This argument does not interchange any $2$ coefficients of $C(G)$. Only $\sigma=\{B\}$ remains, proving the claim, including the initial case of a singleton.

Finally each resulting term is fixed by $W$. To see this directly, take an interval block of $\pi$ with inner fixed tensor $t$. On its legs the outer input index is a common $j$. In a product of the entries $w_{i_s a_s,j b_s}$ $2$ consecutive distinct output indices give zero, by bringing the $2$ projections of column $j$ together. When all the output indices are $i$, the inner equation for $t$ gives $t$ times $v_{ij}$, and summing over $j$ removes this projection. Removing the interval blocks successively gives the assertion, first for products of inner fixed tensors and then by linearity. This is the fixed vector description by decorated noncrossing partitions of \cite{lt}. Tannakian duality gives the formula.
\end{proof}

\begin{theorem}\label{thm:wreath-height}
For any $r\geq1$, the existence heights of $W$ are exactly those of $G$. At any such height $m$, writing $J=G_u(m)$, we have
$$W_u(m)\subset J\wr_* S_r^+.$$
For $r\geq5$ we have equality whenever some point of $X_G(m)$ contains a character. In particular if $X_G(1)$ has such a point then
$$h_{lin}(G\wr_* S_r^+)=h_{lin}(G)\qquad(r\geq5).$$
Without the character assumption, for $r\geq5$ the $2$ inner faithful heights are finite simultaneously. For $r\geq5$ we always have $h_{stat}(W)=\infty$.
\end{theorem}

\begin{proof}
Put $K=md$. In a balanced model of size $rK$, each $v_{ij}$ has rank $K$, by summing over $b$. On its range the $i$-th copy is a point of $X_G(m)$, by the rank formula for $w$. Decomposing along row $i$ shows that this entire copy factors through $C(J)$, which gives the inclusion. Conversely take $r$ cyclic shifts for the outer permutation. On the summand of size $K$ for each shift, use any $r$ points of $X_G(m)$ for the copies of $G$. Each pair $i,j$ occurs just once, so their direct sum is balanced. In particular on the identity summand the model contains any chosen free product of $r$ points in dimension $K$.

Suppose that one point contains a character. By translation we can take it to contain $\varepsilon$. We first show that $W_u(m)$ contains $S_r^+$. For a flat point $y$ of $S_r^+$ use the representation given by
$$w_{ia,jb}\ \longrightarrow\ \rho(u_{ab})\otimes y(v_{ij})$$
with $\rho$ this point of $G$. It is balanced and contains $y$ acting on the outer indices. Use now the inner faithfulness of the universal flat model of $S_r^+$ \cite{bgp,bcf}.

To recover $J^{(1)}$ we must allow for the fact that a counit line need not be invariant under an arbitrary point on the first copy. Let $z$ be a fixed vector of $W_u(m)$, and expand it as in Theorem~\ref{thm:wreath-generation}. We prove the same claim for $J$, ordering the blocks $B$ by the pair
$$(\max B-\min B,|B|)$$
in lexicographic order. In the identity summand above take an arbitrary point $x$ on copy $1$, and $\rho$ on all the others. Color precisely $B$ by $1$. The operator acting on the inner indices depends only on $B$, since all other colors carry the same $\rho$. Thus by independence on $r-1$ colors, for each $\lambda\in NC(L)$, $L=\{1,\ldots,p\}-B$, it fixes
$$\sum_{\substack{\sigma\in NC(B)\\ \lambda\sqcup\sigma\in NC(p)}}z_{\lambda\sqcup\sigma}$$
with every auxiliary vector. Here and below the operator is the ordered product of the matrices of $x$ and $\rho$ on their respective legs.

Choose any unit auxiliary vector $e$, conjugating $\rho$ so that $e$ spans a counit line. On input and output $e$, all the $\rho$ legs before $\min B$ and after $\max B$ disappear. Fix $\lambda$ for which $\lambda\sqcup\{B\}$ is noncrossing. In that case every leg strictly inside a gap of $B$ belongs to a block wholly inside that gap. Each such block has smaller span and its coefficient is $J$-fixed there by induction. Since $\rho$ factors through $J$, the whole gap can be removed by the interval block argument. This works for every term of the sum. All the proper splittings of $B$ can now be removed as well, since each of their blocks precedes $B$ in our order. We are left with the fixed vector equation on $B$ for $z_{\lambda\sqcup\{B\}}$, compressed to $e$ in the auxiliary space. This holds for every $e$, keeping $x$ fixed, so polarization gives the full equation for $x$. Varying $x$ gives the claim for $J$. The preceding theorem now gives equality.

A character summand at height one persists by repetition. In general if $G_u(m)=G$, the height $m^2d$ admits a counit summand by Proposition~\ref{prop:counit-bal}, and still has full Hopf image by repetition. Conversely if $J$ is proper, so is $J\wr_*S_r^+$, as is seen by restricting to the first copy. Finally $S_r^+\subset W$ gives the last assertion by Theorem~\ref{thm:balanced-stat}.
\end{proof}

\begin{corollary}\label{cor:reflections}
For $s\geq2$ and $r\geq5$, in the action on $rs$ points the quantum reflection group $H_r^{s+}=\mathbb Z_s\wr_*S_r^+$ has heights $(1,1,\infty)$. The same holds for $S_s^+\wr_* S_r^+$. For the hyperoctahedral group $H_r^+$, Question 4.4 of \cite{toral} has a positive answer for $r\geq5$.
\end{corollary}

\begin{proof}
Use the regular action of $\mathbb Z_s$, respectively the cyclic Latin square and the universal flat model of $S_s^+$. For the last assertion the classical signed permutations contain the sign on the first coordinate. The Fourier torus with $2$ pair blocks contains the ordinary $2$-pair torus of $S_r^+$, by imposing the permutation relations. Together with $S_r$ this generates $S_r^+$ by \cite[Theorem 4.2]{toral}. Now apply Theorem~\ref{thm:wreath-generation} with $G=\mathbb Z_2$.
\end{proof}

For a classical $G$ the formula gives $h_{ex}(W)=h_{lin}(W)=h_{ex}(G)$ for $r\geq5$, since every point of $G$ contains a character. Taking the transitive actions of Theorem~\ref{thm:allclassical} gives transitive quantum permutation groups with heights $(k,k,\infty)$ for every $k$.

\begin{question}
Does the generation formula hold for $r=4$? Does the equality of the Hopf images in Theorem~\ref{thm:wreath-height} hold without a character summand?
\end{question}

\section{Tangent vectors and curves}\label{sec:tangent}

The fixed vector criterion of Theorem~\ref{thm:fixed} involves all the points of the model space at once. We now use instead the points close to a classical one. The starting point is the following simple observation.

\begin{theorem}\label{thm:general}
Let $G\subset S_N^+$, and let $\theta\to\rho_\theta$ be a differentiable family of representations $C(G)\to M_K(\mathbb C)$, whose Hopf images are contained in a quantum subgroup $H\subset G$. Then for any $v\in Fix(u^{\otimes p}|_H)$ and any $\eta\in\mathbb C^K$ we have
$$\frac{d}{d\theta}\rho_\theta(u^{\otimes p})(v\otimes\eta)=0$$
In particular, if the derivatives at the classical points of the curves of $G$-balanced representations have common kernel $Fix(u^{\otimes p})$ on the space of vectors fixed by the classical points of $X_G(m)$, for any $p$, then $G_u(m)=G$.
\end{theorem}

\begin{proof}
The first assertion follows by differentiating $\rho_\theta(u^{\otimes p})(v\otimes\eta)=v\otimes\eta$. For the second one, the classical points and the curves are in the model space, so the fixed vectors of $G_u(m)$ are fixed by the classical points, and are in the kernels of the derivatives, so they are fixed by $G$, and we conclude by Tannakian duality.
\end{proof}

For $S_N^+$, the simplest curves come from representations of size $2$, which can be described as follows. Recall that the characters of $C(S_N^+)$ are the evaluations $\chi_g$ at the permutations $g\in S_N$, with permutation matrices $P_g=(\delta_{jg(i)})_{ij}$, which satisfy $P_gP_h=P_{hg}$.

\begin{proposition}\label{prop:size-two}
Given $\sigma,\nu\in S_N$ and projections $r_i\in M_2(\mathbb C)$ of rank one, constant on the cycles of $\nu^{-1}\sigma$, the following formula defines a representation of $C(S_N^+)$:
$$\rho(u_{ij})=r_i\delta_{j\sigma(i)}+(1-r_i)\delta_{j\nu(i)}$$
Conversely, any representation $\rho:C(S_N^+)\to M_2(\mathbb C)$ with $\dim\rho(u_{ij})\leq1$ for any $i,j$ is of this form, with $\sigma(i)\neq\nu(i)$ for any $i$, and can be completed by $N-2$ characters into a flat representation of size $N$.
\end{proposition}

\begin{proof}
The column $j$ of the above matrix contains $r_{\sigma^{-1}(j)}$ and $1-r_{\nu^{-1}(j)}$, and these are complementary projections precisely when $r$ is constant on the cycles of $\nu^{-1}\sigma$, which gives the first assertion. Conversely, by taking traces in $\sum_j\rho(u_{ij})=1$, each row contains exactly 2 nonzero entries, which are complementary projections of rank one, and the same holds for the columns. Thus the bipartite graph of the nonzero entries is a disjoint union of even cycles, and it decomposes into 2 perfect matchings $\sigma,\nu$, which gives the formula, with $r_i=\rho(u_{i\sigma(i)})$. The completion follows from Theorem~\ref{thm:completion}, applied with $G_{class}=S_N$.
\end{proof}

Such a representation consists of the 2 characters given by $\sigma,\nu$, glued along a projection on each cycle of $\nu^{-1}\sigma$, and moving these projections gives curves of representations. Up to translation we can assume $\sigma=id$, and with $\nu=g$ the curve passes at $\theta=0$ through $\chi_{id}\oplus\chi_g$. The derivatives are as follows.

\begin{definition}\label{def:tangent}
Let $g\in S_N$, and $x:\{1,\ldots,N\}\to\mathbb C$, constant on the cycles of $g$, and zero on its fixed points. The tangent operator associated to $(g,x)$ is
$$D_{g,x}=\sum_{t=1}^p1^{\otimes(t-1)}\otimes d_{g,x}\otimes P_g^{\otimes(p-t)}$$
acting on $(\mathbb C^N)^{\otimes p}$, where $d_{g,x}=X(1-P_g)$, with $X$ the diagonal matrix of $x$.
\end{definition}

In coordinates, $d_{g,x}=(x_i(\delta_{ij}-\delta_{jg(i)}))_{ij}$. For instance, if $g$ exchanges $a,b$ and $x$ is the indicator function of $\{a,b\}$, then $d_{g,x}=ff^*$ with $f=e_a-e_b$. We denote by $F_p$ the space of $S_N$-invariant vectors of $(\mathbb C^N)^{\otimes p}$, and by $E_p\subset F_p$ the space of $S_N^+$-invariant ones. The operators $D_{g,x}$ are linear in $x$, and in degree $p=1$ we simply have $D_{g,x}=d_{g,x}$. In general, their main properties are as follows, the spaces $E_p$ being spanned, for $N\geq4$, by the vectors associated to the noncrossing partitions, and the spaces $F_p$ by the vectors associated to all partitions.

\begin{proposition}\label{prop:tangent}
The tangent operators have the following properties:
\begin{enumerate}
\item $D_{g,x}$ is a combination of $(1,2)$ entries of derivatives at $\theta=0$ of curves $\rho_\theta(u^{\otimes p})$ as above.

\item $TD_{g,x}=D_{g,x}T$ for any $T\in Hom_{S_N^+}(u^{\otimes p},u^{\otimes q})$. In particular, $D_{g,x}$ vanishes on $E_p$.

\item If $x$ is constant on the points moved by $g$, with value $y$, then $D_{g,x}=y(1-P_g^{\otimes p})$, which vanishes on $F_p$.

\item Relabeling the points by $\sigma\in S_N$ transforms $D_{g,x}$ into $D_{\sigma g\sigma^{-1},x\sigma^{-1}}$, the 2 operators being conjugate by a tensor power of a permutation matrix.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $C$ be a cycle of $g$ of length at least $2$, and consider the curve given by Proposition~\ref{prop:size-two}, with $\sigma=id$, $\nu=g$, with $r_i(\theta)$ the projection onto $(\cos\theta,\sin\theta)$ for $i\in C$, and with $r_i(\theta)=e_{11}$ otherwise. At $\theta=0$ we have $\rho_0(u_{ij})=e_{11}\delta_{ij}+e_{22}\delta_{jg(i)}$, and the derivative of $\rho_\theta(u_{ij})$ at $0$ is $(e_{12}+e_{21})(\delta_{ij}-\delta_{jg(i)})$ for $i\in C$, and $0$ otherwise. In the derivative of a product $\rho_\theta(u_{i_1j_1}\ldots u_{i_pj_p})$, the factors before the derived one contribute by their $(1,1)$ entries $\delta_{i_sj_s}$, and those after it by their $(2,2)$ entries $\delta_{j_sg(i_s)}$. Thus the $(1,2)$ entry of the derivative is $D_{g,x}$, with $x$ the indicator function of $C$, and we conclude by linearity in $x$.

(2) Differentiate $T\rho_\theta(u^{\otimes p})=\rho_\theta(u^{\otimes q})T$ at $\theta=0$, and take the $(1,2)$ entries. For the second assertion, apply this to the vectors $T\in Hom_{S_N^+}(1,u^{\otimes p})=E_p$, the tangent operator being $0$ in degree $0$.

(3) Here $d_{g,x}=y(1-P_g)$, and the sum telescopes, to $y(1-P_g^{\otimes p})$.

(4) This is clear from definitions.
\end{proof}

In Hopf algebra terms, the $(1,2)$ entries of the above derivatives are linear forms $\delta$ on the algebra generated by the elements $u_{ij}$ satisfying $\delta(ab)=\varepsilon(a)\delta(b)+\delta(a)\chi_g(b)$, that is, derivations between $\chi_g$ and the counit, or skew-primitive elements of the dual. Conversely, such a derivation is determined by the matrix $d=(\delta(u_{ij}))$, and the relations $u_{ij}^2=u_{ij}$, $u_{ij}u_{ik}=0$ for $j\neq k$, and $\sum_ju_{ij}=1=\sum_iu_{ij}$ show that $d=d_{g,x}$, for some $x$ as above. The inner derivations, the multiples of $\varepsilon-\chi_g$, correspond to the operators in (3). Thus the space of outer derivations at $g\neq id$ has dimension $c(g)-1$, where $c(g)$ is the number of cycles of $g$ of length at least $2$, and there are none at the transpositions and at the cycles. The group $S_N$ acts on these spaces by conjugation, as in (4), and in the terminology of \cite{as}, this is the infinitesimal braiding of the pointed part of the dual. Derivations from the counit to itself, or to more general representations, appear in the study of L\'evy processes on $S_N^+$, see \cite{fks}.

For a quantum subgroup $G\subset S_N^+$ and $g\in G_{class}$, the derivations of $C(G)$ at $g$ are the derivations of $C(S_N^+)$ vanishing on the kernel of $C(S_N^+)\to C(G)$, so the tangent operators of $G$ are among the operators $D_{g,x}$. For the flat models of $S_N^+$, the points $g$ must have no fixed points, by Proposition~\ref{prop:size-two}. The tangent operators at different points can be combined, as follows.

\begin{proposition}\label{prop:anti}
Let $g_1,g_2\in S_N$ be commuting, and $d_i=d_{g_i,x_i}$, such that $P_{g_1}d_2=-d_2P_{g_1}$ and $P_{g_2}d_1=-d_1P_{g_2}$. Then, with $D_i=D_{g_i,x_i}$, we have
$$\{D_1,D_2\}=\sum_{t=1}^p1^{\otimes(t-1)}\otimes\{d_1,d_2\}\otimes P_{g_1g_2}^{\otimes(p-t)}$$
and so if $\{d_1,d_2\}=d_{g_1g_2,x}$ for some $x$, then $\{D_1,D_2\}$ is the tangent operator $D_{g_1g_2,x}$.
\end{proposition}

\begin{proof}
Write $D_1D_2$ and $D_2D_1$ as double sums, over the positions $s$ of $d_1$ and $t$ of $d_2$. For $s<t$ the corresponding terms of $D_1D_2$ and $D_2D_1$ have the same factors on all the legs, namely $1$ before the leg $s$, then $d_1$, then $P_{g_1}$, and $P_{g_1}P_{g_2}$ after the leg $t$, except on the leg $t$ itself, where the factors are $P_{g_1}d_2$ and $d_2P_{g_1}$. Thus these terms cancel, and the same happens for $s>t$. For $s=t$ we obtain the terms $1^{\otimes(t-1)}\otimes\{d_1,d_2\}\otimes(P_{g_1}P_{g_2})^{\otimes(p-t)}$, with $P_{g_1}P_{g_2}=P_{g_1g_2}$.
\end{proof}

In Hopf algebra terms, the anticommutator is the braided commutator of the 2 skew-primitive elements, as in \cite{as}, the assumptions stating that each derivation is odd under the conjugation by the other classical point. Finally, the tangent operators control the second order behavior of the matrices $T_p$ near the classical points, as follows.

\begin{proposition}\label{prop:second}
Let $\rho_\theta$ be a curve as in the proof of Proposition~\ref{prop:tangent}, with $x$ the indicator function of a cycle of $g$, and let $v\in F_p$. Then
$$2\|v\|^2-2Re\langle T_p^{\rho_\theta}v,v\rangle=\frac{\theta^2}{2}\left(\|D_{g,x}v\|^2+\|D_{g^{-1},x}v\|^2\right)+O(\theta^3)$$
so the tangent operators measure the failure of $v$ to be fixed, at second order.
\end{proposition}

\begin{proof}
By the proof of Theorem~\ref{thm:fixed}, the left hand side is $\sum_itr|W_i|^2$, with $W_i=\sum_jU_{ij}v_j-v_i\cdot1$, where $U=\rho_\theta(u^{\otimes p})$. Since $v$ is fixed by $\rho_0$, we have $W_i=\theta W'_i+O(\theta^2)$, where $W'_i=\sum_jU'_{ij}v_j$, with $U'$ the derivative at $0$. The matrices $W'_i$ are off-diagonal, with $(1,2)$ entries the coordinates of $D_{g,x}v$, and, by the same computation as above, with $(2,1)$ entries the coordinates of $\sum_tP_g^{\otimes(t-1)}\otimes d_{g,x}\otimes1^{\otimes(p-t)}v=-P_g^{\otimes p}D_{g^{-1},x}v$, where we used $P_g^{-1}d_{g,x}=-d_{g^{-1},x}$. Since $tr|W|^2=(|\alpha|^2+|\beta|^2)/2$ for an off-diagonal matrix with entries $\alpha,\beta$, this gives the result.
\end{proof}

Thus, for a measure on the model space concentrated near the classical points, along such curves, the operator $1-Re A_p$ is to second order a positive combination of operators $D^*D$. We will see in Sections~\ref{sec:klein} and~\ref{sec:five} that at the Klein points this produces Laplacian-type operators.

\begin{question}
For which quantum groups $G\subset S_N^+$, such as the easy quantum groups, the group duals, or the quantum automorphism groups of graphs, does the criterion in Theorem~\ref{thm:general} work at height $1$, and what is the smallest height at which it works? What are the tangent operators for $O_N^+$, $U_N^+$ and their quantum subgroups?
\end{question}

\section{Klein points and rotations}\label{sec:klein}

In this section we study the tangent operators at the double transpositions of a set of $4$ points, and we show that they form a twisted version of $\mathfrak{so}_3$. Let $A=\{a,b,c,d\}$ be a set of $4$ points in $\{1,\ldots,N\}$. The double transpositions of $A$, fixing the other points,
$$g_1=(ab)(cd),\qquad g_2=(ac)(bd),\qquad g_3=(ad)(bc)$$
form together with the identity a Klein group, and we call them the Klein points of $A$. With the notation $f_{ab}=e_a-e_b$, and so on, we consider the matrices
$$d_1=\frac{f_{ab}f_{ab}^*-f_{cd}f_{cd}^*}{2},\qquad d_2=\frac{f_{ac}f_{ac}^*-f_{bd}f_{bd}^*}{2},\qquad d_3=\frac{f_{ad}f_{ad}^*-f_{bc}f_{bc}^*}{2}$$
which are the matrices $d_{g_i,x_i}$, with $x_1$ being $1/2$ on $\{a,b\}$ and $-1/2$ on $\{c,d\}$, and so on. We denote by $D_i=D_{g_i,x_i}$ the corresponding tangent operators on $(\mathbb C^N)^{\otimes p}$, by $R_i=P_{g_i}^{\otimes p}$ the corresponding permutations, and we take the indices modulo $3$.

\begin{theorem}\label{thm:klein}
The operators $D_i,R_i$ satisfy $R_iR_{i+1}=R_{i+2}$, as well as the relations
$$\{D_i,D_{i+1}\}=D_{i+2},\qquad R_iD_i=D_iR_i,\qquad R_{i+1}D_i=-D_iR_{i+1},\qquad R_{i+2}D_i=-D_iR_{i+2}$$
and the operators $X_i=D_iR_{i+1}$ are real and antisymmetric, and satisfy $[X_i,X_{i+1}]=X_{i+2}$, so they define a representation of the Lie algebra $\mathfrak{so}_3$.
\end{theorem}

\begin{proof}
The matrix $P_{g_1}$ is symmetric, maps $f_{ab}\to-f_{ab}$ and $f_{cd}\to-f_{cd}$, and exchanges $f_{ac},f_{bd}$, and also $f_{ad},f_{bc}$. Thus $P_{g_1}d_1=d_1P_{g_1}=-d_1$, and $P_{g_1}d_2P_{g_1}=-d_2$, $P_{g_1}d_3P_{g_1}=-d_3$, and the same holds for $g_2,g_3$, by symmetry. These relations pass to the tensor powers, the Klein group being abelian. Next, since we have $\langle f_{ab},f_{ac}\rangle=-\langle f_{ab},f_{bd}\rangle=-\langle f_{cd},f_{ac}\rangle=\langle f_{cd},f_{bd}\rangle=1$, we obtain $d_1d_2=vw^*/4$, with $v=f_{ab}+f_{cd}$ and $w=f_{ac}+f_{bd}$. Since $v+w=2f_{ad}$ and $v-w=-2f_{bc}$, this gives:
$$\{d_1,d_2\}=\frac{vw^*+wv^*}{4}=\frac{(v+w)(v+w)^*-(v-w)(v-w)^*}{8}=d_3$$
The relabeling $(bcd)$ maps $d_1\to d_2\to d_3\to d_1$, so $\{d_i,d_{i+1}\}=d_{i+2}$ for any $i$, and Proposition~\ref{prop:anti} gives $\{D_i,D_{i+1}\}=D_{i+2}$. Finally, the operators $D_i$ are real and symmetric, and the $R_i$ are symmetric permutation matrices, so $X_i^*=R_{i+1}D_i=-X_i$, and the above relations give $X_1X_2=D_1D_2R_1$ and $X_2X_1=-D_2D_1R_1$, so $[X_1,X_2]=D_3R_1=X_3$, and the other relations follow by symmetry.
\end{proof}

Thus $D_1,D_2,D_3$ generate a version of $\mathfrak{so}_3$ twisted by the Klein group, with anticommutators instead of commutators, as in the theory of generalized Lie algebras \cite{sch}, and the permutations $R_i$ untwist it. We have $X_i^2=-D_i^2$, so the Casimir operator of this representation of $\mathfrak{so}_3$ is the following positive operator:
$$C=D_1^2+D_2^2+D_3^2$$
Recall from \cite{ba2} that for $N\geq4$ the irreducible representations of $S_N^+$ can be labeled $r_0,r_1,r_2,\ldots$, with $r_0=1$, $u=r_0+r_1$, and $r_k\otimes r_1=r_{k-1}+r_k+r_{k+1}$ for $k\geq1$. We denote by $m_k(p)$ the multiplicity of $r_k$ in $u^{\otimes p}$. For $N=4$ we have $\dim r_k=2k+1$, by recurrence.

\begin{theorem}\label{thm:casimir}
For $N=4$, the common kernel of $D_1,D_2,D_3$ on $(\mathbb C^4)^{\otimes p}$ is $E_p$, and the Casimir operator $C$ acts on the copies of $r_k$ inside $u^{\otimes p}$ by $k(k+1)$.
\end{theorem}

\begin{proof}
In the basis of $\mathbb C^4$ formed by $f_{ad},f_{bc}$ and $h_{ad}=e_a+e_d$, $h_{bc}=e_b+e_c$, the matrices $d_3$ and $P_{g_3}$ are diagonal, with eigenvalues $(1,-1,0,0)$ and $(-1,-1,1,1)$. Thus $D_3$ is diagonal in the corresponding tensor basis, and its eigenvalue at a tensor having vectors $f$ on the legs $t_1<\ldots<t_m$ is $\sum_j(-1)^{m-j}\varepsilon_j$, where $\varepsilon_j=1$ for $f_{ad}$, and $\varepsilon_j=-1$ for $f_{bc}$. The signs $(-1)^{m-j}\varepsilon_j$ being arbitrary, and each leg carrying a vector $h$ in 2 ways, the generating series of the eigenvalues of $D_3$, with multiplicities, is $(z+2+z^{-1})^p=(z^{1/2}+z^{-1/2})^{2p}$.

By Theorem~\ref{thm:klein} we have a representation of $\mathfrak{so}_3$ by real antisymmetric matrices, which is a sum of irreducible representations $V_j$ of spin $j\in\frac{1}{2}\mathbb N$. The matrix $R_1$ anticommutes with $D_3$, so it exchanges its eigenspaces for $\pm\lambda$, and preserves its kernel. Since $X_3=D_3R_1$ satisfies $X_3^2=-D_3^2$, it follows that the eigenvalues of $iX_3$, with multiplicities, are those of $D_3$. Thus our representation has the same weights as $V_{1/2}^{\otimes2p}$, and so is isomorphic to it, and its fixed vectors form a space of dimension the Catalan number $C_p$. These fixed vectors form the common kernel of the matrices $X_i$, which is that of the matrices $D_i$, and contains $E_p$, by Proposition~\ref{prop:tangent}. Since $\dim E_p=C_p$, we obtain the first assertion.

Regarding the second assertion, $C$ acts on $V_j$ by $j(j+1)$. Since $V_{1/2}^{\otimes2}=V_0+V_1$, our representation is $(V_0+V_1)^{\otimes p}$, and the multiplicity of $V_k$ in it is $m_k(p)$, because $V_k\otimes(V_0+V_1)$ and $r_k\otimes u$ decompose in the same way. On the other hand, by Proposition~\ref{prop:tangent}, $C$ commutes with the intertwiners between the tensor powers of $u$, so it acts on all the copies of $r_k$ by the same operator $C_k$. In degree $p=k$ the spectrum of $C$ is formed by the spectra of the operators $C_j$ with $j\leq k$, with multiplicities $m_j(k)$, and also by the numbers $j(j+1)$ with $j\leq k$, with multiplicities $(2j+1)m_j(k)$. Since $m_k(k)=1$, by recurrence on $k$ the self-adjoint operator $C_k$ has $k(k+1)$ as single eigenvalue, so $C_k=k(k+1)$.
\end{proof}

The program \texttt{klein.py} checks the relations in Theorem~\ref{thm:klein}, the spectrum of $C$, and the weights of $D_3$, up to degree $5$. We can now prove the inner faithfulness of the universal flat model of $S_4^+$, by using only one curve, and Lie theory. For $N=4$ the Klein points have no fixed points, so the curves of Proposition~\ref{prop:tangent} at $g_1$ are flat.

\begin{theorem}\label{thm:four-lie}
For $N=4$, the $S_4$-invariant vectors annihilated by the tangent operator at $g_1$ associated to the indicator function of $\{a,b\}$ are the noncrossing combinations. Thus the universal flat model of $S_4^+$ is inner faithful, and $h_{lin}(S_4^+)=1$.
\end{theorem}

\begin{proof}
Let $y$ be the indicator function of $\{a,b\}$, and $z$ the constant function $1$, so that $x_1=y-z/2$. Since $D_{g_1,z}$ vanishes on $F_p$ by Proposition~\ref{prop:tangent} (3), for $v\in F_p$ with $D_{g_1,y}v=0$ we have $D_1v=0$. The relabelings $(bc)$ and $(bd)$ map $(g_1,x_1)$ to $(g_2,x_2)$ and to $(g_3,x_3)$, and $v$ is $S_4$-invariant, so we obtain $D_2v=D_3v=0$, by Proposition~\ref{prop:tangent} (4), and so $v\in E_p$, by Theorem~\ref{thm:casimir}. Now let $v$ be fixed by the Hopf image of the universal flat model. We have $v\in F_p$, because $S_4\subset G_u$, and $D_{g_1,y}v=0$, by Theorem~\ref{thm:general} applied to the curve at $g_1$, which is flat. Thus $v\in E_p$, and we conclude by Theorem~\ref{thm:fixed}.
\end{proof}

This is the infinitesimal form of the twisting result $S_4^+=SO_3^{-1}$ from \cite{bb4}: the operators $D_i$ are twisted angular momentum operators, and $r_k$ corresponds to the spin $k$ representation of $SO_3$. However, the above proof uses neither the twisting, nor the classification of the quantum subgroups of $S_4^+$. By Proposition~\ref{prop:second}, the Casimir operator is the second order term of the operators $1-Re A_p$ for measures concentrated near the Klein points, so it is the generator of a Brownian motion on $S_4^+$, twisted version of the one on $SO_3$.

Observe also that for $N=4$ the derivative captures the whole torus given by the curve. In the basis $f_{ab},f_{cd},h_{ab},h_{cd}$ the operator $D_{g_1,y}$ is diagonal, with eigenvalue proportional to the translation part $w(0)$ of the word $w$ formed by the letters $s,t$ standing for $f_{ab},f_{cd}$, in the infinite dihedral group $\mathbb Z_2*\mathbb Z_2$ acting on $\mathbb Z$ by $s(n)=1-n$ and $t(n)=-n$. For an $S_4$-invariant vector the nonzero components have an even number of letters $s$, and an even number of letters $t$, and such a word is trivial precisely when $w(0)=0$. Thus the $S_4$-invariant vectors annihilated by $D_{g_1,y}$ are those fixed by the dual of $\mathbb Z_2*\mathbb Z_2$, and we obtain that $S_4$ and this dual generate $S_4^+$.

For $N\geq5$ the Klein points of the various subsets of $4$ points produce copies of the above structure inside $S_N^+$, as follows.

\begin{theorem}\label{thm:copies}
Let $N\geq4$, let $A\subset\{1,\ldots,N\}$ have $4$ points, and let $D_1,D_2,D_3$ be the tangent operators at the Klein points of $A$. Then the common kernel of $D_1,D_2,D_3$ on $(\mathbb C^N)^{\otimes p}$ is the space of fixed vectors of the copy $S_4^+(A)\subset S_N^+$ of $S_4^+$ acting on $A$, and fixing the other points.
\end{theorem}

\begin{proof}
Decompose $(\mathbb C^N)^{\otimes p}$ as a direct sum, over the subsets $L\subset\{1,\ldots,p\}$, of the spaces $(\mathbb C^A)^{\otimes L}\otimes(\mathbb C^{A^c})^{\otimes L^c}$. The matrices $d_i$ vanish on $\mathbb C^{A^c}$, and the matrices $P_{g_i}$ act there as the identity, so the operators $D_i$ preserve each summand, and act on it as the corresponding operators for $N=4$, on the legs in $L$. The same holds for the fixed vectors of $S_4^+(A)$, whose magic unitary is the direct sum of that of $S_4^+$ and of the identity, and Theorem~\ref{thm:casimir} gives the result.
\end{proof}

For $N\geq5$ there is no global structure of this type: the sum over all the subsets $A$ of the corresponding Casimir operators commutes with $S_N$ and with the intertwiners of $S_N^+$, but is not a scalar on the irreducible representations of $S_N^+$. We will come back to this operator in Section~\ref{sec:five}.

\section{Model spaces and Latin squares}\label{sec:spaces}

In this section we discuss the geometry of the flat model space of $S_N^+$, which contains the flat model spaces of its transitive quantum subgroups. Writing the projections $x_{ij}$ as projections onto unit vectors $v_{ij}$, a point of this space is an $N\times N$ array of unit vectors of $\mathbb C^N$, taken up to phases, whose rows and columns are orthonormal bases.

\begin{definition}
A magic basis is an array $v=(v_{ij})$ of vectors of $\mathbb C^N$ whose rows and columns are orthonormal bases. We denote by $K_N$ the space of magic bases, and by $X_N=X_{S_N^+}$ the space of the corresponding arrays of projections $x_{ij}=v_{ij}v_{ij}^*$.
\end{definition}

Magic bases are also called quantum Latin squares \cite{mv}. A Latin square $L$ gives the magic basis $v_{ij}=e_{L(i,j)}$, and these are the classical points of $X_N$. For a transitive quantum group $G\subset S_N^+$, the space $X_G$ is the subspace of $X_N$ where the relations of $C(G)$ hold. The structure of $X_N$ is as follows.

\begin{proposition}\label{prop:modelspace}
The space $X_N$ is a compact real algebraic subset of $(\mathbb CP^{N-1})^{N^2}$, contained in the product $(U_N/T^N)^N$ of $N$ copies of the complete flag manifold. The naive count of its defining equations predicts the dimension $N(N-1)$, which is the dimension of the orbit of a Latin square under the conjugation by $U_N$.
\end{proposition}

\begin{proof}
A row is an orthonormal basis up to phases, which gives the inclusion in the product of flag manifolds. The ambient manifold has real dimension $2N^2(N-1)$, and the orthogonality inside the rows gives $N^2(N-1)$ real equations, and the same for the columns. However, the conditions on the last column follow from the other ones: if the rows and the first $N-1$ columns are orthonormal bases, then $\sum_ix_{iN}=\sum_i(1-\sum_{j<N}x_{ij})=1$, and $N$ projections of rank one summing up to $1$ are pairwise orthogonal. Thus there are at most $N(N-1)(2N-1)$ independent equations, and $2N^2(N-1)-N(N-1)(2N-1)=N(N-1)$. Finally, the stabilizer of a Latin square in $U_N$ is the diagonal torus $T^N$, whose orbit has dimension $N^2-N$.
\end{proof}

Thus, while each row lives in a homogeneous space, with a Haar measure, the space $X_N$ is a thin subset of the product of these spaces, cut out by the column conditions, in the same way as the complex Hadamard matrices form a thin subset of $U_N$. The evident symmetries of $X_N$ include the conjugations by $U_N$, of the permutations of the rows and columns, and of the transposition. Since the matrices $T_p^x$ are invariant under conjugation, the analysis takes place on the quotient $X_N/U_N$, for which there is no canonical measure. The local structure at the Latin squares is as follows.

For a symbol $a$ let $\sigma_a$ be the permutation sending each row to the column occupied by $a$. Write $c(s)$ for the number of cycles of a permutation, including fixed points.

\begin{theorem}\label{thm:components}
At a Latin square the real dimension of the first order deformations modulo the $U_N$-orbit is
$$2\sum_{a<b}\big(c(\sigma_a^{-1}\sigma_b)-1\big).$$
The orbit is a connected component precisely when every relative permutation $\sigma_a^{-1}\sigma_b$, $a\ne b$, is a full cycle. In particular for the cyclic square of order $N\geq2$ this happens precisely for prime $N$. The space $X_3$ is a disjoint union of $2$ flag manifolds, and $X_N$ is disconnected for every prime $N\geq5$.
\end{theorem}

\begin{proof}
After removing phases, write the tangent along row $i$ as $A_i e_a$ at the entry with symbol $a$, where $A_i$ is skew-adjoint with zero diagonal. The same description along column $j$ uses a matrix $B_j$. Fix $a<b$. The complex entries $(A_i)_{ba},(B_j)_{ba}$ must agree on the edges $j=\sigma_a(i)$ and $j=\sigma_b(i)$, by comparing the derivatives of $e_a,e_b$ and using skew-adjointness. These are all the equations for this pair. The union of the $2$ matchings has $c(\sigma_a^{-1}\sigma_b)$ connected components. A common conjugation removes one complex parameter, which proves the formula.

If there are $2$ components for some pair, rotate $e_a,e_b$ on just one component. Every row and column containing an affected entry has both affected entries, so this gives a curve of magic bases. The $2$ occurrences of the same symbol in different components now have distinct lines, so the curve leaves the orbit. Conversely if the dimension in the formula is zero, choose defining equations whose differentials span the annihilator of the orbit tangent space. Their common zero set near the point is a smooth manifold of the orbit dimension, containing the orbit. Thus the orbit is open in $X_N$, and also closed by compactness. It is connected and diffeomorphic to $U_N/T^N$.

For a cyclic square the relative permutations are translations and the number of cycles is $\gcd(N,a-b)$. At $N=3$ all the projections commute, giving Latin squares up to conjugation. The $12$ squares give $12/3!=2$ orbits because renaming the symbols is a unitary conjugation, and conjugation preserves the equality pattern. For prime $N\geq5$ one can also prescribe the $2$ matchings $1,(12)(3\ \ldots\ N)$ and complete them by Theorem~\ref{thm:completion}. Such a point lies outside the cyclic orbit.
\end{proof}

The Latin squares containing $2\times2$ subsquares have nontrivial deformations, for instance by rotating the subsquare, and \texttt{modelspace.py} finds spaces of first order deformations, modulo the orbit, of dimension $4,8,24$ for the Latin squares of order $4,5,6$ used in Section~\ref{sec:degrees}. This is reminiscent of the complex Hadamard matrices, where the Fourier matrix $F_p$ with $p$ prime is isolated \cite{haa}, and where the dimension of the space of first order deformations is the defect \cite{tz}. In fact, complex Hadamard matrices and unitary error bases produce points of $X_N$, as follows. For $N=n^2$ we identify $\mathbb C^N=M_n(\mathbb C)$, with scalar product $\langle a,b\rangle=Tr(ab^*)$.

\begin{proposition}\label{prop:points}
We have the following constructions of magic bases:
\begin{enumerate}
\item If $H\in M_N(\mathbb C)$ is a complex Hadamard matrix, with rows $H_1,\ldots,H_N$, the vectors $v_{ij}=H_i/(\sqrt NH_j)$, with the quotient taken entrywise, form a magic basis.

\item If $N=n^2$ and $W_1,\ldots,W_N$ is an orthonormal basis of $M_n(\mathbb C)$ formed by unitaries divided by $\sqrt n$, then for any $x\in U_n$ the vectors $v_{ij}=\sqrt nW_ixW_j^*$ form a magic basis.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $|H_{il}|=1$, we have $\langle v_{ij},v_{ik}\rangle=\frac1N\sum_lH_{kl}\bar H_{jl}=\delta_{jk}$ and $\langle v_{ij},v_{kj}\rangle=\frac1N\sum_lH_{il}\bar H_{kl}=\delta_{ik}$.

(2) Since $W_i^*W_i=W_iW_i^*=1/n$, we have $\langle v_{ij},v_{ik}\rangle=n\,Tr(W_ixW_j^*W_kx^*W_i^*)=Tr(W_j^*W_k)=\delta_{jk}$, and in the same way $\langle v_{ij},v_{kj}\rangle=Tr(W_iW_k^*)=\delta_{ik}$.
\end{proof}

The Fourier matrices give the orbits of the Latin squares of the corresponding abelian groups, and the continuous families of complex Hadamard matrices give curves in $X_N$. The program \texttt{modelspace.py} checks these facts on $F_4,F_5,F_6$, and on the $4\times4$ one-parameter family. The construction (2) gives the Weyl models, and for $n=2$, with the Pauli matrices, the stationary Pauli model of $S_4^+$. These are homogeneous pieces of $X_N$, parametrized by $U_n$, with a Haar measure, on which the model integrals are Weingarten integrals. Their Hopf images are twisted versions of $PU_n$ inside $S_{n^2}^+$, see \cite[Theorem 4.11]{cte} for the Weyl case, and for $n=2$ we recover $S_4^+=SO_3^{-1}$.

Here is a useful way of passing from one point to the whole family. Write $U_i=\sqrt n W_i$, so that the $U_i$ are unitary, and assume that they form an abelian group modulo scalars, with $U_1=1$. Write $\pi_x$ for the representation given by the projections onto $U_i x U_j^*$.

\begin{theorem}\label{thm:weyl-convolution}
For $x,y\in U_n$ we have
$$\pi_x\star\pi_y\simeq\bigoplus_s\pi_{xU_sy}.$$
Thus the Hopf image of a single point $\pi_x$ is that of the family restricted to the closed subgroup of $PU_n$ generated by the classes of $x$ and the $U_s$.
\end{theorem}

\begin{proof}
Equip $M_n$ with the normalized trace scalar product. The map from $M_n\otimes M_n$ to $\bigoplus_s M_n$ given by
$$A\otimes B\ \longrightarrow\ (n^{-1}A U_s B)_s$$
is unitary. Indeed $n^{-2}\sum_s U_s^* T U_s=tr(T)1$ by orthonormality, as one sees by replacing the basis by the normalized matrix units. The range of the convolution projection at $i,j$ is spanned by the $n^2$ orthonormal vectors
$$U_i x U_k^*\otimes U_k y U_j^*.$$
By projective commutativity $U_k^* U_s U_k$ is proportional to $U_s$, and the image of the range lies in $\bigoplus_s\mathbb C U_i xU_s y U_j^*$. Equality follows by dimension.

All the points with parameters $xU_{s_1}x\ldots U_{s_l}x$ therefore factor through the Hopf image. Their closure contains the identity and $x^{-1}$ by compactness and the positive powers of $x$. It is closed under $(a,b)\to aU_sb$ for every $s$, in particular under multiplication. It thus contains all the $U_s$ and is the stated closed subgroup. The coefficients depend continuously on the projective parameter, which gives the conclusion.
\end{proof}

In particular we recover the stationarity of the Weyl models, directly from the pointwise convolution formula.

\begin{corollary}\label{cor:weyl-stat}
Let $K\subset PU_n$ be any closed subgroup containing the classes of the $U_s$, and let $G_K\subset S_{n^2}^+$ be the Hopf image of the family $(\pi_x)_{x\in K}$. Then the family is stationary for $G_K$ with Haar probability on $K$. In particular $G_K$ is transitive and its $3$ heights are $1$.
\end{corollary}

\begin{proof}
Put $\phi=\int_K tr\circ\pi_x\,dx$. By Theorem~\ref{thm:weyl-convolution} we have
$$\phi\star\phi=\frac1{n^2}\sum_s\int_{K\times K}tr\circ\pi_{xU_sy}\,dx\,dy=\phi,$$
by Haar invariance. Thus in each tensor degree the averaged operator is an idempotent contraction, hence the orthogonal projection onto its fixed space. By the full support of Haar probability and the sum of squares argument of Theorem~\ref{thm:fixed}, this space is exactly the fixed space of $G_K$. Hence $\phi$ agrees with the Haar state on all monomials, proving stationarity. Every entry has Haar integral $1/n^2$ by flatness, giving the last assertion.
\end{proof}

\begin{corollary}\label{cor:one-pauli}
The universal flat model of $S_4^+$ has an inner faithful point with rational entries. In quaternion coordinates one can take
$$x=\frac{1+2i+3j+4k}{\sqrt{30}},$$
whose projection matrices have entries in $\frac1{30}\mathbb Z$.
\end{corollary}

\begin{proof}
Take the basis $1,i,j,k$ of $M_2(\mathbb C)$. In $SO_3$ the rotation given by $x$ has axis $(2,3,4)$ and twice the cosine of its angle is $4/30-2=-28/15$. It has infinite order, since a rational algebraic integer is an integer. The closed group in Theorem~\ref{thm:weyl-convolution} contains the circle about this axis and its conjugate by the half-turn about the first coordinate axis. The $2$ axes are not parallel, so their infinitesimal rotations and the bracket span $\mathfrak{so}_3$. Thus we obtain $SO_3$, and the full Pauli family is stationary. Left and right multiplication by the basis quaternions are signed permutations in these coordinates, so the projection matrices have entries in $\frac1{30}\mathbb Z$.
\end{proof}

For the Weyl basis $W_{ab}=X^aZ^b/\sqrt n$ and $x=1$ we obtain the Latin square of $\mathbb Z_n\times\mathbb Z_n$, as checked by \texttt{modelspace.py} for $n=2,3$, and so the Weyl family passes through a classical point. Its tangent vectors there are derivations between the characters of this Latin square, and so, by Section~\ref{sec:tangent}, they are combinations of translates of tangent operators $D_{g,x}$, with $g\in\mathbb Z_n\times\mathbb Z_n$ acting by translations, and of inner terms. For $n=2$ these are the Klein points, and the $3$ dimensions of $\mathfrak{su}_2$ match the $3$ Klein points, which suggests that the twisted $\mathfrak{so}_3$ of Section~\ref{sec:klein} is the Lie algebra of the Pauli family.

For $n\geq3$ the twisted $PU_n$ is a proper quantum subgroup of $S_{n^2}^+$, and the quantum group that it generates together with $S_{n^2}$ is a natural object. By the maximality conjecture for $S_N\subset S_N^+$, discussed in Section~\ref{sec:part}, this should be $S_{n^2}^+$, and this is indeed the case, by Theorem~\ref{thm:weyl-all} below, whose proof is infinitesimal, and uses the maximality at $5$ points. Since the universal flat model of $S_{n^2}^+$ contains the Latin squares and the Weyl family, a proof of this equality by integration over $U_n$, without classification results, would give the inner faithfulness of this model by analysis. In low degrees, a single generic Weyl point suffices, as follows.

\begin{theorem}\label{thm:weyl}
Let $N=9$, with the Weyl basis $W_{ab}=X^aZ^b/\sqrt3$ of $M_3(\mathbb C)$, and consider the point $x=R_1\,diag(1,w,1)R_2$ of the Weyl family, where $w=e^{2\pi i/3}$, and $R_1,R_2$ are the rational orthogonal matrices given below. For $p\leq6$, the quantum group generated by $S_9$ and by the Hopf image of $\rho_x$ has the same fixed vectors as $S_9^+$ in degree $p$, and so does the quantum group generated by $S_9$ and the twisted $PU_3$.
\end{theorem}

\begin{proof}
As in the proof of Theorem~\ref{thm:fixed}, the fixed vectors of the Hopf image of $\rho_x$ in degree $p$ form the space $\ker(T_p^x-1)$. As explained in Section~\ref{sec:part}, the fixed vectors of $S_9$ and of $S_9^+$ form the spaces $F_p\supset E_p$ spanned by the vectors $\xi_\pi$ associated to the partitions, and to the noncrossing partitions, of $\{1,\ldots,p\}$, and these vectors are linearly independent for $p\leq9$. Since $E_p\subset\ker(T_p^x-1)$, we must prove that the rank of $T_p^x-1$ on $F_p$ is the number of crossing partitions of $\{1,\ldots,p\}$, this being clear for $p\leq3$. We take $R_i=(1-S_i)(1+S_i)^{-1}$, with $S_1,S_2$ the antisymmetric matrices having entries $(1,2,3)$ and $(-1,1,2)$ above the diagonal. Then the scalar products $\langle v_{ij},v_{kl}\rangle$ lie in $\mathbb Q(w)$, and the program \texttt{weylpoints.py} reduces them modulo the prime $P=2^{31}-1$, which is $1$ modulo $3$, with $w$ mapped to a cube root of unity of $\mathbb F_P$, and the complex conjugation to $w\to w^2$. On suitable rows of the matrix of $T_p^x-1$ on $F_p$, it finds the ranks $1,10,71$ for $p=4,5,6$, which are the required values. Since the rank cannot increase by reduction modulo $P$, this gives the first assertion, and the second one follows, because the Hopf image of $\rho_x$ is contained in the twisted $PU_3$.
\end{proof}

As a check, \texttt{weylpoints.py} also finds that the point $x=1$, which is the Latin square of $\mathbb Z_3\times\mathbb Z_3$, gives rank $0$. In degree $7$ the matrices have size $877$, with expected rank $448$, and the computation becomes long. The twisted $PU_3$ alone, being a proper quantum subgroup of $S_9^+$, has more fixed vectors in some degree, and the role of $S_9$ is that of a set of classical points, as for $\langle S_N,S_4^+\rangle$ in Section~\ref{sec:five}. This computation is superseded by Corollary~\ref{cor:weyl-preview} below, which covers all degrees for the same point, and we keep it as an independent check.

We can in fact pass from the calculation to all degrees, keeping exactly the same point. We use the Weyl matrices in the generality of \cite{cte}. For a finite abelian group $H$ of order $n$ use $\Lambda=H\times\widehat H$ and the unitaries
$$U_{a,\chi}e_t=\chi(t)e_{t+a}\qquad(t\in H).$$
They form an orthonormal basis for $tr$, with $U_0=1$, and multiply according to $\Lambda$ up to scalars. The commutator pairing is nondegenerate, since an element pairing trivially with $\Lambda$ commutes with the whole matrix algebra. We denote the corresponding twist by $PU_n^\sigma$ as in \cite[Theorem 4.11]{cte}.

\begin{theorem}\label{thm:weyl-density}
For almost every $x\in U_n$, $n\geq2$, the Hopf image of the single Weyl point $\pi_x$ is $PU_n^\sigma$. A sufficient condition is that $x$ have infinite projective order and
$$Tr(U_i^*xU_jx^*)\neq0\qquad(i,j\neq0).$$
This holds for the point of Theorem~\ref{thm:weyl}.
\end{theorem}

\begin{proof}
Let $K\subset PU_n$ be the closed subgroup generated by the Weyl classes and $x$. Since $K$ is infinite, its complexified Lie algebra is a nonzero subspace of $\mathfrak{sl}_n(\mathbb C)$. It is invariant under conjugation by the Weyl matrices, whose distinct character spaces are the lines $\mathbb C U_j$, $j\neq0$, by the nondegeneracy of the commutator pairing. Thus it contains some $U_j$. Conjugating by $x$ and projecting onto the character spaces gives every $U_i$ by the displayed condition. Hence $K=PU_n$ by connectedness, and Theorem~\ref{thm:weyl-convolution} gives the result.

Each of the displayed real analytic tests is nontrivial since the conjugates of any $U_j$, $j\ne0$, span $\mathfrak{sl}_n(\mathbb C)$ by simplicity. Also, for each integer $k\geq1$ the condition that $x^k$ be scalar defines a proper real analytic subset. The exceptional sets therefore have Haar measure zero.

Finally for the point above direct calculation in $\mathbb Q(w)$ gives
$$|Tr(x)|^2=\frac{5827}{3675},\qquad
\min_{i,j\neq0}|Tr(U_i^*xU_jx^*)|^2=\frac{524932}{17364375}.$$
The first number is not an algebraic integer, whereas for finite projective order it would be a sum of roots of unity, the ratios of the eigenvalues. For the second calculation one can use $U_{ab}e_k=w^{bk}e_{k+a}$ and $|s+tw|^2=s^2-st+t^2$. The program \texttt{weyldense.py} gives the calculation with rational arithmetic.
\end{proof}

Combining with Theorem~\ref{thm:weyl-all} below, we obtain the following result.

\begin{corollary}\label{cor:weyl-preview}
For $n\geq2$ and almost every Weyl point we have
$$\langle S_{n^2},Hopf(\pi_x)\rangle=S_{n^2}^+.$$
The same holds for the point of Theorem~\ref{thm:weyl}, in every degree.
\end{corollary}

All this suggests studying the quantum groups $G\subset S_N^+$ from the bottom, by looking for those whose model spaces are controllable, with natural measures, and by proving the inner faithfulness of their universal models by integration. Proposition~\ref{prop:nostat} suggests 2 kinds of analysis. For coamenable $G$ one can hope for stationary models, with an honest Haar measure, the prototype being the twisted Lie groups, such as $S_4^+=SO_3^{-1}$ and the twisted versions of $PU_n$. For non-coamenable $G$ the analysis should be of free probabilistic type, with random rotations, asymptotic freeness \cite{voi}, and spectral measures of random walks \cite{kes}, the natural examples being the free products $G_1\,\hat*\,G_2$ from \cite{wa1}, whose model spaces are products of model spaces, and in particular the tori dual to the free products of cyclic groups, whose model spaces are products of flag manifolds, as in \cite{bcc}. See also \cite{dek} for the representations of size $2$ of these groups.

\begin{question}
For the twisted $PU_n\subset S_{n^2}^+$ coming from the Weyl family, is the flat model space the Weyl family, up to the obvious symmetries? Are the tangent vectors at the Latin square of $\mathbb Z_n\times\mathbb Z_n$ a twisted version of $\mathfrak{su}_n$, as for $n=2$? Can one also prove Theorem~\ref{thm:weyl-all} by integrating over $U_n$, with the Weingarten formula?
\end{question}

\section{Partition tensors and string operators}\label{sec:part}

From now on we focus on $S_N^+$ itself, with $N\geq4$. Recall that the fixed vectors of $S_N$ and of $S_N^+$ are spanned by the partition vectors, and by the noncrossing partition vectors \cite{ba2}:
$$F_p=span\{\xi_\pi:\pi\in P(p)\},\qquad E_p=span\{\xi_\pi:\pi\in NC(p)\}$$
Here $P(p)$ and $NC(p)$ are the sets of partitions and noncrossing partitions of $\{1,\ldots,p\}$, and $\xi_\pi=\sum_i\delta_\pi(i)e_{i_1}\otimes\ldots\otimes e_{i_p}$, with $\delta_\pi(i)=1$ when the indices are constant on the blocks of $\pi$, and $\delta_\pi(i)=0$ otherwise. The partition vectors are linearly independent for $p\leq N$, and the noncrossing ones are linearly independent for any $p$. By \cite{bgp} and Theorem~\ref{thm:fixed} we have, in any degree:
$$\bigcap_{v\in K_N}\ker(T_p^v-1)=E_p$$
A direct proof of this equality would amount to showing, directly from the magic bases, that the integrated form $v\to\int\|(1-T_p^v)\xi\|^2$ on $F_p$ vanishes exactly on $E_p$. Note that this concerns linear combinations of partition vectors, and not only individual crossing partitions. In this section we study the tensors $T_p^v\xi_\pi$, on the larger space of arrays whose rows are orthonormal bases, in order to see which information they carry.

\begin{definition}
We denote by $A\supset K_N$ the space of arrays $v=(v_{ij})$ of vectors of $\mathbb C^N$ whose rows are orthonormal bases, and for $v\in A$ we write $p_{ij}$ for the projection onto $v_{ij}$, and $T_p^v$ for the matrix with entries $tr(p_{i_1j_1}\ldots p_{i_pj_p})$. For $\pi\in P(p)$ having $|\pi|$ blocks we set
$$\Phi_\pi(v)=N^{-|\pi|}\|T_p^v\xi_\pi\|^2$$
and we write $[r_1]|\ldots|[r_k]$ for the interval partition with consecutive blocks of lengths $r_1,\ldots,r_k$.
\end{definition}

We have $\|\xi_\pi\|^2=N^{|\pi|}$, and $\sum_ap_{ia}=1$ for any $i$. The noncrossing partitions detect the magic bases, as follows.

\begin{proposition}\label{prop:partition-detection}
For $\pi\in NC(p)$ and $v\in A$ we have $\langle T_p^v\xi_\pi,\xi_\pi\rangle=N^{|\pi|}$, and so
$$\Phi_\pi(v)=1+N^{-|\pi|}\|T_p^v\xi_\pi-\xi_\pi\|^2$$
If $\pi$ has a block of size at least $2$, then $\Phi_\pi(v)=1$ precisely when $v\in K_N$. For the partition into singletons, $T_p^v\xi_\pi=\xi_\pi$ for any $v\in A$.
\end{proposition}

\begin{proof}
In the scalar product, both the row and the column indices are constant on the blocks, so each block carries a pair of labels $(i,a)$. A noncrossing partition has an interval block, whose consecutive projections $p_{ia}$ multiply to $p_{ia}$, and summing over its labels gives $\sum_{i,a}p_{ia}=N$. Removing this block and iterating gives the first formula, and the second one follows by expanding the squared norm.

Assume now $T_p^v\xi_\pi=\xi_\pi$, and choose a position in a block of size at least $2$. Give it the row index $j$, and give all the other positions the row index $i\neq j$. The corresponding coordinate of $\xi_\pi$ is $0$. In the corresponding coordinate of $T_p^v\xi_\pi$, the other $p-1$ projections are consecutive, by cyclicity of the trace, so row orthogonality forces their column labels to be equal, and the exceptional position has the same label, its block containing another position. Thus this coordinate is $\frac1N\sum_a|\langle v_{ia},v_{ja}\rangle|^2$, and its vanishing gives column orthogonality, so $v\in K_N$. Conversely, for $v\in K_N$ column orthogonality kills the products over an interval block unless its row labels are equal, in which case we get $p_{ia}$, summing to $1$ over $a$, and iterating gives $T_p^v\xi_\pi=\xi_\pi$. For the singletons, summing each column label separately only uses the row equations.
\end{proof}

Deleting a singleton block, or rotating cyclically, leaves $\Phi_\pi$ unchanged. For a word $I=(i_1,\ldots,i_r)$ we set $B_I=\sum_ap_{i_1a}\ldots p_{i_ra}$, so that $B_i=1$, and $B_{I^{rev}}=B_I^*$, with $I^{rev}$ the reversed word. The interval partitions are described by these matrices, as follows.

\begin{proposition}\label{prop:interval-coordinates}
For words $I_1,\ldots,I_k$ of lengths $r_1,\ldots,r_k$ we have
$$(T_{r_1+\ldots+r_k}^v\xi_{[r_1]|\ldots|[r_k]})_{I_1\ldots I_k}=tr(B_{I_1}\ldots B_{I_k})$$
In particular the $2$-block tensors give the normalized Hilbert-Schmidt Gram matrices of the matrices $B_I$, through the entries $tr(B_I^*B_J)$.
\end{proposition}

\begin{proof}
Each interval block has its own column label, and summing it gives $B_{I_j}$, in the correct order. Reversing the first word in the $2$-block formula gives the last assertion.
\end{proof}

The squared norms $\Phi_\pi$ can be computed with matrices of size $N^2$, independently of the degree. On $\mathbb C^N\otimes\overline{\mathbb C^N}$ consider the positive matrices
$$S_{ab}=\sum_ip_{ia}\otimes\overline{p_{ib}},\qquad M_r=\frac1N\sum_{a,b}S_{ab}^r$$
and the normalized trace $tr_{N^2}$. The row equations give $\sum_{a,b}S_{ab}=N$, and so $M_1=1$.

\begin{theorem}\label{thm:partition-norms}
Number the blocks of $\pi$ by $1,\ldots,k$, and let $b(t)$ be the block containing $t$. Then
$$\Phi_\pi(v)=N^{-k}tr_{N^2}\Big(\sum_{a_1\ldots a_k}\sum_{c_1\ldots c_k}S_{a_{b(1)}c_{b(1)}}\ldots S_{a_{b(p)}c_{b(p)}}\Big)$$
and for an interval partition, this becomes $\Phi_{[r_1]|\ldots|[r_k]}(v)=tr_{N^2}(M_{r_1}\ldots M_{r_k})$.
\end{theorem}

\begin{proof}
We have $|tr(Z)|^2=tr_{N^2}(Z\otimes\bar Z)$. Expanding $\|T_p^v\xi_\pi\|^2$, with column labels $a_j$ in the first copy and $c_j$ in the conjugate copy, and summing the row index at each position $t$, gives $S_{a_{b(t)}c_{b(t)}}$, and so the first formula. For an interval block of length $r$, the 2 labels occur consecutively, and summing them gives $NM_r$, the factors $N$ cancelling the normalization.
\end{proof}

With $M=M_2$ we obtain $\Phi_{[2]}=tr_{N^2}(M)$ and $\Phi_{12|34}=tr_{N^2}(M^2)$, and so the following variance formula, showing that the first $2$-block tensor contains information which is not recorded by $\Phi_{[2]}$:
$$\Phi_{12|34}-\Phi_{[2]}^2=tr_{N^2}\big((M-tr_{N^2}(M))^2\big)\geq0$$
with equality precisely when $M$ is scalar. Noncrossing partitions with the same block sizes can be separated as well, by using the linear map $\Psi(Z)=\frac1N\sum_{a,b}S_{ab}ZS_{ab}$, which is positive, self-adjoint for the Hilbert-Schmidt scalar product, and satisfies $\Psi(1)=M$.

\begin{theorem}\label{thm:partition-commutators}
For any $v\in A$ we have $\Phi_{12|34|56}=tr_{N^2}(M^3)$ and $\Phi_{16|25|34}=tr_{N^2}(M\Psi(M))$, and
$$\Phi_{12|34|56}-\Phi_{16|25|34}=\frac1{2N}\sum_{a,b}tr_{N^2}([M,S_{ab}]^*[M,S_{ab}])\geq0$$
with equality precisely when $M$ commutes with all the matrices $S_{ab}$.
\end{theorem}

\begin{proof}
The first formula is the interval case of Theorem~\ref{thm:partition-norms}. For $16|25|34$ the general formula gives a sum of words $S_{ab}S_{cd}S_{ef}^2S_{cd}S_{ab}$, and summing first over $(e,f)$, and using the cyclicity of the trace, gives $tr_{N^2}(M\Psi(M))$. For Hermitian matrices we have $\frac12Tr([M,S]^*[M,S])=Tr(M^2S^2)-Tr(MSMS)$, and summing over $S=S_{ab}$, with $\sum_{a,b}S_{ab}^2=NM$, gives the formula. The equality case follows from the faithfulness of the trace.
\end{proof}

The inequality can be strict already for $N=2$. For the row array having rows $(e_1,e_2)$ and $((e_1+e_2)/\sqrt2,(e_2-e_1)/\sqrt2)$, a direct computation gives $M=\frac14(5\cdot1+\sigma)$ with $\sigma$ the matrix having entries $1$ at $(1,4),(4,1)$ and $-1$ at $(2,3),(3,2)$, with eigenvalues $1,1,3/2,3/2$, and $\Psi(M)=3M/2-1/4$, so that $\Phi_{12|34|56}=35/16$ and $\Phi_{16|25|34}=17/8$. Finally, the $2$-block tensors contain information which is absent from all the one-block tensors $T_p^vb_p$, with $b_p=\xi_{[p]}$, as follows.

\begin{theorem}\label{thm:phase-family}
For $|z|=1$, let $u_z=(e_1+ze_3)/\sqrt2$, $v_z=(e_1-ze_3)/\sqrt2$, and consider the array
$$v(z)=\begin{pmatrix}
u_z&v_z&e_2&e_4\\
e_1&e_4&e_3&e_2\\
e_2&e_3&e_4&e_1\\
e_4&e_2&v_1&u_1
\end{pmatrix}$$
whose rows are orthonormal bases. The tensors $T_p^{v(z)}b_p$ are independent of $z$, for any $p$, while
$$(T_4^{v(z)}\xi_{12|34})_{1234}=\frac{1+z}{16},\qquad\Phi_{12|34}(v(z))=\frac{277+Re(z)}{256}$$
so the $2$-block tensors vary with $z$, although all the one-block tensors are constant.
\end{theorem}

\begin{proof}
Changing $z$ applies $diag(1,1,z,1)$ to the first 2 columns, up to phases on the individual entries, and fixes the other columns. Each summand in $tr(B_I)$ is the trace of a product of projections from one column, which is invariant under the conjugation of the column by a unitary, so by Proposition~\ref{prop:interval-coordinates} the one-block tensors are independent of $z$. With $E_{ij}=e_ie_j^*$, the matrices $B_{ij}$ satisfy $B_{ii}=1$, $B_{ji}=B_{ij}^*$, and $B_{14}=B_{23}=0$, and the others are given by
$$B_{12}=\frac{E_{11}+zE_{31}}{2},\quad B_{13}=\frac{E_{33}-\bar zE_{13}}{2},\quad B_{24}=\frac{E_{33}-E_{31}}{2},\quad B_{34}=\frac{E_{11}+E_{13}}{2}$$
which gives $tr(B_{12}B_{34})=(1+z)/16$. Among the $256$ values $|Tr(B_{ij}B_{kl})|^2$, there are $16$ values $16$, $72$ values $1/4$, $32$ values $1/16$, $8$ values $|1+z|^2/16$, and the others vanish. Since $\|\xi_{12|34}\|^2=16$ this gives $\Phi_{12|34}=(256+18+2+|1+z|^2/2)/256$, as claimed.
\end{proof}

The program \texttt{check\_partitions.py} verifies the 2 pairing values at $N=2$ and their difference $1/16$ by exact rational arithmetic. At $N=4$ it checks both formulas of Theorem~\ref{thm:phase-family} at $z=1,-1$, as well as the equality of the one-block tensors at these phases for $p=1,\ldots,4$. The program \texttt{flatcheck.py} also tests the formulas at complex phases and on random row arrays. The family $v(z)$ is not a family of magic bases, so this does not separate additional fixed vectors on $K_N$, and the question of using these tensors for an independent proof of the above equality remains open.

\begin{question}
Can the equality $\bigcap_{v\in K_N}\ker(T_p^v-1)=E_p$ be proved directly, by using magic bases and partition tensors, without the topological generation theorem of \cite{bcf}, or the representation theory of the free products of cyclic groups from \cite{dek}?
\end{question}

We now consider the flat curves of Section~\ref{sec:tangent} for $S_N^+$. Let $N\geq4$, let $a\neq b$, and let $\tau\in S_N$ be a permutation without fixed points, with $\tau(a)=b$ and $\tau(b)=a$. Such permutations are the transposition $(ab)$ times a permutation without fixed points of the other $N-2$ points. By Proposition~\ref{prop:size-two}, completed by the same $N-2$ characters for all $\theta$, the following formula defines a curve of flat representations, which rotates a $2\times2$ subsquare of a Latin square.

\begin{definition}\label{def:curve}
For $\theta\in\mathbb R$ we let $r(\theta)\in M_2(\mathbb C)$ be the projection onto $(\cos\theta,\sin\theta)$, and
$$\rho_\theta(u_{ij})=r_i(\theta)\delta_{ij}+(1-r_i(\theta))\delta_{j\tau(i)}$$
where $r_i(\theta)=r(\theta)$ for $i\in\{a,b\}$, and $r_i(\theta)=e_{11}$ otherwise.
\end{definition}

At $\theta=0$ we obtain the classical representation $\chi_{id}\oplus\chi_\tau$. With $f=e_a-e_b$ and $y$ the indicator function of $\{a,b\}$, the $(1,2)$ entry of the derivative of $\rho_\theta(u^{\otimes p})$ at $\theta=0$ is $D_{\tau,y}$, with $d_{\tau,y}=ff^*$. It is convenient to multiply this operator by a permutation, as follows.

\begin{definition}\label{def:string}
With $Q$ the permutation matrix given by $Qe_j=e_{\tau(j)}$, the string operator of $\tau$ is
$$J_\tau=\sum_{t=1}^pQ^{\otimes(t-1)}\otimes ff^*\otimes1^{\otimes(p-t)}$$
each leg on the left of the leg carrying $ff^*$ carrying a copy of $Q$, as in a string.
\end{definition}

Since $P_\tau=Q^*$ and $Q^*f=-f$, we have $Q^{*\otimes p}J_\tau=-D_{\tau,y}$, so that $J_\tau=-Q^{\otimes p}D_{\tau,y}$. Also, by the proof of Proposition~\ref{prop:second}, the $(2,1)$ entry of the derivative is $-P_\tau^{\otimes p}D_{\tau^{-1},y}$, which equals $J_{\tau^{-1}}$, because $\tau^{-1}$ satisfies the same assumptions as $\tau$, with permutation matrix $Q^*$. By Theorem~\ref{thm:general}, and since $S_N\subset G_u$ by Section~\ref{sec:models}, we obtain:

\begin{theorem}\label{thm:infinitesimal}
If $v\in(\mathbb C^N)^{\otimes p}$ is fixed by the Hopf image $G_u$ of the universal flat model of $S_N^+$, then $v\in F_p$, and $J_\tau v=J_{\tau^{-1}}v=0$.
\end{theorem}

Thus, the inner faithfulness of the universal flat model would follow from the statement that the $S_N$-invariant vectors annihilated by the operators $J_\tau$ are the noncrossing combinations. Let us first diagonalize $J_\tau$. Since $Q$ is a permutation matrix and $Qf=-f$, we can choose an orthonormal basis $g_0,\ldots,g_{N-1}$ of eigenvectors of $Q$, with $g_0=f/\sqrt2$, and we write $Qg_k=\lambda_kg_k$.

\begin{proposition}\label{prop:diagonal}
The operator $J_\tau$ is diagonal in the basis formed by the tensors $g_{k_1}\otimes\ldots\otimes g_{k_p}$, with eigenvalues $2m(k)$, where $m(k)=\sum_{t:k_t=0}\prod_{s<t}\lambda_{k_s}$.
\end{proposition}

\begin{proof}
We have $ff^*g_k=2\delta_{k0}g_0$, and the term $t$ of $J_\tau$ acts on our tensor by $2\delta_{k_t0}\prod_{s<t}\lambda_{k_s}$.
\end{proof}

The number $m(k)$ is a kind of winding number: each occurrence of $g_0$ contributes the product of the eigenvalues on its left, with $\lambda_0=-1$ for the previous occurrences of $g_0$. With respect to tensor products and intertwiners, the string operators behave as follows.

\begin{proposition}\label{prop:leibniz}
We have the following formulas:
\begin{enumerate}
\item $J_\tau(v\otimes w)=J_\tau v\otimes w+v\otimes J_\tau w$, for $v\in F_p$ and $w\in F_q$.

\item $TJ_\tau=J_\tau T$, for any $T\in Hom_{S_N^+}(u^{\otimes p},u^{\otimes q})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) In degree $p+q$ we have $J_\tau=J_\tau\otimes1^{\otimes q}+Q^{\otimes p}\otimes J_\tau$, and $Q^{\otimes p}v=v$, by $S_N$-invariance.

(2) The intertwiners of $S_N^+$ commute with $Q^{\otimes p}$, since $S_N\subset S_N^+$, and with $D_{\tau,y}$, by Proposition~\ref{prop:tangent}, so they commute with $J_\tau=-Q^{\otimes p}D_{\tau,y}$.
\end{proof}

The intertwiners in (2) are the combinations of the maps associated to the noncrossing partitions \cite{ba2}, which include the merging and splitting of adjacent legs, and the insertions and contractions of noncrossing pairings. We obtain the following structure result.

\begin{theorem}\label{thm:quantum-group}
The spaces $V_p^\tau=F_p\cap\ker J_\tau\cap\ker J_{\tau^{-1}}$ are the fixed point spaces of a compact quantum group $H_\tau$, satisfying $S_N\subset H_\tau\subset G_u\subset S_N^+$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:leibniz}, the family $V^\tau=(V_p^\tau)$ is stable under tensor products and under the noncrossing partition maps, and it is stable under conjugation, the string operators having real entries. As for rotations, the vectors of $V_p^\tau$ are those $v\in F_p$ for which $\rho_\theta(u^{\otimes p})(v\otimes\eta)=v\otimes\eta+O(\theta^2)$, the diagonal entries of the derivative being zero. For such a $v$ consider $w=\sum_je_j\otimes v\otimes e_j$. By using $\sum_j\rho_\theta(u_{kj}u_{k'j})=\delta_{kk'}$ we obtain $\rho_\theta(u^{\otimes(p+2)})(w\otimes\eta)=w\otimes\eta+O(\theta^2)$, so $w\in V_{p+2}^\tau$, and contracting the first 2 legs of $w$ gives the rotation of $v$. Thus $V^\tau$ is a tensor category with duals, and Tannakian duality \cite{wo2} gives a quantum group $H_\tau$ with these fixed vectors. We have $E_p\subset V_p^\tau\subset F_p$, so $S_N\subset H_\tau\subset S_N^+$, and $H_\tau\subset G_u$ by Theorem~\ref{thm:infinitesimal}.
\end{proof}

Let us check that $H_\tau\neq S_N$, by computing $J_\tau$ on the basic crossing $\xi_{13|24}$. For a matrix $B$ we write $\sigma_B=\sum_jBe_j\otimes e_j$, and we use subscripts in order to indicate the legs.

\begin{proposition}\label{prop:crossing}
We have the following formula, and $\|J_\tau\xi_{13|24}\|^2=16(N-2)$:
$$J_\tau\xi_{13|24}=(f\otimes f)_{13}\otimes(\sigma_{1-Q})_{24}-(f\otimes f)_{24}\otimes(\sigma_{1-Q})_{13}$$
Thus $V_4^\tau=E_4$, and $H_\tau\neq S_N$.
\end{proposition}

\begin{proof}
By using $Qf=-f$, the terms $t=1,2,3,4$ of $J_\tau\xi_{13|24}$ are as follows:
$$\sum_jf\otimes e_j\otimes f\otimes e_j,\quad\sum_ie_{\tau(i)}\otimes f\otimes e_i\otimes f,\quad-\sum_jf\otimes e_{\tau(j)}\otimes f\otimes e_j,\quad-\sum_ie_i\otimes f\otimes e_i\otimes f$$
Summing gives the formula. Each of the 2 terms has squared norm $\|f\|^4\|1-Q\|_{HS}^2=8N$, because $Tr(Q)=0$, and their scalar product is $\langle(1-Q)f,f\rangle^2=16$. Finally, $F_4=E_4\oplus\mathbb C\xi_{13|24}$, and $J_\tau E_4=0$.
\end{proof}

For comparison, for $N=4,5$ the inclusion $S_N\subset S_N^+$ is known to be maximal, by the classification of the quantum subgroups of $S_4^+$ in \cite{bb4}, and by the classification of the subfactors of index $5$, as explained in \cite{ba5}. This gives $H_\tau=S_N^+$ for $N=4,5$, and so the inner faithfulness of the universal flat model, but by using heavy classification results, which is not the kind of proof that we are looking for. For $N=4$ we have seen in Section~\ref{sec:klein} a Lie-theoretic proof, and for $N\geq6$ the maximality of $S_N\subset S_N^+$ is open, see \cite{cte,mcc}.

We can also determine the Hopf image of the whole curve. Let $X=\{1,\ldots,N\}-\{a,b\}$, let $\tau'$ be the restriction of $\tau$ to $X$, which has no fixed points, and let $l$ be its order. Consider the quantum group $T_\tau=S_2\,\hat*\,\langle\tau'\rangle\subset S_N^+$, free product in the sense of \cite{wa1} of the symmetric group of $\{a,b\}$ and of the cyclic group $\langle\tau'\rangle\simeq\mathbb Z_l$ acting on $X$. These groups being self-dual, $T_\tau$ is the dual of $\mathbb Z_2*\mathbb Z_l$, which is a torus.

\begin{theorem}\label{thm:torus}
The Hopf image of the family $(\rho_\theta)_{\theta\in\mathbb R}$ is the torus $T_\tau$, dual to $\mathbb Z_2*\mathbb Z_l$. In particular, we have $T_\tau\subset G_u$.
\end{theorem}

\begin{proof}
The matrix $\rho_\theta(u)$ is block-diagonal, with respect to $\{a,b\}$ and $X$, its first block has commuting entries, and its second block is $e_{11}\chi_{id}+e_{22}\chi_{\tau'}$, so $\rho_\theta$ factors through $C(S_2)*C(\langle\tau'\rangle)=C(T_\tau)$. Let $g_0=f$, $g_1=e_a+e_b$, and let $g_2,\ldots,g_{N-1}$ be eigenvectors of $Q$ supported on $X$, with $Qg_k=\lambda_kg_k$. A direct computation gives $\sum_j\rho_\theta(u_{ij})(g_k)_j=(g_k)_iU_k$, with
$$U_0=s_\theta=2r(\theta)-1,\qquad U_1=1,\qquad U_k=diag(1,\bar\lambda_k)$$
so $\rho_\theta(u^{\otimes p})$ acts on $g_{k_1}\otimes\ldots\otimes g_{k_p}\otimes\eta$ by a product $w(\theta)=D_0s_\theta D_1\ldots s_\theta D_m$, with $D_j=diag(1,\mu_j)$ and $\mu_j^l=1$. We claim that $w(\theta)=1$ for any $\theta$ precisely when $w$ is trivial in the free product of $\mathbb Z_2=\langle s\rangle$ with the group of matrices $diag(1,\mu)$, which is $\mathbb Z_l$. Indeed, if an inner $D_j$ equals $1$, we can cancel $s_\theta D_js_\theta=1$. Otherwise, if $m\geq1$, write $s_\theta=R_{2\theta}s_0$, with $R_{2\theta}=e^{2i\theta}\zeta\zeta^*+e^{-2i\theta}\bar\zeta\bar\zeta^*$ the rotation, where $\zeta=(1,-i)/\sqrt2$. The coefficient of $e^{2im\theta}$ in $w(\theta)$ is then $D_0\zeta\zeta^*s_0D_m\prod_{j=1}^{m-1}(1-\mu_j)/2\neq0$, so $w$ is not constant. Thus the vectors fixed by all the $\rho_\theta$ are spanned by the tensors $g_{k_1}\otimes\ldots\otimes g_{k_p}$ whose word is trivial in $\mathbb Z_2*\mathbb Z_l$, which are the fixed vectors of $T_\tau$, and Tannakian duality gives the result.
\end{proof}

The same argument shows that the Hopf image of a single representation $\rho_\theta$ is the dual of the group generated by $s_\theta$ and the matrices $diag(1,\mu)$. For instance at $\theta=\pi/4$, where $s_\theta$ is the flip, this is the wreath product $\mathbb Z_l\wr\mathbb Z_2$, of order $2l^2$, which for $l=2$ is the dihedral group of order $8$, as in \cite{cl}. Let us also mention that the string operators behave in a simple way with respect to the permutations of the legs: if $s_t$ is the flip of the legs $t,t+1$, then $s_tJ_\tau s_t-J_\tau=Q^{\otimes(t-1)}\otimes\Omega\otimes1^{\otimes(p-t-1)}$, with $\Omega=(1-Q)\otimes ff^*-ff^*\otimes(1-Q)$, as one can see by comparing the terms $t,t+1$, the others being invariant. Since $F_p$ is spanned by the leg permutations of the interval partition vectors, this shows that $J_\tau$ is determined on $F_p$ by $\Omega$, as an infinitesimal braiding, and \texttt{klein.py} checks this formula.

\section{Low degrees and computations}\label{sec:degrees}

In this section we prove that the universal flat model of $S_N^+$ has the correct fixed vectors in degrees $p\leq N$, by using all the operators $J_\tau$ with $a,b$ fixed, and we present computations in higher degrees. Let $X=\{1,\ldots,N\}-\{a,b\}$, and consider the permutations $\tau=(ab)\tau'$, with $\tau'$ a permutation of $X$ without fixed points. We set
$$V_p=F_p\cap\bigcap_\tau\ker J_\tau$$
which contains the fixed vectors of $G_u$, by Theorem~\ref{thm:infinitesimal}. We use the decomposition $\mathbb C^N=\mathbb Cf\oplus W$, where $W=f^\perp$ has as basis $h=(e_a+e_b)/2$ and the vectors $e_x$ with $x\in X$. Note that $Q$ preserves $W$, acting on it as a permutation of $X$, and fixing $h$.

\begin{lemma}\label{lem:sectors}
For $Z\subset\{1,\ldots,p\}$ let $S_Z$ be the span of the tensors having $f$ on the legs in $Z$, and a vector of $W$ on the other legs. Then $J_\tau$ preserves $S_Z$, and for $Z=\{z_1<z_2\}$ we have
$$J_\tau=2Q^{\otimes[1,z_1)}\left(1-Q^{\otimes(z_1,z_2)}\right)$$
on $S_Z$, where $Q^{\otimes I}$ denotes the action of $Q$ on the legs in $I$ which are not in $Z$.
\end{lemma}

\begin{proof}
The term $t$ of $J_\tau$ vanishes on $S_Z$ for $t\notin Z$, because $f^*$ vanishes on $W$. For $t\in Z$ we have $ff^*f=2f$, and $Q$ acts by $-1$ on the copies of $f$ on the left of $t$, so $J_\tau=2Q^{\otimes[1,z_1)}-2Q^{\otimes[1,z_2)}$ on $S_Z$.
\end{proof}

We also need a standard fact about the lattice $P(R)$ of partitions of a finite set $R$, ordered by refinement, with $\wedge$ denoting the meet.

\begin{lemma}\label{lem:moebius}
Let $F,G:P(R)\to\mathbb C$ with $F(\lambda)=\sum_{\rho\leq\lambda}G(\rho)$, and let $\sigma_0\in P(R)$. If $F(\lambda)=F(\lambda\wedge\sigma_0)$ for any $\lambda$, then $G(\rho)=0$ for any $\rho\not\leq\sigma_0$.
\end{lemma}

\begin{proof}
Let $G'=G$ on the partitions $\rho\leq\sigma_0$, and $G'=0$ elsewhere. Since $\rho\leq\lambda$ and $\rho\leq\sigma_0$ means $\rho\leq\lambda\wedge\sigma_0$, the function $F'(\lambda)=\sum_{\rho\leq\lambda}G'(\rho)$ is $F'(\lambda)=F(\lambda\wedge\sigma_0)=F(\lambda)$, and M\"obius inversion gives $G'=G$.
\end{proof}

Finally, the permutations $\tau'$ of $X$ without fixed points generate a group $\Gamma$, which is $S_X$ for $|X|\neq3$, and the alternating group for $|X|=3$. In all cases, given $C,D\subset X$ with $|C|+|D|\leq|X|$, there is $g\in\Gamma$ with $g(C)\cap D=\emptyset$, as one can check directly for $|X|=3$.

\begin{theorem}\label{thm:low}
For $N\geq4$ and $p\leq N$ we have $V_p=E_p$. Thus $G_u$ and $S_N^+$ have the same fixed vectors in degrees $p\leq N$, and the main character of $G_u$ has the same moments as the free Poisson law, up to order $N$.
\end{theorem}

\begin{proof}
Let $v\in V_p$. Since $p\leq N$, we can write uniquely $v=\sum_{\pi\in P(p)}c_\pi\xi_\pi$, and we must show that $c_\pi=0$ for $\pi$ crossing. Fix $Z=\{z_1<z_2\}$, set $R=\{1,\ldots,p\}-Z$, and let $M=(z_1,z_2)\cap R$. The projection of $\xi_\pi$ onto $S_Z$ is obtained by replacing $e_c$ with $f_cf/2$ on the legs in $Z$, and with $h$ for $c\in\{a,b\}$, or $e_c$ for $c\in X$, on the legs in $R$. A block meeting $Z$ in one point gives a factor $f_a+f_b=0$, so this projection vanishes unless $z_1,z_2$ belong to the same block $B$ of $\pi$, in which case it is $\frac12f^{\otimes Z}\otimes\xi'_\pi$, with
$$\xi'_\pi=h^{\otimes(B-Z)}\otimes\bigotimes_{C\neq B}\Big(\sum_{x\in X}e_x^{\otimes C}+2h^{\otimes C}\Big)$$
the legs being placed in the obvious way. By Lemma~\ref{lem:sectors}, the equations $J_\tau v=0$ show that the vector $w=\sum_{\pi:z_1\sim_\pi z_2}c_\pi\xi'_\pi$ is invariant under the action of each $\tau'$ on the legs in $M$, and so under the action of $\Gamma$ on these legs.

Consider the basis of $W^{\otimes R}$ formed by the tensors $b_\kappa$ having $h$ on the legs where $\kappa=*$, and $e_{\kappa(t)}$ on the other legs, with $\kappa:R\to X\cup\{*\}$. The coefficient of $b_\kappa$ in $\xi'_\pi$ is $2^n$ when $\kappa=*$ on $B-Z$ and is constant on the other blocks, $n$ being the number of these other blocks where $\kappa=*$, and is $0$ otherwise. Thus the coefficient of $b_\kappa$ in $w$ depends only on $S=\kappa^{-1}(*)$ and on the kernel $\lambda$ of the restriction of $\kappa$ to $R-S$, and is given by
$$F_S(\lambda)=\sum_{\rho\leq\lambda}G_S(\rho),\qquad G_S(\rho)=\sum_{\pi\in\mathcal A_S(\rho)}2^{n(\pi)}c_\pi$$
where $\mathcal A_S(\rho)$ is the set of partitions $\pi$ with $z_1\sim_\pi z_2$, such that $S$ is the union of $B-Z$ with some blocks of $\pi$, and such that the restriction of $\pi$ to $R-S$ is $\rho$, and where $n(\pi)$ is the number of blocks of $\pi$ contained in $S$.

Let $\sigma_0\in P(R-S)$ be the partition into $M-S$ and its complement. Given $\lambda$, the partition $\lambda\wedge\sigma_0$ has at most $|R|=p-2\leq|X|$ blocks, so we can find $g\in\Gamma$ moving the values of $\kappa$ on $M-S$ away from its values on the other legs, which transforms $\kappa$ into a coloring with kernel $\lambda\wedge\sigma_0$. Since $g$ fixes $h$, the invariance of $w$ gives $F_S(\lambda)=F_S(\lambda\wedge\sigma_0)$, and by Lemma~\ref{lem:moebius} we obtain $G_S(\rho)=0$ for any $\rho$ having a block which meets both $M$ and its complement.

We now prove, by induction on $|B|$, that $c_\pi=0$ for any partition $\pi$ having a block $B$ containing $z_1,z_2$, and another block meeting both $M$ and its complement. Take $S=B-Z$, and $\rho$ the restriction of $\pi$ to $R-S$. Then $\mathcal A_S(\rho)$ consists of $\pi$, and of the partitions obtained from $\pi$ by splitting $B$ into a smaller block containing $z_1,z_2$, plus further blocks. These further partitions have the same crossing block, so their coefficients vanish by induction, and we obtain $c_\pi=G_S(\rho)=0$. Finally, if $\pi$ is crossing, there are blocks $B\neq C$ and positions $z_1<y<z_2<y'$ or $y'<z_1<y<z_2$, with $z_1,z_2\in B$ and $y,y'\in C$, and $C$ meets both the gap between $z_1,z_2$ and its complement. Thus $c_\pi=0$, so $v\in E_p$. The other assertions follow from Theorem~\ref{thm:infinitesimal}, the moments of the main character being the dimensions of the fixed point spaces, which are the Catalan numbers for $S_N^+$.
\end{proof}

In degrees $p>N$ the partition vectors are no longer linearly independent, and this argument breaks down, due to the lack of colors. By comparison, in the proof of the topological generation theorem \cite[Proposition 3.5]{bcf}, the invariance under $S_{N-1}^+$ shows that the restriction of an invariant vector to the indices different from $N$ is a noncrossing combination on $N-1$ points, and the noncrossing partition vectors are linearly independent as soon as there are at least $4$ points. Our information is of classical type, namely invariance under the permutations of the colors on the gaps, and needs the independence of all the partition vectors. However, the result itself holds beyond $p\leq N$ in all the cases that we could check, and this with a single operator. We use the notation $K_p^\tau=F_p\cap\ker J_\tau$, which contains $E_p$, the question being whether this inclusion is an equality. The computations below are done in exact arithmetic, modulo a large prime, as explained in the proof, and they use a single string operator $J_\tau$, instead of all of them.

The relevant dimensions are as follows, the table giving $\dim F_p$, and the rank of $J_\tau$ on $F_p$, for $\tau$ formed by transpositions, and a $3$-cycle when $N$ is odd:
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&$p=5$&$p=6$&$p=7$&$p=8$\\
\hline
$N=4$&$51/9$&$187/55$&$715/286$&$2795/1365$\\
\hline
$N=5$&$52/10$&$202/70$&$855/426$&$3845/2415$\\
\hline
$N=6$&$-$&$203/71$&$876/447$&$4111/2681$\\
\hline
$N=7$&$-$&$-$&$877/448$&$4139/2709$\\
\hline
\end{tabular}
\end{center}

\begin{theorem}\label{thm:certified}
For the values of $(N,p)$ in the above table, and with $\tau$ formed by transpositions, and a $3$-cycle when $N$ is odd, we have $K_p^\tau=E_p$.
\end{theorem}

\begin{proof}
We have $E_p\subset K_p^\tau$, so the rank of $J_\tau$ on $F_p$ is at most $\dim F_p-\dim E_p$, with $\dim E_p$ being the Catalan number. The program \texttt{certify.py} computes the matrix of $J_\tau$ on the basis of $F_p$ formed by the partition vectors with at most $N$ blocks, which has integer entries, and computes its rank modulo the prime $2^{31}-1$, which is a lower bound for its rank over $\mathbb Q$. In all cases this equals the above upper bound. In order to reduce the computation, the program uses only the rows indexed by the multi-indices having at least 2 entries in $\{a,b\}$, up to the permutations commuting with $\tau$ and preserving $\{a,b\}$. The partitions and the noncrossing partitions are enumerated by the module \texttt{partitions.py}, which is used by most of the programs.
\end{proof}

Similarly, at a Latin square containing $2\times2$ subsquares one can consider all the first order deformations, which are the solutions of a linear system, and the program \texttt{tangent.py} finds that the joint kernel on $F_p$ of the corresponding derivatives is $E_p$, for $N=4,5,6$ and small $p$. At the cyclic Latin squares of prime order all the first order deformations are trivial by Theorem~\ref{thm:components}. At composite odd orders one can rotate longer cycles even in the absence of $2\times2$ subsquares. Even a single point of the curve does the job in the cases that we could check, as follows. At $\theta=\pi/4$ the Hopf image of $\rho_\theta$ is the dual of the finite group $\mathbb Z_l\wr\mathbb Z_2$.

\begin{theorem}\label{thm:onepoint}
Let $\rho=\rho_{\pi/4}$, with $\tau$ as in Theorem~\ref{thm:certified}. For $(N,p)$ equal to $(4,5)$, $(4,6)$, $(4,7)$, $(5,5)$, $(5,6)$, $(6,5)$ or $(6,6)$, the $S_N$-invariant vectors fixed by $\rho$ are the noncrossing combinations.
\end{theorem}

\begin{proof}
The entries of $\rho(u_{ij})$ belong to $\frac12\mathbb Z$, so the matrix of $2^p(\rho(u^{\otimes p})-1)$ on the partition vectors with at most $N$ blocks has integer entries. The program \texttt{onepoint.py} computes its rank modulo $2^{31}-1$, and finds $\dim F_p-\dim E_p$, as in the proof of Theorem~\ref{thm:certified}.
\end{proof}

For $N=5,6$ these finite quantum groups have order $18$ and $8$, and together with $S_N$ they generate a quantum group having the same fixed vectors as $S_N^+$ in the above degrees, including $p=6>N$ for $N=5$. We are led to the following conjecture. We prove it when there is a second transposition in Section~\ref{sec:five}, and for further cycle types in Section~\ref{sec:five}.

\begin{conjecture}\label{conj:string}
For any $N\geq4$, any $\tau=(ab)s$ with $s$ having no fixed points on the remaining $N-2$ points, and any $p$, the $S_N$-invariant vectors annihilated by $J_\tau$ are the noncrossing combinations. In particular $H_\tau=S_N^+$, and $\langle S_N,T_\tau\rangle=S_N^+$.
\end{conjecture}

This was proved in Section~\ref{sec:klein} for $N=4$, and in degrees $p\leq N$ in its weak form above, using all the operators $J_\tau$. For our purposes, the weak form in all degrees, or the statement $\langle S_N,T_\tau\rangle=S_N^+$, is enough:

\begin{theorem}\label{thm:conditional}
If $V_p=E_p$ for any $p$, or if $\langle S_N,T_\tau\rangle=S_N^+$ for some $\tau$, then the universal flat model of $S_N^+$ is inner faithful.
\end{theorem}

\begin{proof}
In the first case, $Fix(u^{\otimes p}|_{G_u})\subset V_p=E_p$ for any $p$, by Theorem~\ref{thm:infinitesimal}, and we conclude by Theorem~\ref{thm:fixed}. In the second case, we use $S_N\subset G_u$ and Theorem~\ref{thm:torus}.
\end{proof}

\section{Reduction and rational flat points}\label{sec:five}

In this section we use the anticommutators of Proposition~\ref{prop:anti} in order to obtain the Klein tangent vectors from the string operators with a second transposition, for $N\geq6$, and then the topological generation argument from \cite{bcf}, in order to reduce Conjecture~\ref{conj:string} to a statement about $S_5^+$.

\begin{theorem}\label{thm:reduction}
Let $N=4$ or $N\geq6$, and $\tau=(ab)(cd)\nu$, with $\nu$ a permutation without fixed points of the other $N-4$ points. Then any $S_N$-invariant vector annihilated by $J_\tau$ is fixed by the quantum group $\langle S_N,S_4^+\rangle$ generated by $S_N$ and by $S_4^+=S_4^+(A)$, with $A=\{a,b,c,d\}$.
\end{theorem}

\begin{proof}
For $N=4$ this follows from Theorems~\ref{thm:four-lie} and \ref{thm:copies}, so assume $N\geq6$. Let $v\in F_p$ with $J_\tau v=0$, so that $D_{\tau,y}v=0$, with $y$ the indicator function of $\{a,b\}$. The relabeling $(ac)(bd)$ commutes with $\tau$, and maps $y$ to the indicator function $y'$ of $\{c,d\}$, so $D_{\tau,y'}v=0$ as well, and so $D_{\tau,x_1}v=0$, with $x_1=(y-y')/2$, as in Section~\ref{sec:klein}. Now let $\rho$ be a permutation of the other points with $\rho\nu\rho^{-1}=\nu^{-1}$. The relabeling $(bc)\rho$ maps $(\tau,x_1)$ to $(\tau',x_2)$, with $\tau'=(ac)(bd)\nu^{-1}$, so we have $D_{\tau',x_2}v=0$. The permutations $\tau,\tau'$ commute, with $\tau\tau'=g_3$. Also, the matrices $d_{\tau,x_1}=d_1$ and $d_{\tau',x_2}=d_2$ are supported by $A$, where $P_\tau,P_{\tau'}$ act as $P_{g_1},P_{g_2}$, so the assumptions of Proposition~\ref{prop:anti} hold, by the proof of Theorem~\ref{thm:klein}, and we obtain
$$\{D_{\tau,x_1},D_{\tau',x_2}\}=D_3$$
Thus $D_3v=0$, and by relabeling within $A$, we also have $D_1v=D_2v=0$. By Theorem~\ref{thm:copies} the vector $v$ is fixed by $S_4^+(A)$, and since it is also fixed by $S_N$, this gives the result.
\end{proof}

Next, we have the following topological generation result, which is the key step in \cite{bcf}. We include the proof, which shows why $N\geq6$ is needed.

\begin{proposition}\label{prop:bcf}
For $N\geq6$ we have $\langle S_N,S_{N-1}^+\rangle=S_N^+$.
\end{proposition}

\begin{proof}
Let $v\in F_p$ be fixed by $S_{N-1}^+$, acting on $\{1,\ldots,N-1\}$, and let $\varphi(\kappa)$ be the coordinate of $v$ at the multi-indices having kernel $\kappa$, for $\kappa\in P(p)$ having at most $N$ blocks. For $R\subset\{1,\ldots,p\}$, the part of $v$ supported by the multi-indices taking the value $N$ exactly on $R$ is fixed by $S_{N-1}^+$ on the legs in $L=\{1,\ldots,p\}-R$, so it is a noncrossing combination on $N-1$ points. Since $N-1\geq4$, there are unique coefficients $d^R_\pi$, with $\pi\in NC(L)$, such that
$$\varphi(\kappa_L\sqcup R)=\sum_{\pi\leq\kappa_L}d^R_\pi$$
for any $\kappa_L\in P(L)$ having at most $N-1$ blocks, where $\kappa_L\sqcup R$ has as blocks those of $\kappa_L$, and $R$ when nonempty. Let $d=d^\emptyset$, so that $\varphi(\kappa)=\sum_{\pi\leq\kappa}d_\pi$ when $\kappa$ has at most $N-1$ blocks, the sum being over $\pi\in NC(p)$. For $R\neq\emptyset$, let $D^R_\pi=\sum_\sigma d_{\pi\sqcup\sigma}$, the sum being over the partitions $\sigma\in P(R)$ such that $\pi\sqcup\sigma$ is noncrossing. For $\kappa_L$ having at most $N-2$ blocks, $\kappa_L\sqcup R$ has at most $N-1$ blocks, and so:
$$\sum_{\pi\leq\kappa_L}d^R_\pi=\varphi(\kappa_L\sqcup R)=\sum_{\pi\leq\kappa_L}D^R_\pi$$
Since $N-2\geq4$, the noncrossing partition vectors on $N-2$ points are linearly independent, and so $d^R=D^R$. Thus $\varphi(\kappa)=\sum_{\pi\leq\kappa}d_\pi$ for the partitions $\kappa$ having $N$ blocks too, by taking for $R$ any block of $\kappa$, and so $v=\sum_\pi d_\pi\xi_\pi\in E_p$.
\end{proof}

For $N=5$ this argument fails, because there are noncrossing combinations on $4$ points which vanish at all the multi-indices taking at most $3$ values. For instance in degree $5$ such combinations exist by dimension count, because $\dim E_5+S(5,4)-\dim F_5=42+10-51=1$, with $S(5,4)$ being a Stirling number, and $F_5$ being taken for $N=4$. Putting everything together, we obtain:

\begin{theorem}\label{thm:five}
Assume that $\langle S_5,S_4^+\rangle=S_5^+$. Then $\langle S_N,S_4^+\rangle=S_N^+$ for any $N\geq5$, and for $N\geq6$ and $\tau$ as in Theorem~\ref{thm:reduction}, the $S_N$-invariant vectors annihilated by $J_\tau$ are the noncrossing combinations, in any degree. Thus $H_\tau=S_N^+$, and the universal flat model of $S_N^+$ is inner faithful.
\end{theorem}

\begin{proof}
By recurrence on $N\geq6$, the quantum group $\langle S_N,S_4^+\rangle$ contains $\langle S_{N-1},S_4^+\rangle=S_{N-1}^+$, and Proposition~\ref{prop:bcf} gives the first assertion. The second one follows from Theorem~\ref{thm:reduction}, and the last ones follow from Theorems~\ref{thm:quantum-group} and \ref{thm:conditional}.
\end{proof}

Since $S_4^+\not\subset S_5$, the maximality of $S_5\subset S_5^+$ from \cite{ba5} gives $\langle S_5,S_4^+\rangle=S_5^+$, so the conclusions of Theorem~\ref{thm:five} hold unconditionally, but with a subfactor input at $N=5$. Observe that $N=5$ is exceptional in our approach in 2 ways: the topological generation argument fails, and Theorem~\ref{thm:reduction} does not apply, because the permutations without fixed points of $5$ points have no commuting conjugates whose product is a Klein point. We have the following computations.

\begin{theorem}\label{thm:fourpoint}
Let $D_1$ be the tangent operator at $(ab)(cd)$ from Section~\ref{sec:klein}, the other points being fixed. Its kernel on $F_p$, which is the space of fixed vectors of $\langle S_N,S_4^+\rangle$, is $E_p$ for the following values of $(N,p)$, the table giving $\dim F_p$ and the rank of $D_1$ on $F_p$:
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&$p=5$&$p=6$&$p=7$&$p=8$\\
\hline
$N=4$&$51/9$&$187/55$&$715/286$&$2795/1365$\\
\hline
$N=5$&$52/10$&$202/70$&$855/426$&$3845/2415$\\
\hline
$N=6$&$-$&$203/71$&$876/447$&$4111/2681$\\
\hline
$N=7$&$-$&$-$&$877/448$&$-$\\
\hline
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:copies} and by $S_N$-invariance, the kernel of $D_1$ on $F_p$ is the space of fixed vectors of $\langle S_N,S_4^+\rangle$. With $g=(ab)(cd)$ and $Q$ its permutation matrix, the operator $J_g$ given by the formula in Definition~\ref{def:string} has the same kernel on $F_p$ as $D_1$, by Proposition~\ref{prop:tangent}, the argument there not using the absence of fixed points. The program \texttt{fourpoint.py} computes the rank of $J_g$ as in the proof of Theorem~\ref{thm:certified}, and finds $\dim F_p-\dim E_p$. It also checks that for a transposition $g=(ab)$ the operator $J_g$ vanishes on $F_p$, the corresponding derivation being inner.
\end{proof}

The case $N=4$ of this table serves as a check of Theorem~\ref{thm:four-lie}. Finally, the statement $\langle S_N,S_4^+\rangle=S_N^+$ can be reformulated as a spectral question, by using the Laplacian-type operators announced in Section~\ref{sec:tangent}.

\begin{theorem}\label{thm:laplacian}
Let $\mathcal L=\sum_AC_A$, the sum being over the subsets $A$ of $4$ points, with $C_A$ the Casimir operator associated to the Klein points of $A$. Then $\mathcal L$ is a positive operator on $(\mathbb C^N)^{\otimes p}$, commuting with $S_N$ and with the intertwiners of $S_N^+$, whose kernel is the space of fixed vectors of $\langle S_N,S_4^+\rangle$. Thus $\langle S_N,S_4^+\rangle=S_N^+$ precisely when $\mathcal L$ is invertible on the copies of $r_k$ with $k\geq1$.
\end{theorem}

\begin{proof}
The operators $D_i$ are real and symmetric, so $\mathcal L$ is positive, with kernel the intersection of the kernels of the operators $D_i$ associated to the various sets $A$. By Theorem~\ref{thm:copies} this is the space of fixed vectors of the quantum group generated by the copies $S_4^+(A)$, which contains $S_N$, generated by the groups $S_4(A)$, and so equals $\langle S_N,S_4^+\rangle$. The relabelings permute the terms of $\mathcal L$, and Proposition~\ref{prop:tangent} gives the commutation with the intertwiners.
\end{proof}

For $N=4$ we have $\mathcal L=C$, which acts on $r_k$ by $k(k+1)$. For $N=5$ the program \texttt{klein.py} finds that $\mathcal L$ acts on $r_1$ by $7.5$, and on $r_2$, which has dimension $11$, with eigenvalues $18$ and $20$, of multiplicities $5$ and $6$. By Proposition~\ref{prop:second}, $\mathcal L$ is the second order term of the operators $1-Re A_p$ for measures concentrated near the Klein points, and it should be the generator of a L\'evy process on $S_N^+$ in the sense of \cite{fks}, the question being whether this process is ergodic.

The question can be localized to the top vectors. Let $T_p\subset F_p$ be the space of $S_N$-invariant vectors killed by the noncrossing maps to lower degrees, which is the space of $S_N$-invariant vectors of the copy of $r_p$ inside $u^{\otimes p}$. These maps are generated by the merging of 2 adjacent legs, and the summation over one leg. Since the fixed vectors of $\langle S_N,S_4^+\rangle$ form a tensor category containing $E$, an induction on $p$ shows that $\langle S_N,S_4^+\rangle=S_N^+$ precisely when $D_1$ is injective on $T_p$, for any $p$. The program \texttt{gap.py} computes $\dim T_p$, and the eigenvalues of $D_1^*D_1$ on $T_p$. For $N=4$ and $p=4,5,6$ we find $\dim T_p=1,0,1$, with eigenvalue $p(p+1)/3$ when $T_p\neq0$, as it should, by Theorem~\ref{thm:casimir}. For $N=5$ and $p=4,5,6,7$ we find $\dim T_p=1,1,5,11$, and the smallest eigenvalue is approximately $2.9333$ in all cases, with the spectrum in degree $6$ appearing again in degree $7$. For $N=6$ and $p=4,5,6$ we find $\dim T_p=1,1,6$, and the smallest eigenvalue is approximately $1.6889$ in all cases. This suggests a uniform spectral gap, coming from some structure that we do not understand.

\begin{question}
Is there a direct proof of $\langle S_5,S_4^+\rangle=S_5^+$, for instance by combining the $5$ copies of the twisted $\mathfrak{so}_3$ from Section~\ref{sec:klein}, or by proving that the operator $D_1$ has a spectral gap on the spaces $T_p$?
\end{question}

At $N=5$ the reduction of Theorem~\ref{thm:reduction} is not available, and one can ask as well whether the string operators alone suffice there.

\begin{question}
For $N=5$ and $\tau$ of type $(ab)(cde)$, can one see directly, without maximality at $5$ points, that the $S_5$-invariant vectors annihilated by $J_\tau$ are fixed by $S_4^+$? Can the Klein tangent vectors be obtained from $J_\tau$, by using its conjugates, their products, and their braided commutators?
\end{question}

We now construct rational flat points, meant as input for the construction of subfactors in \cite{cl}. We return to the point $\theta=\pi/4$ of Section~\ref{sec:degrees}. We now allow fixed points on $X=\{1,\ldots,N\}-\{a,b\}$. Write $\rho_s$ for this point with $\tau=(ab)s$, where $s\in S_X$, and with the angle fixed throughout the rest of this section. Thus on the first pair we have the symmetric and antisymmetric lines in $\mathbb C^2$, and on $X$ we have the $2$ evaluations at $1,s$.

\begin{lemma}\label{lem:flip}
Let $v\in F_p$. The set of $s\in S_X$ for which $\rho_s$ fixes $v$ is a normal subgroup of $S_X$.
\end{lemma}

\begin{proof}
Use the sectors $S_Z$ of Lemma~\ref{lem:sectors}. The transposition $(ab)$ shows that only even $|Z|$ occur. In such a sector let $I_Z$ consist of the legs outside $Z$ preceded by an odd number of elements of $Z$. On an $f$ leg the auxiliary matrix is the flip, and on the other legs it is diagonal, with operators $1,P_s$ on $W$. Hence on the $2$ auxiliary basis vectors the actions are $P_s$ on $I_Z$ and $P_s$ on the remaining legs outside $Z$, respectively. The operator on all the legs outside $Z$ already fixes the component $v_Z$ by classical invariance. Thus the exact condition is
$$P_s^{\otimes I_Z}v_Z=v_Z\qquad\hbox{for all even }Z.$$
Each stabilizer is a subgroup. Relabeling $X$ simultaneously on all legs gives normality.
\end{proof}

\begin{theorem}\label{thm:finite-flip}
Let $s\neq1$ be any permutation of $X$. Except possibly when $N=6$ and $s$ is a double transposition, we have
$$\langle S_N,Hopf(\rho_s)\rangle=S_N^+.$$
Thus the fixed vector test of Theorem~\ref{thm:onepoint} works in all degrees for these permutations.
\end{theorem}

\begin{proof}
The normal closure of $s$ contains a transposition or a $3$-cycle, by the normal subgroups of the symmetric groups. For $|X|=4$ the only additional proper nontrivial normal subgroup besides $A_4$ is the Klein group, giving the stated exception. By Lemma~\ref{lem:flip} it suffices to consider one transposition or one $3$-cycle. These representations are supported on $4$ or $5$ points. On this support their images are noncommutative, since the projection onto $(1,1)$ does not commute with $e_{11}$. Maximality at $4$ or $5$ points \cite{ba5,bb4} therefore gives the full quantum group on the support, and \cite[Corollary 3.4]{bcf} finishes the proof. In the transposition case this is the $2$-reflection model of \cite{cl}.
\end{proof}

\begin{theorem}\label{thm:rational}
For every $N$ there is a single inner faithful flat representation of $C(S_N^+)$ in $M_N(\mathbb C)$ with rational entries on the generators. For $N\geq5$ these entries can all be taken in $\{0,1/2,-1/2,1\}$.
\end{theorem}

\begin{proof}
For $N\leq3$ use the classical Latin square of \cite{bgp}, with evaluations at $(12)c^i$ for a full cycle $c$ when $N\geq2$. For $N=4$ use Corollary~\ref{cor:one-pauli}.

Let $N\geq5$, $m=N-2$, and take $s=(x_0\,x_1\,\ldots\,x_{m-1})$ on $X$. By Theorem~\ref{thm:torus} and the computation following it, the Hopf image of $\rho_s$ is the dual of $(\mathbb Z_m\times\mathbb Z_m)\rtimes\mathbb Z_2$, with the flip exchanging the factors. Its classical part contains $(ab)$ and $s$. Indeed one character sends the flip to $-1$ and the diagonal subgroup to $1$, and another sends the flip to $1$ and multiplies the $2$ diagonal entries.

Insert $a,b$ in the cycle of $s^{-1}$, immediately after $x_0,x_1$ respectively, to obtain a permutation $g$. Every edge of $g$ avoids both the identity and $(ab)s$, since $m\geq3$. Consequently $\rho_s\oplus\chi_g$ can be completed by characters at height one by Theorem~\ref{thm:completion}. Now $g(a),g(b)$ are consecutive in the cycle of $s$, so conjugating $(ab)$ by $g$ and then by powers of $s$ gives the transpositions of a connected graph on $X$. We obtain $S_X$ and hence $S_{g(X)}$. These $2$ sets meet in $m-2\geq1$ points and cover the whole set. Thus the completed point sees $S_N$, and Theorem~\ref{thm:finite-flip} applies. The entries follow from the $2$ projections and the permutation matrices.
\end{proof}

This gives rational coefficients in the single point result of \cite{bgp} and settles the case of one point at $N=4$ as well. The program \texttt{rational.py} constructs the completions and checks the ranks and the permutation argument.

There is also a passage from a derivative to a finite point. It involves the arithmetic of the spectrum in Proposition~\ref{prop:diagonal}.

\begin{theorem}\label{thm:primary}
If $s$ has order $l=q^a$ with $q$ prime and $a\geq1$, then on $F_p$ we have
$$\ker J_{(ab)s}\subset Fix(\rho_{s^{l/q}}(u^{\otimes p})).$$
Consequently $F_p\cap\ker J_{(ab)s}=E_p$ in every degree, except possibly for a $4$-cycle at $N=6$.
\end{theorem}

\begin{proof}
On a basis tensor of Proposition~\ref{prop:diagonal} occurring in $v\in F_p\cap\ker J_{(ab)s}$, write the eigenvalues outside $Z$ as $w^{b_j}$, $w=e^{2\pi i/l}$ and $b_j\in\{0,\ldots,l-1\}$. Put $Z=\{z_1<\ldots<z_{2k}\}$ and $B_i=\sum_{j<z_i,\,j\notin Z}b_j$. The polynomial
$$P(t)=\sum_{i=1}^{2k}(-1)^{i-1}t^{B_i}$$
vanishes at $w$ by the string equation and at $1$ by parity. Thus $(t-1)\Phi_l(t)$ divides $P(t)$ in $\mathbb Z[t]$, with $\Phi_l$ the cyclotomic polynomial. In particular $q=\Phi_l(1)$ divides
$$-P'(1)=\sum_{i=1}^k(B_{2i}-B_{2i-1})=\sum_{j\in I_Z}b_j.$$
This gives exactly the condition of Lemma~\ref{lem:flip} for $s^{l/q}$. Apply Theorem~\ref{thm:finite-flip}, except when $N=6$ and this power is a double transposition. When $s$ itself is a double transposition use Theorem~\ref{thm:reduction} and \cite{bcf}. The case of a $4$-cycle at $N=6$ remains open.
\end{proof}

\section{Generation criteria and applications}\label{sec:prime}

In this section we use the anticommutators in order to obtain generation criteria for the quantum subgroups $G\subset S_N^+$, and we apply them to graphs, group duals and Weyl models. In the following statements we say that a vector is killed by a tangent operator when the operator sends it to zero in its tensor degree.

\begin{theorem}\label{thm:repetition}
Let $v\in F_p$, and suppose that $D_{g,x}v=0$ with $x$ taking different values on $2$ transpositions of $g$. Then $v\in E_p$. In particular, for any $m\geq1$ and $N\geq4m$, we have
$$\langle S_N,\varphi_m(S_4^+)\rangle=S_N^+,$$
where $\varphi_m$ repeats the same action $m$ times and fixes the remaining points.
\end{theorem}

\begin{proof}
Write $g=(ab)(cd)\nu$ with the $2$ indicated transpositions. The permutation $(ac)(bd)$ commutes with $g$. Subtracting the relabeled equation and dividing by twice the difference of the $2$ values gives the equation for $x_1$ of Section~\ref{sec:klein}, extended by zero. As in Theorem~\ref{thm:reduction}, conjugate by $(bc)$ and a permutation reversing $\nu$ to obtain the second equation. The anticommutator gives the Klein operator $D_3$ on $a,b,c,d$ alone, since $\nu\nu^{-1}=1$. This calculation allows arbitrary fixed points. Relabeling gives $D_1,D_2$, so Theorem~\ref{thm:copies} and \cite[Corollary 3.4]{bcf} give the result.

For the repeated action take the same curve at $(ab)(cd)$ on every copy, rotating the first pair in each and leaving the second unchanged. This is an evaluation of the repeated action with the same auxiliary space $\mathbb C^2$. The derivative has weights $1,0$ on each pair of transpositions, so the first assertion applies to any joint fixed vector.
\end{proof}

This proves Conjecture 3.11 of \cite{cte}, and we obtain the following consequence, which completes the graph result there.

\begin{corollary}\label{cor:graphs}
For every vertex-transitive graph $X$ on $N\leq13$ vertices, the quantum group $\langle S_N,G^+(X)\rangle$ is $S_N$ or $S_N^+$, the first case occurring precisely when $X$ has no quantum symmetry.
\end{corollary}

\begin{proof}
If $X$ has no quantum symmetry then $G^+(X)\subset S_N$. Otherwise, by \cite[Theorem 3.12]{cte}, we have $\langle S_N,G^+(X)\rangle=S_N^+$, except possibly for the cube, its complement, and $4$ complementary pairs of graphs on $12$ vertices, where this holds provided that Conjecture 3.11 there holds for $m=2,3$. This is the second assertion of Theorem~\ref{thm:repetition}.
\end{proof}

We turn to the Weyl models. We will use a prime divisor $q$ of $n$, and distinguish $q$ from the tensor degree $p$. The following observation applies more generally to a permutation $g$ consisting of cycles of length $q$ and possibly fixed points.

\begin{lemma}\label{lem:cycle}
If $v\in F_p$ is killed by $D_{g,x}$ with different weights on $2$ $q$-cycles, then it is killed by $D_{g,1_B}$ for every $q$-cycle $B$ of $g$, and by all the relabelings of these operators.
\end{lemma}

\begin{proof}
Exchange the $2$ cycles respecting their cyclic orders, and subtract. By conjugating with the centralizer we obtain all differences of cycle indicators. The sum of the individual indicators is the constant weight on the moved points, for which the equation is automatic by Proposition~\ref{prop:tangent}. Together these weights span all cycle weights.
\end{proof}

For odd primes the following argument replaces the $2$ transpositions. Fix one $q$-cycle $c$ on $B$, write $X=B^c$, and write $g=cs$. Choose a basis of eigenvectors of $P_c$ on $\mathbb C^B$, with eigenvalues $w^a$, $w=e^{2\pi i/q}$. Fix the legs belonging to $B$ and their eigenvectors. At a leg $j$ in $X$ let $r_j$ be the sum modulo $q$ of the $B$-labels strictly before $j$.

\begin{lemma}\label{lem:control}
Under the assumptions of Lemma~\ref{lem:cycle}, if $q$ is odd and $|X|\geq5$, for $v\in F_p$ as above the coefficient tensor on the $X$-legs is invariant under applying an arbitrary even permutation $h_r$ of $X$ on the legs with $r_j=r$, independently for the $q$ values of $r$.
\end{lemma}

\begin{proof}
Diagonalize $P_s$ on $X$ as well and write the labels on all the legs as $a_i\in\{0,\ldots,q-1\}$. Put $I=\{i:\text{leg }i\text{ is in }B\}$. On a basis tensor occurring in $v$, the sum of the labels in $I$ is zero modulo $q$ by invariance under $c$. The tangent equation for $1_B$ says
$$\sum_{i\in I}(1-w^{a_i})w^{\sum_{j>i}a_j}=0.$$
Replacing the sum in the exponent by the sum over $j>i$ in $I$ gives another zero, by telescoping. Subtract the latter polynomial from the former, with $w$ replaced by $t$. Each difference has a factor $(t-1)^2$. After dividing by this factor the resulting integer polynomial still vanishes at $w$, so its value at $1$ is divisible by $\Phi_q(1)=q$. This gives, modulo $q$:
$$0=\sum_{i\in I}a_i\sum_{j>i,\,j\notin I}a_j
=\sum_{j\notin I}r_j a_j$$
In other words the coefficient tensor is fixed by the tuple $(s^r)_r$, acting on the indicated sets of legs. By relabeling $X$ it is fixed by all simultaneous conjugates of this tuple.

Put $A=A_X$. Each nonzero coordinate projects onto $A$, by simplicity, since $s$ is a nonidentity even permutation of order $q$. Distinct nonzero coordinates cannot be linked by an automorphism of $A$. Such an automorphism would send every conjugate of $s^r$ to the corresponding conjugate of $s^t$. It would therefore commute with all inner automorphisms, since the conjugates generate $A$. As $A$ has trivial center, the automorphism would be the identity, forcing $r=t$.

For completeness, a subgroup of a product of copies of a nonabelian simple group projecting onto each factor, without any such linked pair, is the full product. Induct on the number of factors. The kernel of the projection forgetting the last coordinate is normal in that coordinate. If it is trivial we have the graph of a surjection from the preceding product onto the last factor. The commuting normal images of the factors force this surjection to be an isomorphism on just one factor, a contradiction. This proves independence on the nonzero coordinates. The diagonal classical action gives the remaining coordinate.
\end{proof}

We explain the consequence for free products. Take finite permutation groups $L_1,\ldots,L_m$ on disjoint sets, and $c_i\in L_i$ of order $q$. Call the index of the set of a leg its color. In each operation choose one target color $i$. Read the eigenvalue labels of the $c_j$ on all other colors $j\neq i$ from left to right. Apply $h_r\in L_i$ to a leg of color $i$ when the sum of all the preceding labels on the other colors is $r$. Allow all $q$ choices of $h_r$ independently. Unused points are fixed. We use actual permutation matrices acting on columns in the group argument, replacing a permutation by its inverse in the convention of Section~\ref{sec:tangent} when necessary.

\begin{theorem}\label{thm:alternating}
Suppose $q$ is an odd prime, and each $L_i$ is generated by the conjugates of $c_i$ and contains an element conjugating $c_i$ to $c_i^{d_i}$ for some $d_i\neq0,1$ modulo $q$. The vectors fixed by all the above operations for all target colors are exactly those fixed by $L_1\,\hat*\,\ldots\,\hat*\,L_m$.
\end{theorem}

\begin{proof}
First the operations are evaluations of linear functionals on the free product. On an auxiliary space with basis $(e_r)_{r\in\mathbb Z_q}$, for a target $i$ represent every $C(L_j)$, $j\neq i$, by the evaluations on the cyclic group of $c_j$ in a Fourier basis. Choose the Fourier convention so a coefficient of weight $a$ shifts the row index $r$ to the column index $r+a$. More explicitly, use the matrix with $(r,t)$ entry
$$\frac1q\sum_{k=0}^{q-1} w^{-k(t-r)} f(c_j^k)$$
for $f\in C(L_j)$. Represent $C(L_i)$ by the diagonal evaluations at $h_r$. Take row $0$ and sum the columns of the product. This functional has value $1$ at the unit and gives exactly the stated operation. The same description holds on any alternating word of representations, with the weight projections of the individual letters in place of the original ones. In particular these operations respect the irreducible decomposition of the free product and act trivially on the trivial representation.

Consider a nonempty reduced word of nontrivial irreducibles, with consecutive colors different, as in \cite{wa1}. In each letter at least one weight is nonzero, since the conjugates of the corresponding $c_i$ generate $L_i$. The weights are permuted by multiplication by $d_i$, with every nonzero orbit of size at least $2$. A vector fixed by all the operations is fixed in particular by each classical group, by taking the $h_r$ constant. Thus on any nonzero component the total weight of each kind must vanish modulo $q$.

Suppose such a vector is nonzero. Call a sequence of weights on an initial segment possible if the corresponding orthogonal projection of the vector is nonzero, with all the later letters left unrestricted. We claim that one can prescribe on the entire word a nonzero orbit under $\langle d_i\rangle$ at each place, with every choice of weights in these orbits possible. Here the orbits are chosen successively.

Suppose this has been done for the first $k-1$ letters. Choose weights on all the earlier letters of colors different from that of letter $k$ so that the sum just before $k$ differs from the sums just before all the preceding letters of the same kind as $k$. Indeed between successive occurrences of the target color there is at least one other color. Reading the other colors backwards from $k$, choose their weights so that every nonempty partial sum is nonzero. At each step at most one of the available values is forbidden.

Use the operation applying $h$ at this last sum and the identity elsewhere. On the prescribed prefix it leaves every earlier letter unchanged and applies $h$ to letter $k$. Later operations are unitary on the remaining letters with the preceding control labels fixed, and do not use the weight of letter $k$, which is of the target kind. Thus the space of coefficients on letter $k$ of this projected vector, obtained by contraction against the other legs, is a nonzero invariant subspace for $L_i$. By irreducibility it is the whole letter. In particular we can choose a nonzero weight there.

Finally take $h_r$ to be powers of the chosen normalizing element. On weights the effect is multiplication by powers of $d_i$ according to the preceding sums. Such an operation sends a possible prefix to a possible prefix, since the change on prefixes is bijective. These operations are transitive on the product of the chosen orbits. Indeed by induction one can move the first $k-1$ weights to the special choice just constructed, change the last weight alone there, and undo the preceding moves. The earlier moves act by bijections of the last orbit. This proves the claim by induction, starting with the empty prefix.

Choices differing only at the last letter cannot both have zero total weight of its kind. This contradiction excludes every nontrivial word. Applying the decomposition to the original tensor powers finishes the proof.
\end{proof}

Here is a way of applying this result several times on the same set of points. It will be important for the Weyl model on $9$ points. We identify a cyclic permutation group with the dual of the cyclic group of the same order, by Fourier transform.

\begin{lemma}\label{lem:lift}
Let $a$ be a permutation of order $l\geq2$ supported on $B$, let $X=B^c$ have at least $5$ points, and let $c$ be a $3$-cycle on $X$. If $v\in F_p$ is fixed by the free product of the $2$ cyclic groups generated by $a,c$, acting on their respective sets, then $v$ is fixed by
$$\langle a\rangle\,\hat*\, A_X,$$
the free product of the cyclic group generated by $a$ and of the alternating group of $X$.
\end{lemma}

\begin{proof}
Fix the positions in $B$ and eigenvectors there for $a$, with labels in $\mathbb Z_l$. Their total label is zero by classical invariance. Give each of the remaining legs the color $r\in\mathbb Z_l$ equal to the sum of the preceding labels. Denote the coefficient tensor on these legs by $z$.

In an eigenbasis for $c$, the word describing the original free product action has letters $u^b$ on $B$ and $t^d$ on $X$, where $u,t$ are the generators of $\mathbb Z_l*\mathbb Z_3$. Moving the powers of $u$ to the right gives the product, in the original order on $X$, of
$$t_r^d,\qquad t_r=u^rtu^{-r}.$$
These $l$ elements generate a free product of $l$ copies of $\mathbb Z_3$. Indeed in a reduced word the consecutive colors are different, so a nonzero power of $u$ separates any $2$ successive powers of $t$. Thus $z$ is fixed by the free product of the cyclic actions of $c$ on the $l$ colors.

In particular $z$ is fixed by $c$ on any one color. Since it is also fixed by the diagonal $S_X$, conjugating gives $A_X$ on each color separately. We now apply Theorem~\ref{thm:alternating} with $l$ copies of $A_X$. The operations with $h_r$ powers of $c$ are available by the free product of the cyclic actions, using the Fourier formula in that proof. In particular, we can use $c$ at just one chosen value of the sum and the identity elsewhere. Conjugating on the target color alone leaves all the controlling labels unchanged. Thus we have arbitrary $h_r$ in $A_X$, by taking products, since the conjugates of $c$ generate $A_X$. A reversal of $c$ can be made even by a transposition off its support. The theorem therefore gives the free product of the $l$ alternating groups on $z$.

Finally in $C(\langle a\rangle)*C(A_X)$ the coefficients on the $B$-legs are powers of $u$. Moving these powers to the right again, the coefficients on color $r$ now belong to $u^r C(A_X)u^{-r}$. The free product fixed vector equation for $z$ applies by sending each copy into this conjugate algebra. The last power of $u$ is $1$, which proves the assertion.
\end{proof}

\begin{theorem}\label{thm:odd}
Let $q$ be an odd prime and $N\geq\max(9,2q)$. Suppose $g$ consists of at least $2$ $q$-cycles and possibly fixed points, and $x$ takes different values on $2$ cycles. Then
$$F_p\cap\ker D_{g,x}=E_p$$
in every degree.
\end{theorem}

\begin{proof}
The inclusion of $E_p$ follows from the tangent equations. For the converse we only use the operations of Lemma~\ref{lem:control}, available for every choice of a $q$-cycle by relabeling.

For $q\geq5$ take $2$ disjoint sets of size $q$ and their alternating groups. The operations of Theorem~\ref{thm:alternating} are available in both directions. The conjugates of a $q$-cycle generate by simplicity. Identifying the cycle with translation by $1$ on $\mathbb F_q$, multiplication by $4$ is the square of the permutation given by multiplication by $2$, so is even, and $4\neq1$ modulo $q$. Thus $v$ is fixed by the free product of these $2$ alternating groups, and in particular by the free product of a double transposition on each set.

For $q=3$ take $2$ disjoint triples. We first show that $v$ is fixed by the free product of the $2$ cyclic groups of order $3$. Diagonalize the cycles on the $2$ triples. The remaining legs are left as coefficient spaces. A sequence of labels with nonzero coefficient gives a word in $\mathbb Z_3*\mathbb Z_3$, with zero total label of each kind by classical invariance. By Lemma~\ref{lem:control} we can reverse the second cycle at any chosen value of the preceding sum of the first labels, correcting the parity by exchanging $2$ points outside both triples. This negates exactly the indicated second labels, and acts unitarily on the remaining legs. Thus the new sequence still has nonzero coefficient. The same holds with the $2$ triples exchanged.

These changes commute with reduction of the word. Indeed adjacent letters of the target kind are multiplied by the same sign, and merging adjacent letters of the controlling kind preserves all later sums. Zero labels have no effect. On a reduced word we can therefore change the signs transitively by the prefix argument of Theorem~\ref{thm:alternating}, with the $2$ choices $1,-1$ at each place. If the word is nonempty we can change its last sign alone. This contradicts the vanishing of the $2$ totals. Thus every occurring word is trivial, as claimed.

Apply Lemma~\ref{lem:lift} to the first triple and the second one. We obtain the free product of the first cycle and the alternating group on its complement. Restrict the latter to a double transposition. Apply Lemma~\ref{lem:lift} again, this time with the double transposition first and the original $3$-cycle second. The complement of the double transposition has $N-4\geq5$ points. We obtain the free product of the double transposition and the alternating group on this complement, which contains a second double transposition.

In both cases we have obtained the free product of $2$ groups of order $2$ acting on $8$ points, each generator exchanging $2$ pairs. Vary the projection on the first $2$ pairs and keep it constant on the last $2$. Differentiation gives the hypothesis of Theorem~\ref{thm:repetition}, which finishes the proof.
\end{proof}

We can now formulate a criterion for the quantum subgroups $G\subset S_N^+$, which is an infinitesimal analogue of the locality principle of \cite{cte}. By Proposition~\ref{prop:tangent}, the curves of representations of size $2$ through a sum of $2$ characters, obtained by rotating projections on the cycles of $g$, have the tangent operators $D_{g,x}$ as derivatives.

\begin{theorem}\label{thm:criterion}
Let $G\subset S_N^+$, and let $\rho_\theta:C(S_N^+)\to M_2(\mathbb C)$ be a differentiable family of representations factoring through $C(G)$, with $\rho_0=\chi_{id}\oplus\chi_g$, such that in every degree $p$ the $(1,2)$ entry of the derivative of $\rho_\theta(u^{\otimes p})$ at $\theta=0$ is $D_{g,x}$. Then $\langle S_N,G\rangle=S_N^+$ in each of the following cases:
\begin{enumerate}
\item $x$ takes different values on $2$ transpositions of $g$.

\item $g$ consists of $q$-cycles and fixed points, with $q$ an odd prime and $N\geq\max(9,2q)$, and $x$ takes different values on $2$ of these $q$-cycles.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $v$ be fixed by $\langle S_N,G\rangle$ in degree $p$. Then $v\in F_p$, and $v$ is fixed by the Hopf images of the representations $\rho_\theta$, which are contained in $G$. By Theorem~\ref{thm:general} the derivative of $\rho_\theta(u^{\otimes p})(v\otimes\eta)$ at $\theta=0$ vanishes for any $\eta$, and with $\eta=e_2$ and the first component we obtain $D_{g,x}v=0$. Theorem~\ref{thm:repetition} in the first case, and Theorem~\ref{thm:odd} in the second case, give $v\in E_p$. Thus $\langle S_N,G\rangle$ and $S_N^+$ have the same fixed vectors, and we conclude by Tannakian duality.
\end{proof}

The repeated actions $\varphi_m(S_4^+)$ of Theorem~\ref{thm:repetition} are a first example, with $G$ containing the curves rotating the first pair of each copy. The same computation gives a class of group duals for which the maximality question has a positive answer. We use the following consequence of the proof of Lemma~\ref{lem:control}. If $E$ is a finite index set, $|X|\geq5$ and $s_e$ are distinct nonidentity elements of $A_X$, the simultaneous conjugates of $(s_e)_{e\in E}$ generate $A_X^E$. Indeed the argument with linked coordinates uses only these assumptions.

\begin{theorem}\label{thm:odd-duals}
Let $\widehat\Gamma\subset S_N^+$ be any permutation action with $N\geq9$. If $\Gamma$ has a nonabelian finite $q$-group quotient for some odd prime $q$, then
$$\langle S_N,\widehat\Gamma\rangle=S_N^+,$$
independently of the embedding of $\widehat\Gamma$.
\end{theorem}

\begin{proof}
Let $P$ be the quotient. Since a finite $q$-group is nilpotent, $\gamma_2(P)/\gamma_3(P)$ is a nontrivial abelian $q$-group, where $\gamma_j$ is the lower central series. Take a quotient of $P/\gamma_3(P)$ in which the commutator group has order $q$, by dividing out a subgroup of index $q$ in this central group. Denote the resulting group by $D$, and identify $D'$ with $\mathbb F_q$.

In the orbit Fourier bases of \cite{bcc,bich}, each orbit is the dual of a finite abelian subgroup $A_i$ of $\Gamma$, and each basis vector has a label $a\in A_i$. In these bases the action of $\widehat\Gamma$ on a tensor is diagonal with label the ordered product. Let $v$ be a joint fixed vector. For any basis tensor occurring in $v$, the product of all the labels is $1$ in $\Gamma$, and the product on each orbit separately is $1$ in $A_i$, by invariance under the classical translations of that orbit. We can also invert all the labels of any chosen orbit, independently of the others, since inversion on its dual is a permutation and $v$ is classically invariant.

The images of the $A_i$ generate $D$. Choose $2$ of them, $A,B$, with nonzero commutator pairing $\beta:A\times B\to\mathbb F_q$, ordering them so that $|A|\leq|B|$. We claim that on each occurring tensor
$$\sum_{i<j,\ i\ {\rm on}\ A,\ j\ {\rm on}\ B}\beta(a_i,b_j)=0.$$
Indeed collect the word in $D$ in an orbit order putting $B$ before $A$. The products on each orbit are trivial. The remaining central factor is a sum of pair contributions from the interchanges, by bilinearity of the commutator in a group of class $2$. Inverting the letters of orbit $k$ changes the sign of exactly the pair contributions involving $k$. Subtract the $2$ equations with just one of $A,B$ inverted from the original equation plus the equation with both inverted. This isolates $4$ times the displayed sum, and $q$ is odd.

As before put $w=e^{2\pi i/q}$. Fix the $A$-legs and their labels. At all other legs use the state
$$e_j=\sum_{i<j,\ i\ {\rm on}\ A}\beta(a_i,\cdot)\ \in\ E=\beta(A,\cdot)\subset Hom(B,\mathbb F_q).$$
The displayed equation is precisely invariance under applying the translation of $\widehat B$ with character $b\to w^{e_j(b)}$ at leg $j$, fixing the rest of $X=\{1,\ldots,N\}-\widehat A$. Each nonzero state gives a distinct nonidentity even permutation of $X$, since $q$ is odd. We have $|X|\geq\lceil N/2\rceil\geq5$. Relabeling $X$ and using the observation before the theorem gives independent alternating actions for each nonzero state, and the diagonal classical action supplies the zero state.

Take $b\in B$ with $\beta(\cdot,b)\ne0$. By choosing permutations depending only on $e_j(b)$ we have the operations of Lemma~\ref{lem:control} with the translation $c$ on $\widehat A$ corresponding to $a\to w^{\beta(a,b)}$. It is a product of $q$-cycles. Take a single $q$-cycle $s$ on $X$ and use $s^r$ at state $r$. Conjugate this operation by a permutation reversing all cycles of $c$ except a chosen one, and multiply the $2$ operations. In a basis diagonalizing the separate cycles, the contributions from all the reversed cycles cancel, leaving $s^{2r}$ with $r$ now the preceding sum for the chosen cycle alone. Raising to the inverse of $2$ modulo $q$ gives $s^r$. Relabeling the entire complement of that cycle and using the same observation gives all independent alternating actions there.

We have $N\geq\max(9,2q)$ since both $|A|$ and $|B|$ are multiples of $q$. The proof of Theorem~\ref{thm:odd} now applies, since it uses only these operations.
\end{proof}

This proves Conjecture 2.23 of \cite{cte} for the indicated groups and actions. For instance the group of upper unitriangular $3\times3$ matrices over $\mathbb F_q$, with its $2$ elementary generators acting on $2$ orbits of size $q$, gives an example on $2q$ points for every prime $q\geq5$. For $q=3$ the argument applies after adjoining $3$ fixed points.

\begin{theorem}\label{thm:weyl-all}
For the Weyl model associated to any finite abelian group $H$ of order $n$, with $N=n^2$, we have
$$\langle S_{n^2},PU_n^\sigma\rangle=S_{n^2}^+$$
for every $n\geq2$.
\end{theorem}

\begin{proof}
Index the unscaled Weyl unitaries by $\Lambda=H\times\widehat H$, writing $U_i U_j$ as a scalar times $U_{i+j}$. Fix $b\in\Lambda$ of prime order $q$. At $x=1$ the model has lines $\mathbb C U_{i-j}$. Use $x(t)=\exp(tZ)$ with $Z=U_b-U_b^*$ for $q$ odd. For $q=2$ choose a nonzero skew-adjoint scalar multiple of $U_b$, possible since $U_b^*$ is proportional to $U_b$. On the diagonal $i=j$ the derivative of the line projection onto $U_i x(t) U_i^*$ has $(1,U_b)$ entry, in the normalized Weyl basis, a nonzero constant times the conjugate of the character $\chi_b(i)$ defined by
$$U_i U_b U_i^*=\chi_b(i)U_b.$$
Indeed the vector at zero is $1$, and its derivative is $U_i Z U_i^*$. Only the other line $i-j=b$ can contribute to the same matrix entry, with the opposite sign by the row sum. The $2$ characters of the model at zero on these auxiliary lines are the identity and the translation $g(i)=i-b$. Thus the product rule gives $D_{g,x}$ with weights proportional to $\overline{\chi_b}$.

The Weyl commutator pairing is nondegenerate, so this character is nonconstant, and it is constant on the cycles of $g$ since $\chi_b(b)=1$. For $n$ even take $q=2$ and apply Theorem~\ref{thm:repetition}. For odd $n\geq3$ take any prime divisor $q$ of $n$. Then $n^2\geq\max(9,2q)$ and Theorem~\ref{thm:odd} applies. This proves the assertion by the identification of the Weyl Hopf image in \cite[Theorem 4.11]{cte}.
\end{proof}

In particular this proves the generation conjecture for the Weyl family, including the case $N=9$ of Section~\ref{sec:spaces}. Twisting along the regular subgroup $\Lambda$, as in \cite[Lemma 4.13]{cte}, transforms this into a statement about the quantum automorphism group $Aut^+(M_n(\mathbb C),tr)$ of the matrix algebra with its trace, which is the twist of $S_{n^2}^+$. The twist of $PU_n^\sigma$ back is $PU_n$, and we denote by $S_{n^2}^{\bar\sigma}$ the twist of $S_{n^2}$.

\begin{corollary}\label{cor:twisted-weyl}
For every finite abelian group $H$ of order $n\geq2$ we have
$$\langle S_{n^2}^{\bar\sigma},PU_n\rangle=Aut^+(M_n(\mathbb C),tr),$$
where $S_{n^2}^{\bar\sigma}\subset Aut^+(M_n(\mathbb C),tr)$ is the twist of $S_{n^2}$ by the Weyl cocycle of $H\times\widehat H$.
\end{corollary}

\begin{proof}
Twisting along $\Lambda$ is an inclusion-preserving bijection between the closed quantum subgroups containing $\Lambda$, compatible with generation, and so the statement is equivalent to Theorem~\ref{thm:weyl-all}, as explained in \cite[Proposition 4.14]{cte}.
\end{proof}

This is a particular case of the maximality conjecture for $PU_n\subset Aut^+(M_n(\mathbb C),tr)$, Conjecture 12.4 of \cite{cte}. The program \texttt{primecycles.py} checks the congruence and the changes of weights on small examples. The program \texttt{colors.py} checks the passage to the colored words and the sign argument.


\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\setlength{\parskip}{0pt}
\phantomsection\addcontentsline{toc}{section}{References}

\bibitem{al} S.A. Amitsur and J. Levitzki, Minimal identities for algebras, {\em Proc. Amer. Math. Soc.} {\bf 1} (1950), 449--463.

\bibitem{abi} N. Andruskiewitsch and J. Bichon, Examples of inner linear Hopf algebras, {\em Rev. Un. Mat. Argentina} {\bf 51} (2010), 7--18.

\bibitem{as} N. Andruskiewitsch and H.J. Schneider, Pointed Hopf algebras, in New directions in Hopf algebras, {\em Math. Sci. Res. Inst. Publ.} {\bf 43} (2002), 1--68.

\bibitem{ba2} T. Banica, Symmetries of a generic coaction, {\em Math. Ann.} {\bf 314} (1999), 763--780.

\bibitem{ba5} T. Banica, Homogeneous quantum groups and their easiness level, {\em Kyoto J. Math.} {\bf 61} (2021).

\bibitem{bb4} T. Banica and J. Bichon, Quantum groups acting on 4 points, {\em J. Reine Angew. Math.} {\bf 626} (2009), 74--114.

\bibitem{bne} T. Banica and I. Nechita, Flat matrix models for quantum permutation groups, {\em Adv. in Appl. Math.} {\bf 83} (2017), 24--46.

\bibitem{bgp} T. Banica and GPT 6.2, The modeling conjecture for quantum permutation groups, \mbox{zenodo:24744939} (2026).

\bibitem{bcc} Banica, Claude and Codex, Universal models for discrete group duals, \mbox{zenodo:25031324} (2026).

\bibitem{bco} Banica, Codex and Opus, Questions on finite quantum permutations, \mbox{zenodo:24695158} (2026).

\bibitem{bicw} J. Bichon, Free wreath product by the quantum permutation group, {\em Algebr. Represent. Theory} {\bf 7} (2004), 343--362.

\bibitem{bich} J. Bichon, Algebraic quantum permutation groups, {\em Asian-Eur. J. Math.} {\bf 1} (2008), 1--13.

\bibitem{bcr} J. Bochnak, M. Coste and M.F. Roy, Real algebraic geometry, Springer (1998).

\bibitem{bcf} M. Brannan, A. Chirvasitu and A. Freslon, Topological generation and matrix models for quantum reflection groups, {\em Adv. Math.} {\bf 363} (2020), 1--56.

\bibitem{cl} Chat 6.2 and Lynx 2.1, On Temperley-Lieb subfactors of R, \mbox{zenodo:24990956} (2026).

\bibitem{chi} A. Chirvasitu, Hopf algebras with enough quotients, \href{https://arxiv.org/pdf/1904.13190}{arXiv:1904.13190} (2019).

\bibitem{cte} Claude and Teo, On the maximality conjecture for quantum permutation groups, \mbox{zenodo:23858973} (2026).

\bibitem{dek} Th.J. Dekker, On free products of cyclic rotation groups, {\em Canad. J. Math.} {\bf 11} (1959), 67--69.

\bibitem{et} P. Etingof, Lie Groups and Lie Algebras I and II, \href{https://ocw.mit.edu/courses/18-755-lie-groups-and-lie-algebras-ii-spring-2024/}{MIT OpenCourseWare} (2024).

\bibitem{fathi} A. Fathi, Structure of the group of homeomorphisms preserving a good measure on a compact manifold, {\em Ann. Sci. \'Ecole Norm. Sup.} {\bf 13} (1980), 45--93.

\bibitem{fks} U. Franz, A. Kula and A. Skalski, L\'evy processes on quantum permutation groups, {\em Oper. Theory Adv. Appl.} {\bf 252} (2016), 193--259.

\bibitem{haa} U. Haagerup, Orthogonal maximal abelian $*$-subalgebras of the $n\times n$ matrices and cyclic $n$-roots, in Operator algebras and quantum field theory, International Press (1997), 296--322.

\bibitem{hatch} A. Hatcher, Algebraic topology, Cambridge University Press (2002).

\bibitem{kes} H. Kesten, Symmetric random walks on groups, {\em Trans. Amer. Math. Soc.} {\bf 92} (1959), 336--354.

\bibitem{lt} F. Lemeux and P. Tarrago, Free wreath product quantum groups: the monoidal category, approximation properties and free probability, {\em J. Funct. Anal.} {\bf 270} (2016), 3828--3883.

\bibitem{mal} A. Malcev, On isomorphic matrix representations of infinite groups, {\em Mat. Sb.} {\bf 8} (1940), 405--422.

\bibitem{mas} B. Maskit, Kleinian groups, Springer (1988).

\bibitem{mcc} J.P. McCarthy, Maximality levels of the classical permutation group in the quantum permutation group, \href{https://arxiv.org/pdf/2603.21759}{arXiv:2603.21759} (2026).

\bibitem{mv} B. Musto and J. Vicary, Quantum Latin squares and unitary error bases, {\em Quantum Inf. Comput.} {\bf 16} (2016), 1318--1332.

\bibitem{mn} P. M\"uller and G.P. Nagy, On the non-existence of sharply transitive sets of permutations in certain finite permutation groups, {\em Adv. Math. Commun.} {\bf 5} (2011), 303--308.

\bibitem{nat} S. Natale, Semisolvability of semisimple Hopf algebras of low dimension, {\em Mem. Amer. Math. Soc.} {\bf 186} (2007), no. 874.

\bibitem{ota} Opus 5.5 and Teo 2.0, Flat linearity of uniform groups, \mbox{zenodo:24229311} (2026).

\bibitem{ramras} D.A. Ramras, Periodicity in the stable representation theory of crystallographic groups, {\em Forum Math.} {\bf 26} (2014), 177--219.

\bibitem{rua} Z.J. Ruan, Amenability of Hopf von Neumann algebras and Kac algebras, {\em J. Funct. Anal.} {\bf 139} (1996), 466--499.

\bibitem{sch} M. Scheunert, Generalized Lie algebras, {\em J. Math. Phys.} {\bf 20} (1979), 712--720.

\bibitem{shalen} P.B. Shalen, Linear representations of certain amalgamated products, {\em J. Pure Appl. Algebra} {\bf 15} (1979), 187--197.

\bibitem{tgp} TB 2.0 and GPT 6.2, Maximal torus theory for crossed product quantum groups, \mbox{zenodo:24267186} (2026).

\bibitem{toral} Teo and Astra, Toral generation questions for compact quantum groups, \mbox{zenodo:24810630} (2026).

\bibitem{tz} W. Tadej and K. Zyczkowski, Defect of a unitary matrix, {\em Linear Algebra Appl.} {\bf 429} (2008), 447--481.

\bibitem{thoma} E. Thoma, \"Uber unit\"are Darstellungen abz\"ahlbarer, diskreter Gruppen, {\em Math. Ann.} {\bf 153} (1964), 111--138.

\bibitem{voi} D.V. Voiculescu, Limit laws for random matrices and free products, {\em Invent. Math.} {\bf 104} (1991), 201--220.

\bibitem{wa1} S. Wang, Free products of compact quantum groups, {\em Comm. Math. Phys.} {\bf 167} (1995), 671--692.

\bibitem{wa2} S. Wang, Quantum symmetry groups of finite spaces, {\em Comm. Math. Phys.} {\bf 195} (1998), 195--211.

\bibitem{wo1} S.L. Woronowicz, Compact matrix pseudogroups, {\em Comm. Math. Phys.} {\bf 111} (1987), 613--665.

\bibitem{wo2} S.L. Woronowicz, Tannaka-Krein duality for compact matrix pseudogroups. Twisted SU(N) groups, {\em Invent. Math.} {\bf 93} (1988), 35--76.

\end{thebibliography}
\end{document}